\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Brown atoms, spectral laws and extensions of normal towers of free groups}}
\title[Brown measure on normal towers]{Brown atoms, spectral laws and extensions of normal towers of free groups}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 46L54, 20F65; Secondary 47A10, 60B20, 16S34, 15A22, 46L10}
\keywords{Brown measure, algebraic multiplicity, free group, normal tower, random permutation, singular value}
\begin{document}
\begin{abstract}
One cofinal normal tower of a finitely generated free group recovers every Brown atom of every complex group matrix, uniformly in the eigenvalue and without coefficient bounds. It recovers the entire law for pencils in freely generating words and for rational functions with one repeated generator, including poles on the circle. Two finite-image representations suffice to recover the atom polynomials and generalized kernel dimensions of any finite list.

We give sharp singular-value bounds in terms of word length and free rank. Starting with any normal tower recovering the laws of matrices $D$, we construct an extension recovering $D+G(\pi-C)^{-1}H$ for a diagonal $\pi$ of fresh generators and arbitrary conformable matrices over the old group ring. Two rectangular estimates also give recovery without a prior law for $D$. For rank $r$ and word length $\ell$ the sharp lower exponents are $1/(2r\ell)$ and, for positive words, $1/(r\ell)$.
\end{abstract}
\maketitle
Recovery of atoms, recovery of the diffuse law and extension of a given tower have different quantifiers. The first three parts construct one tower from scratch. Part~IV gives quantitative rank estimates. Part~V starts with a prescribed tower and passes to a subsequence on the old group.

For $A\in M_b(\mathbb C F)$ and $\lambda\in\mathbb C$, write $a_Q(\lambda)$ for the algebraic multiplicity in the regular representation of a finite quotient $Q$, divided by $b|Q|$. The atom formula and the simultaneous approximation give
\[
 \frac1b\dim_F\ker(A-\lambda I)^b
   =\inf_Q a_Q(\lambda)
   =\lim_{n\to\infty}a_{Q_n}(\lambda).
\]
The formula holds even when no convergence of the diffuse part is assumed. Corollary~\ref{p47:simultaneous} chooses the same $Q_n$ for the two classes of full spectral laws.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:54]{Algebraic multiplicity at every complex number} & \pageref{part:54}\\
II. & \hyperref[part:53]{Matrix pencils in permutations and finite quotients} & \pageref{part:53}\\
III. & \hyperref[part:47]{A repeated generator and rational functions with poles} & \pageref{part:47}\\
IV. & \hyperref[part:unitIV]{Sharp word-length estimates and finite moment tests} & \pageref{part:unitIV}\\
V. & \hyperref[part:unitV]{Extension over a prescribed normal tower} & \pageref{part:unitV}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Algebraic multiplicity at every complex number}{54}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p54:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p54:#1}, \hyperref[p54:proof:#1]{proof on p.~\pageref*{p54:proof:#1}}}
\section{The tower and the eigenvalue}\label{p54:sec1}

Let $F$ be free of finite rank $d\ge2$. Write $\tau$ for the group trace, and $\dim_F$ for dimension computed with $\Tr\otimes\tau$ with unnormalized matrix trace. For $A\in M_b(\C F)$ let $\mu_A$ be its Brown measure for the normalized trace, and $A_Q$ its substitution in the regular representation of a finite quotient $Q$. Write
\[
 m_Q(A,\lambda)=\frac{\ord_{z=\lambda}\det(zI-A_Q)}{b|Q|}.
\]
Cofinality means that each finite quotient factors through every sufficiently late quotient in the chain.

\begin{maintheorem}\label{p54:normal}
There is one descending cofinal chain of finite-index normal subgroups of $F$, with quotients $Q_n$, such that for every $b\ge1$ and every $A\in M_b(\C F)$,
\[
 \lim_n\sup_{\lambda\in\C}
       |m_{Q_n}(A,\lambda)-\mu_A(\{\lambda\})|=0.
\]
For each $b,l$ the bound $2bl(2b+1)/n$ holds for all sufficiently large $n$, simultaneously for all matrices of order $b$ and word length at most $l$, without any bound on the coefficients. One may prescribe a growing range of orders and lengths at each step and any positive error tending to zero.
\end{maintheorem}

\begin{maintheorem}\label{p54:mass}
For every $\lambda\in\C$,
\[
             b\mu_A(\{\lambda\})=\dim_F\ker(A-\lambda I)^b\in\{0,1,\ldots,b\}.
\]
Every complex representation of $F$ of positive finite dimension has normalized algebraic multiplicity at $\lambda$ at least $\mu_A(\{\lambda\})$. Thus the Brown atom is the infimum of these multiplicities even on restricting to regular representations of finite quotients.
\end{maintheorem}

\begin{maintheorem}\label{p54:energy}
For $A\in M_b(\overline{\mathbb Q}F)$, every weak limit along a subsequence of the tower in Theorem~\ref{p54:normal} has the form
\[
             \sum_\lambda \mu_A(\{\lambda\})\delta_\lambda+\sigma,\qquad
             \iint\log^+\frac1{|x-y|}\,d\sigma(x)d\sigma(y)<\infty .
\]
Here $\sigma$ is positive and gives zero mass to every set of logarithmic capacity zero.
\end{maintheorem}

For an element of $\C F$ other than a scalar, the Brown measure thus has no atoms. On our tower its largest eigenvalue multiplicity is $o(|Q_n|)$. In particular this controls the entire generalized eigenspace even though powers of order comparable to the size of the quotient could be required to see it at a finite stage. Theorem~\ref{p54:energy} prevents concentrations of distinct eigenvalues from recreating an atom in a weak limit for algebraic coefficients. A diffuse limit is still to be identified in general.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 box/.style={draw=MidnightBlue,rounded corners=2pt,fill=MidnightBlue!4,minimum width=2.6cm,minimum height=.85cm}]
\node[box] (a) at (0,1.8) {$F$};
\node[box] (b) at (4.7,1.8) {$F/[R,R]$};
\node[box] (c) at (9.7,1.8) {$F/[R,R]R^M$};
\draw[->,thick] (a)--node[above]{quotient}(b);
\draw[->,thick] (b)--node[above]{grid of order $M$}(c);
\node (x) at (0,.33) {$\dim_F\ker T^b$};
\node (y) at (4.7,.33) {$q^{-1}\dim\ker T_\chi^b$};
\node (z) at (9.7,.33) {$\displaystyle\frac{1}{q}\E_{\chi^M=1}\operatorname{mult}_\lambda A_\chi$};
\draw[->,MidnightBlue] (a)--(x);
\draw[->,MidnightBlue] (b)--(y);
\draw[->,MidnightBlue] (c)--(z);
\draw[double,BrickRed] (.99,.33)--(3.27,.33);
\draw[->,BrickRed] (6.12,.33)--node[above]{\scriptsize $O_A(q/M)$}(7.75,.33);
\node[align=center] at (4.7,-.56) {generic character $\chi$\\integer normalized dimension};
\end{tikzpicture}
\caption{Here $T=A-\lambda I$, $q=[F:R]$ and $R^M$ denotes the subgroup generated by $M$th powers. Once the base separates sufficiently many words, integrality makes the middle dimension equal to the first for every $\lambda$. On the right, rank defects are confined to the zeros of one minor for each $\lambda$.}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Finite determination&Theorem~\go{finite}, including singular finite denominators. The atom polynomial, Corollary~\go{atomicpoly}. Two representations, Theorem~\go{gcd}. Specialization, Corollary~\go{specialization}.\\
Uniform ranks&All unitary moment approximations, Theorem~\go{uniformrank}.\\
Normal towers&All point masses, Theorem~\go{normal}. The bound for a moving eigenvalue is Lemma~\go{moving}.\\
Brown atoms&Kernel formula and the universal lower bound, Theorem~\go{mass}.\\
Logarithmic energy&No additional atoms on the tower, Theorem~\go{energy}. Cross energy and rational realizations, Theorem~\go{modulus}.\\
Jordan blocks&The finite list of block sizes accounting for the limiting masses, Corollary~\go{jordan}.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Context.}
Boschheidgen \cite[Introduction and Theorem 1.2]{b54-bosch} asks about algebraic zero mass along residual chains. His Heisenberg examples show dependence on the chain. The construction here chooses a single chain for the complete family of free group matrices. The rank inputs are the free-field theorem of Mai, Speicher and Yin \cite{b54-msy} and the strong Atiyah theorem for torsion-free elementary amenable groups \cite{b54-ls}. The determinant approximation question concerns a logarithmic integral and has counterexamples \cite{b54-kam}. For fixed matrices on sofic approximations see Jaikin-Zapirain \cite[Theorem 1.3]{b54-jaikin}. Arizmendi, C\'ebron, Speicher and Yin \cite[Section 2.1]{b54-acsy} distinguish point spectrum weights from Brown atoms. We will only need the integrability of the nonzero singular spectrum on the free group. We include its short algebraic proof, following the power series approach of Sauer \cite{b54-sauer}.

\section{Rank and the singular logarithm}\label{p54:sec2}

\begin{lemma}\label{p54:rank}
For every square matrix over $\C F$ its von Neumann rank is an integer. Substitution of arbitrary invertible matrices of order $k$ gives ordinary rank at most $k$ times this integer. For a quotient group, the von Neumann rank of the image is at most the original rank.
\end{lemma}
\begin{proof}\pf{rank}
For polynomial matrices in the free generators without inverses, \cite[Theorem 1.1 and the discussion of free Haar unitaries]{b54-msy} identifies the von Neumann rank with the inner rank, the least intermediate size of a polynomial factorization. Substituting in that factorization gives both bounds. For inverses, remove an occurrence in a term $L a_j^{-1} R$ by adjoining a diagonal block $a_j$ and using $L,-R$ off the diagonal. Here $L$ is a column and $R$ a row, including their coordinate placements. The Schur complement restores the term. Each such operation increases the rank by one in von Neumann dimension, or by $k$ at the matrix substitution. Iterate until all entries are polynomials.
\end{proof}

\begin{lemma}\label{p54:power}
For every $T\in M_b(\C F)$ the spectral law of $T^*T$ assigns $O(t^\gamma)$ to $(0,t]$ for some $\gamma>0$. In particular the logarithm is integrable away from its possible atom at zero.
\end{lemma}
\begin{proof}\pf{power}
Put $P=T^*T$. The group trace of $(I-zP)^{-1}$ is algebraic as a matrix of functions near zero. To see this, use a finite weighted automaton for the matrix $zP$. Give each monomial a separate path between its entry indices, one step per generator or inverse letter. Put its scalar coefficient times $z$ on the first step and weight one on the rest. Use a stationary step for a constant word. The extra states are private to their paths. We may use the convention in which words are read from left to right. All transitions at $z=0$ strictly increase a common ordering of states, since the graph remaining there is acyclic. Write $D$ for the stationary transition matrix and $E_a$ for the transitions with label $a$.

Let $G_c$ count walks returning to their starting site in the free tree with first edge in direction $c$ forbidden at that site throughout the walk. The entries record initial and final automaton states. First returns give
\[
 G_c=I+D G_c+\sum_{a\ne c} E_a G_{a^{-1}} E_{a^{-1}} G_c .
\]
The unrestricted matrix uses the same expression with all directions allowed. At $z=0$ the constant solutions are upper triangular with diagonal one. The derivative of the right sides in the unknowns is nilpotent there. Indeed a term linear in an increment multiplies it to the left or right by strictly upper triangular matrices and otherwise by upper triangular matrices. Each term increases the minimum column minus row index. The algebraic implicit function theorem applies. The unrestricted return matrix on the original states gives exactly the asserted group trace by concatenating monomials.

Let $\nu$ be the spectral law of $P$. Consequently $f(t)=\int t/(t+s)\,d\nu(s)$ satisfies a polynomial relation for large $t$ and hence for all positive $t$. Remove common powers of $t$ and expand the resulting nonzero constant polynomial at $f(0+)=\nu(\{0\})$. If the root has order $l$, then $|f(t)-f(0+)|^l=O(t)$. Use $\nu((0,t])\le2(f(t)-f(0+))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p54:mass} except for attainment as an infimum]\pf{mass}
Write $T=A-\lambda I$. The nested kernels of the powers have integral dimensions at most $b$ by Lemma~\ref{p54:rank}. Equality at two successive powers gives equality of the closed subspaces by faithfulness, and all later kernels are then equal. Thus $p$, the projection onto $\ker T^b$, also projects onto $\ker T^{b+1}$. With $q=1-p$, the compression $B=qTq$ is injective on the complementary subspace. In fact $T^{b+1}=T^b B$ since $p$ is invariant. Hence
\[
             |T^{b+1}|^2\le\|T^b\|^2 B^*B .
\]
For $q\ne0$ the restriction of the left side to $q$ is injective with integrable logarithm by Lemma~\ref{p54:power}. Monotonicity of the logarithm after adding a positive scalar gives a finite logarithmic determinant for $B$ in this corner. Its Brown measure therefore gives zero mass to zero by the potential identity.

The other diagonal block is nilpotent and has Brown measure $\delta_0$. For an invariant projection Brown measures add with the trace weights of the diagonal blocks, by the triangular determinant formula \cite[Theorem 3.14]{b54-luck} at almost every shift and distributional Laplacians \cite{b54-brown}. Zero corners are omitted. This proves the formula. Under any finite-dimensional substitution the kernel of the $b$th power already gives the claimed lower bound by Lemma~\ref{p54:rank}. Theorem~\ref{p54:normal}, proved below using just these assertions, gives the infimum.
\end{proof}

\section{An intermediate group with integral ranks}\label{p54:sec3}

For a finite-index normal subgroup $R$ of $F$ put
\[
       q=[F:R],\qquad L=R/[R,R],\qquad \Gamma_R=F/[R,R].
\]
The group $L$ is free abelian of finite rank by the Schreier graph. The extension $\Gamma_R$ of $L$ by $F/R$ is torsion free. Indeed if $g^k\in[R,R]$ for $k>0$, set $J=\langle R,g\rangle$. The free group $J$ has torsion-free abelianization, so $g\in[J,J]\subset R$ since $J/R$ is cyclic. Now $g\in[R,R]$ by the same argument in $R$. Thus $\Gamma_R$ is torsion free and elementary amenable. The strong Atiyah theorem, for instance \cite[Theorem 4.1 with trivial kernel]{b54-ls}, makes every von Neumann kernel dimension over $\C\Gamma_R$ an integer.

Use a transversal of the left cosets $xL$ in $\Gamma_R$. In these coordinates left multiplication permutes $q$ sites and translates the $L$ coordinate. Fourier transformation on $L$ gives, for a character $\chi\in\widehat L$, a representation by monomial unitaries, with entries Laurent monomials in the coordinates of $\chi$. Traces are the integrals of the finite traces divided by $q$. For any fixed matrix over the group ring, its rank in the fibres is constant almost everywhere, since a nonzero Laurent minor has zero set of measure zero. Thus its generic kernel dimension is $q$ times the von Neumann dimension. In particular the generic kernel dimensions of successive powers jump in multiples of $q$.

\section{Uniform ranks without a coefficient bound}\label{p54:sec4}

We use the rank criterion behind operator scaling \cite{b54-scale,b54-msy}. We give the compactness argument since the matrices being evaluated can vary at every stage.

\begin{maintheorem}\label{p54:uniformrank}
Suppose tuples of $d$ unitaries in finite tracial von Neumann algebras with normalized traces converge in $*$-moments to the free generators. For each $b,l$ the ranks of all rectangular group matrices of at most $b$ rows and columns, supported on words of length at most $l$, converge to their free ranks uniformly over all complex coefficients. Ranks use unnormalized trace on the matrix indices.

For a quotient of $F$ with integral group ranks there is a computable word length $L(d,b,l)$ such that if no nonidentity word through that length becomes trivial, every one of these ranks is exactly the free rank.
\end{maintheorem}

\begin{proof}\pf{uniformrank}
First take a square matrix of full free rank. In addition to removing inverses as in Lemma~\ref{p54:rank}, replace a product $UV$ of shorter nonconstant words in one entry by the Schur complement with corner $1$ and off-diagonal entries $U,-V$, including the scalar coefficient in one of them. The number of added rows is bounded in terms of $d,b,l$, since the number of words is bounded and each splitting reduces the sum of the excess lengths. Each step adds one to both ranks. It suffices to treat a full affine pencil
\[
                 T=A_0+\sum_{j=1}^d A_j x_j
\]
of a bounded size $m$.

Fullness is equivalent to
\[
                \dim\sum_{j=0}^d A_j U\ge\dim U
                          \quad(U\subseteq\C^m\text{ a subspace}).
\]
Necessity follows by restriction. If fullness fails, Lemma~\ref{p54:rank} and the polynomial rank identity give a factorization $\sum_{a=1}^s P_a Q_a$ with $s<m$, columns $P_a$ and rows $Q_a$. Discard zero products. If $D=\max_a(\deg P_a+\deg Q_a)>1$, the degree-$D$ terms cancel. Among the terms attaining $D$ choose a column $P_b$ of largest degree $e$. In one coordinate of $Q_b$ fix a nonzero word coefficient of degree $D-e$. Strip that word as a suffix in the cancellation identity. Every participating row has degree at least $D-e$, so this gives
\[
 (P_b)_{\rm top}=\sum_{a\ne b}(P_a)_{\rm top}R_a,
 \qquad \deg R_a=e-\deg P_a\quad(R_a\ne0).
\]
Replace $P_b$ by $P_b-\sum_{a\ne b}P_aR_a$ and $Q_a$ by $Q_a+R_aQ_b$ for $a\ne b$. The product is unchanged and either a column disappears or the sum of column degrees decreases.

At termination each product has a constant row or a constant column. If $r$ products are assigned to the constant rows, their common kernel $U$ has dimension at least $m-r$. The remaining $s-r<m-r$ columns span a space containing every $A_jU$, proving the converse.

Minimize $\sum_j\|S A_j R\|_{\rm HS}^2$ over determinant-one complex matrices $S,R$. The infimum is positive. Indeed in every pair of orthonormal bases the support of the coefficient tuple has a perfect matching by Hall's theorem applied to coordinate subspaces. The maximum over matchings of the product of the entrywise maxima of absolute coefficients is a continuous positive function of the bases, hence bounded below. Positive diagonal scalings of determinant one preserve those products. Singular value decompositions now give the claim.

Take a limit of the transformed tuples along a minimizing sequence. Differentiating on the left and right by exponentials of traceless Hermitian matrices gives, after one common scalar normalization,
\[
                 \sum B_j^*B_j=\sum B_j B_j^*=I .
\]
These tuples belong to a fixed compact set and are full. Indeed $\sum B_j P_U B_j^*\le I$ has trace $\dim U$ and range in $\sum B_jU$. At every unitary substitution the rank of the original pencil is at least the rank for its limiting tuple by upper semicontinuity of kernel dimension. This comparison is made separately at each substitution.

Write $T_B$ for the normalized pencil. Its norm is at most $\sqrt{d+1}$ by the row and column factorizations. With group trace and ordinary matrix trace the functions
\[
      B\longmapsto (\Tr\otimes\tau)\left[\left(I-\frac{T_B^*T_B}{d+1}\right)^k\right]
\]
decrease to zero on the compact set, by fullness. Convergence is uniform by Dini's theorem. For fixed $k$ these are polynomials in the entries and their conjugates, with coefficients depending on finitely many moments. At the varying unitary substitutions they still dominate kernel dimension and converge uniformly to the indicated functions. This proves uniform rank convergence for full matrices.

A general matrix of free rank $r>0$ contains a full square submatrix of order $r$. Add columns successively, retaining those that increase rank. Each increase is one by integrality, which applies to rectangular matrices by padding. A discarded column is in the closed range of those retained in the sense of range projections. Repeat for rows by taking adjoints. The full submatrix gives the lower bound, and Lemma~\ref{p54:rank} gives the upper bound also for unitary substitutions by the same factorization. Rank zero follows immediately.

Finally, in each of the finitely many linearized sizes search for a $k$ for which the displayed polynomial is strictly below one throughout the compact set. Its coefficients are rational by free word reduction, and the universal inequality is decidable by real quantifier elimination. Take twice the maximum such $k$ as the word length. Matching these moments and integrality force equality.
\end{proof}

\begin{lemma}\label{p54:moving}
Let $R_i$ be finite-index normal subgroups eventually avoiding each nontrivial word. Write $A_i$ for the image of $A$ in $M_b(\C\Gamma_{R_i})$. For fixed $b,l$, eventually for every $A$ of word length at most $l$, every $\lambda\in\C$ and $1\le j\le b+1$,
\[
          \dim_{\Gamma_{R_i}}\ker(A_i-\lambda I)^j
                    =\dim_F\ker(A-\lambda I)^j .
\]
\end{lemma}
\begin{proof}\pf{moving}
The powers have word length at most $(b+1)l$. The groups $\Gamma_{R_i}$ have integral ranks and map onto $F/R_i$. Apply Theorem~\ref{p54:uniformrank}.
\end{proof}

\section{One sampling rule for every matrix}\label{p54:sec5}\label{p54:sampling}

Choose a spanning tree of the Schreier graph of $R$, rooted at the identity coset. Using the corresponding transversal, each generator permutes the $q$ vertices and has one character variable on each non-tree arrow. All tree factors are one. This follows by using the fundamental loops as a free basis of $R$ and abelianizing. Traversing a reversed arrow uses the inverse variable. If every word of $A$ has length at most $l$, the entries of $(A_\chi-\lambda I)^j$ have Laurent exponents of $\ell^1$ norm at most $lj$.

\begin{lemma}\label{p54:grid}
For a fixed $R,\lambda$ and $j$, let $k_j$ be the kernel dimension of the $j$th power of the shift over $\Gamma_R$. On the grid of characters $\chi^M=1$, all but a fraction at most $2bljq/M$ have ordinary kernel dimension $q k_j$.
\end{lemma}
\begin{proof}\pf{grid}
Choose one nonzero minor of the generic rank, taking the empty minor if necessary. Its monomials have exponents of $\ell^1$ norm at most $D=bljq$. A nonzero Laurent polynomial with this bound vanishes on at most a fraction $2D/M$ of the grid.

Use induction in the number of variables. In the first variable take a nonzero coefficient at an exponent of largest absolute value $h$. The remaining exponents in that coefficient have norm at most $D-h$, so the exceptional fraction is at most $2(D-h)/M$. Off the exceptional set the univariate polynomial has at most $2h$ roots on the circle after clearing its negative powers. Summing proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p54:normal}]\pf{normal}
Enumerate the finite-index normal subgroups of $F$. At step $n$ intersect the preceding kernel with the next enumerated subgroup to obtain $R_n$. Put $q_n=[F:R_n]$ and take any integer $M_n\ge2$ with $M_n\ge n q_n$. Use
\[
 Q_n=F/\big([R_n,R_n]R_n^{M_n}\big),
\]
where $R_n^{M_n}$ is generated by all $M_n$th powers in $R_n$. The subgroup is characteristic in $R_n$, hence normal in $F$. The quotient is finite, the refinement strict and the sequence cofinal. Fourier decomposition on $R_n/[R_n,R_n]R_n^{M_n}$ gives the uniform average over the grid in Lemma~\ref{p54:grid}.

Fix $b,l$ and go beyond their common threshold in Lemma~\ref{p54:moving}. At any given $\lambda$, outside a fraction at most
\[
                 2bl(2b+1)q_n/M_n
\]
of characters, the dimensions at $b$ and $b+1$ coincide and equal $q_n b\mu_A(\{\lambda\})$. Equality of successive kernels in a finite-dimensional space gives the full algebraic multiplicity. The exceptional fraction bounds the error in the normalized average since every exceptional fibre contributes between zero and one. Its bound is independent of $\lambda$. The exceptional characters can depend on $\lambda$, so no union over the complex plane is taken.

For prescribed bounds $b_n,l_n$, intersect also with a finite-index normal subgroup avoiding nonidentity words through length $L(d,b_n,(b_n+1)l_n)$ from Theorem~\ref{p54:uniformrank}. Such a subgroup exists by residual finiteness and can be found by finite permutation search. Increase $M_n$ until $2b_nl_n(2b_n+1)q_n/M_n$ is below the prescribed tolerance. This gives the assertion at every step for the indicated ranges.
\end{proof}

\begin{corollary}\label{p54:jordan}
Let $k_0=0$ and $k_j(\lambda)=\dim_F\ker(A-\lambda I)^j$. Uniformly in $\lambda$ and in the coefficients at fixed order and word length, the number of Jordan blocks of size exactly $j\le b$ at $\lambda$ in $A_{Q_n}$, divided by $|Q_n|$, tends to $2k_j-k_{j-1}-k_{j+1}$. The dimension in blocks of size greater than $b$ at any one eigenvalue divided by $b|Q_n|$ tends to zero uniformly.
\end{corollary}
\begin{proof}\pf{jordan}
Use Lemmas~\ref{p54:moving} and \ref{p54:grid} for all powers from one through $b+1$. On every good fibre the differences of successive kernel dimensions count blocks of at least the indicated size. No block is longer than $b$. The union of the exceptional fractions is $O_{b,l}(q_n/M_n)$.
\end{proof}

\section{One finite quotient determines all atoms}\label{p54:sec6}

The same rank test determines the entire atomic measure at one finite stage. We allow an inverse in the free model which may fail to exist in the finite model.

\begin{maintheorem}\label{p54:finite}
Fix $d,b,l$ and an auxiliary size $a\ge0$. Let $D,V,B,W$ be group matrices over $\C F$, of word length at most $l$, with $D,B$ square of orders $b,a$ and $V,W$ of sizes $b\times a,a\times b$. Assume $B$ boundedly invertible in the free model. Set
\[
 A=D+VB^{-1}W.
\]
When $a=0$ this means $A=D$. For $j\ge1$ let $H_j(z)$ be the square system in variables $x_0,\ldots,x_{j-1}$ and $y_0,\ldots,y_{j-1}$ with equations
\begin{equation}\label{p54:chain}
 By_i=Wx_i,\qquad (D-zI)x_i+Vy_i=x_{i+1}\quad(0\le i<j),\qquad x_j:=0 .
\end{equation}
There is a computable finite quotient $Q$ depending only on the four bounds, such that for every choice of coefficients and all $z\in\C$,
\begin{equation}\label{p54:floor}
 \mu_A(\{z\})=\frac1b\left\lfloor\frac{\dim_{\C}\ker H_b(z)_Q}{|Q|}\right\rfloor.
\end{equation}
Every atom occurs among the zeros of any one nonzero minor of maximum rank in $z$. For $a=0$ one may simply enumerate the eigenvalues of $D_Q$ and use $(D_Q-zI)^b$ in \eqref{p54:floor}.

On the tower of Theorem~\ref{p54:normal} the normalized multiplicities of finite roots of the gcd of the maximal nonzero minors of
\begin{equation}\label{p54:bigpencil}
          \begin{pmatrix}zI-D_Q&-V_Q\\-W_Q&B_Q\end{pmatrix}
\end{equation}
converge to the Brown masses uniformly in $z$ and the coefficients for the fixed bounds. Here $Q$ varies along the tower and the normalization is $b|Q|$. No invertibility is imposed on $B_Q$.
\end{maintheorem}

\begin{proof}\pf{finite}
Eliminate the $y_i$ by $B$ and then the $x_i$ for $i>0$ by identity pivots. Thus $H_j(z)$ is equivalent under bounded invertible row and column operations in the free model to the direct sum of $(A-zI)^j$ and invertible blocks. This gives integral kernel dimensions. It also gives the power bound of Lemma~\ref{p54:power} for the nonzero squared singular spectrum of $(A-zI)^j$. Indeed multiplication by bounded invertible factors compares the traces of the small singular projections after changing the cutoff by constant factors. To see this, the trace below a strict cutoff $t$ for $|T|$ bounds the dimension of any subspace on which $\|T\xi\|<t\|\xi\|$ for every nonzero vector, by intersection with the opposite spectral subspace. Transport the spectral subspace by the right factor and bound the left factor by its norm. Kernel dimensions agree, so the comparison persists on removing zero. The invariant projection argument of Theorem~\ref{p54:mass} now gives $b\mu_A(\{z\})=\dim_F\ker H_b(z)$.

For any group matrix $T$ within the size and length bounds of $H_b$, take the word test of Theorem~\ref{p54:uniformrank}. On every finite quotient passing the test, even without integral ranks, the rank of a full submatrix after normalization misses its integer size by strictly less than one. Indeed the trace of the polynomial majorant in that proof is strictly below one, and all eliminations preserve the deficit. The reverse rank bound is Lemma~\ref{p54:rank}. Therefore
\[
         \dim_F\ker T=\left\lfloor |Q|^{-1}\dim_\C\ker T_Q\right\rfloor.
\]
Apply this simultaneously to all $H_b(z)$, of order $b(a+b)$ and length at most $l$. At some $z$ outside the free spectrum the finite nullity is below $|Q|$. At any atom it is at least $|Q|$, so every maximal minor vanishes. In the polynomial case elimination of the identity pivots also works in the quotient. This proves the finite assertions, including a finite list of points at which to apply the formula.

For the assertion along the tower use the same elimination on the good character fibres of Section~\ref{p54:sampling}. Over the intermediate group the free ranks are attained simultaneously for $B,H_b(z),H_{b+1}(z)$ by Theorem~\ref{p54:uniformrank}. On the grid, select one minor of generic rank for each of these three matrices. The proof of Lemma~\ref{p54:grid} bounds their combined exceptional fraction by
\[
            2l\big(a+(2b+1)(a+b)\big)q_n/M_n.
\]
On each good fibre $B$ is invertible, so the multiplicity in \eqref{p54:bigpencil} equals that for the ordinary matrix obtained by substitution. The equal kernel dimensions at $b,b+1$ give its full algebraic multiplicity. A bad fibre contributes between zero and $bq_n$ roots at the specified point, since only $bq_n$ rows involve $z$. The gcd is unchanged up to scalar by constant basis changes, by Cauchy--Binet. Under direct sums it multiplies, since every maximal nonzero minor factors into maximal minors and all such products occur. Thus the normalized error is at most the exceptional fraction, independently of the coefficients.
\end{proof}

\begin{corollary}\label{p54:atomicpoly}
Let the coefficients in Theorem~\ref{p54:finite} lie in a subfield $K$ of $\C$. The monic polynomial
\[
       P_A(z)=\prod_{\lambda:\,\mu_A(\{\lambda\})>0}
                    (z-\lambda)^{b\mu_A(\{\lambda\})}
\]
belongs to $K[z]$. It can be recovered by field operations and zero tests on one sufficiently deep quotient, uniformly in the coefficients for the fixed size and length bounds. In particular every atom has degree at most $b$ over $K$, with the same mass at all its conjugates over $K$.

For polynomial $A$ and $q=|Q|$, $P_A$ is the largest monic polynomial in divisibility order whose $q$th power divides $\det(zI-A_Q)$. If the entries of $A$ are over the group ring of an integrally closed domain, then $P_A$ has coefficients in that domain.
\end{corollary}
\begin{proof}\pf{atomicpoly}
Let $g_Q$ be the monic gcd in Theorem~\ref{p54:finite}. Its square-free decomposition over $K$ is $g_Q=\prod_{j\ge1}h_j^j$ with $h_j$ monic, square-free and pairwise coprime. It is computed by repeated gcds with the derivative. For all sufficiently deep quotients the uniform estimate in that theorem gives
\[
 \left|\frac{\operatorname{ord}_\lambda g_Q}{q}-b\mu_A(\{\lambda\})\right|
 <\frac12 \quad(\lambda\in\C).
\]
The second term inside the absolute value is an integer, so
$P_A=\prod_j h_j^{\lfloor j/q+1/2\rfloor}$.
The sum of the exponents over the roots of $P_A$ is at most $b$. When $a=0$ the gcd is the characteristic polynomial and Theorem~\ref{p54:mass} gives the one-sided bound. Thus $\lfloor j/q\rfloor$ suffices. Over a domain take $K$ to be its fraction field. The roots of the characteristic polynomial are integral over the domain, as are all elementary symmetric functions of the selected roots with their multiplicities. Integral closure gives the assertion.
\end{proof}

\begin{theorem}\label{p54:gcd}
For a finite list of matrices $A$ as in Theorem~\ref{p54:finite}, there are two unitary representations $\rho_1,\rho_2$ of $F$ of the same dimension $q$ and with finite image, with all the denominators invertible in both representations, such that simultaneously
\begin{equation}\label{p54:twogcd}
 \gcd\big(\det(zI-A_{\rho_1}),\det(zI-A_{\rho_2})\big)=P_A(z)^q .
\end{equation}
Moreover, for every $1\le j\le b+1$ and every $\lambda\in\C$,
\[
 \min_{i=1,2}q^{-1}\dim_\C\ker(A_{\rho_i}-\lambda I)^j
                 =\dim_F\ker(A-\lambda I)^j .
\]
The dimension and a finite set from which to choose the pair may be fixed from the sizes, word lengths, list length and $d$ alone. If the list contains a matrix with a nonzero diffuse part, a single characteristic polynomial cannot give \eqref{p54:twogcd}.
\end{theorem}
\begin{proof}\pf{gcd}
For any representation $\rho$ of dimension $u$ at which $B_\rho$ is invertible, elimination in $H_j(\lambda)$ and Lemma~\ref{p54:rank} give
\[
 u^{-1}\dim_\C\ker(A_\rho-\lambda I)^j
       \ge \dim_F\ker(A-\lambda I)^j .
\]
At $j=b$ this implies $P_A^u\mid\det(zI-A_\rho)$.

Choose $R$ with $q=[F:R]$ satisfying the word tests in Theorem~\ref{p54:uniformrank} for all $B$ and $H_j(\lambda)$ up to $j=b+1$. Over $\Gamma_R$ all these ranks are then exact. Each torsion character in Lemma~\ref{p54:grid} gives a representation of dimension $q$ by monomial unitary matrices with entries zero or $M$th roots of unity, hence with finite image. For a matrix of size $v$ and length $l$ the fraction of characters missing the generic rank is at most $2vlq/M$ by the proof of that lemma. The empty minor covers rank zero.

Choose the first character good for every $B$. For each $A$ list the at most $bq$ distinct eigenvalues of the resulting $A_{\rho_1}$. Choose the second character good for every $B$ and every $H_j(\lambda)$ on the corresponding lists. Both choices are possible on the same grid, for example if
\[
 M>2q\sum_A l\big(a+bq(b+1)b(a+b)\big)
\]
with each summand using its own bounds. At every listed point the second representation gives all the required kernel dimensions. The dimensions at $b,b+1$ agree, so the second algebraic multiplicity is exactly $qb\mu_A(\{\lambda\})$. Off the list the first kernel is zero, hence so is the free kernel. This proves both identities. The final assertion follows from $\deg P_A<b$ in the diffuse case.
\end{proof}

\begin{corollary}\label{p54:specialization}
Let $A(x)\in M_b(\C F)$ have coefficients polynomial in $x\in\C^m$ and put $P_x=P_{A(x)}$. There is a monic polynomial $P(x,z)\in\C[x,z]$ in $z$ such that
\[
     P(x,\cdot)\mid P_x\quad\text{at every }x,\qquad
     P(x,\cdot)=P_x\quad\text{on a dense Zariski open set}.
\]
For every $k$, the locus where the total Brown atom mass is at least $k/b$ is Zariski closed. The polynomial $P_x$ depends rationally on $x$ on each of finitely many locally closed strata. For any field embedding of the coefficients into $\C$, the atom polynomial transforms by that embedding, also for rational realizations whenever both free denominators are boundedly invertible.
\end{corollary}
\begin{proof}\pf{specialization}
Fix the single quotient of Corollary~\ref{p54:atomicpoly} for the size and word length, of order $q$. Write $D(x,z)=\det(zI-A(x)_Q)$. Over $\C(x)$ take the largest monic $P$ with $P^q\mid D$. Its coefficients and those of the monic quotient belong to $\C[x]$ by integrality. Specialization therefore preserves divisibility. Square-free decomposition by Euclidean division and the multiplicity floors give $P_x$ on each stratum obtained by testing the degrees of the successive remainders. There are finitely many branches since the degrees decrease. All generic tests persist on a dense open set.

For $0\le k\le b$, homogenize the characteristic polynomial in two variables. In projective coefficient space the forms divisible by a $q$th power of degree $k$ are the image of
\[
  \mathbb P^k\times\mathbb P^{(b-k)q}\longrightarrow\mathbb P^{bq},
   \qquad ([U],[V])\longmapsto[U^qV].
\]
This image is closed, and monicity excludes roots at infinity. Its inverse image is exactly $\{\deg P_x\ge k\}$. Finally the field operations and zero tests of Corollary~\ref{p54:atomicpoly} commute with embeddings.
\end{proof}

\section{Concentration of distinct roots}\label{p54:sec7}

\begin{proof}[Proof of Theorem~\ref{p54:energy}]\pf{energy}
Let $n'=b|Q|$ and list all eigenvalues as $z_i$ with multiplicity. Over a fixed number field containing the coefficients of $A$, choose a positive integer $a$ clearing all their denominators. The numbers $az_i$ are algebraic integers. The nonzero product
\[
               D_Q=\prod_{i,j:\ z_i\ne z_j}(az_i-az_j)
\]
is an algebraic integer in the original field by invariance under permutations of conjugate roots. All conjugate matrices have uniformly bounded norms by the sums of the norms of their coefficients. Thus the absolute norm of $D_Q$ is a positive integer and every other conjugate is at most $\exp(C(n')^2)$ in modulus. Separating factors of modulus above one at the given embedding gives
\begin{equation}\label{p54:discr}
       \frac1{(n')^2}\sum_{i,j:\ z_i\ne z_j}\log^+\frac1{|z_i-z_j|}
                    \le C_A .
\end{equation}
This estimate holds on all finite quotients.

Subtract the fixed Brown atoms from each empirical law. The remainders are positive by Theorem~\ref{p54:mass}, and their largest point mass tends to zero by Theorem~\ref{p54:normal}. For the continuous kernel $\min(L,\log^+(1/|x-y|))$, extended by $L$ on the diagonal, the diagonal contribution is at most $L$ times that largest mass. Use \eqref{p54:discr} off the diagonal, pass to a weak limit and let $L$ increase. A positive mass on a polar set would give a probability measure of finite logarithmic energy there by restriction and normalization, contradicting the capacity criterion.
\end{proof}

\begin{corollary}\label{p54:maximal}
For algebraic coefficients the infimum over the atomic mass at $\lambda$ of all weak subsequential limits on cofinal normal towers equals the Brown mass, simultaneously attained by the tower above. More generally, on any sequence of finite quotients with empirical laws converging weakly to $\eta$, the point masses converge to those of $\eta$ uniformly in $\lambda$.
\end{corollary}
\begin{proof}\pf{maximal}
For the second assertion, distinct roots arbitrarily close together have small total pair mass by \eqref{p54:discr}. One must also exclude a single moving root of large multiplicity. Such a root $z$ of normalized multiplicity at least $\epsilon$ has degree at most $1/\epsilon$ over the coefficient field since its conjugates over that field have the same multiplicity. All conjugates of $az$ are bounded, and its monic minimal polynomial over the rationals has bounded degree and bounded integer coefficients. Hence only finitely many such roots occur for each $\epsilon$.

For a fixed $\lambda$ remove its mass and choose a ball of radius $r<1/2$ around it excluding all other possible roots of mass at least $\epsilon$. The remaining mass $s$ in that ball satisfies $(s^2-\epsilon s)\log(1/(2r))\le C_A$ by \eqref{p54:discr}. Let $r\downarrow0$ through continuity radii for $\eta$ and then $\epsilon\downarrow0$. This proves pointwise convergence of the masses. The finite list at each threshold and the same bound on limiting masses outside the list give uniform convergence. The first assertion follows from Theorems~\ref{p54:mass} and \ref{p54:energy}.
\end{proof}

\begin{theorem}\label{p54:modulus}
Fix an algebraic realization as in Theorem~\ref{p54:finite}. For each quotient let $\eta_Q$ count the finite roots of the gcd of the maximal nonzero minors in \eqref{p54:bigpencil}, with multiplicities divided by $b|Q|$. Complete it to a probability on the Riemann sphere by putting the missing mass at infinity. For any two measures $\eta,\xi$ in the weak closure of these laws, with chordal distance $\chi$ normalized to have diameter one,
\begin{align}
 \iint_{x\ne y}\log\frac1{\chi(x,y)}\,d\eta(x)d\xi(y)&\le C,\label{p54:crossenergy}\\
 \sup_z|\eta(\{z\})-\xi(\{z\})|
 &\le \frac{W_1(\eta,\xi)}{r}+
           \sqrt{\frac{C}{\log(1/r)}}\qquad(0<r<1),\label{p54:wat}
\end{align}
where $W_1$ uses $\chi$ and $C$ depends only on the realization. On the tower of Theorem~\ref{p54:normal}, every limit has zero mass at infinity, precisely the Brown atoms in $\C$, and a diffuse part of finite logarithmic energy at short distances. This holds even if every finite denominator is singular.
\end{theorem}
\begin{proof}\pf{modulus}
Write $n=|Q|$. Take a nonzero maximal minor and clear denominators by multiplying each row by a fixed positive integer. Take the product of the resulting polynomial over all embeddings of a number field containing the coefficients. This gives a nonzero $U_Q\in\Z[z]$ of degree $O(n)$, with each finite root of the gcd present to at least its multiplicity there. On $|z|=1$ the norms of the conjugate pencils after clearing are bounded uniformly in $Q$, so the modulus of the product is bounded by $\exp(C_0 n)$. By Jensen, writing $U_Q(z)=c\prod_i(z-x_i)$ with repetitions,
\[
 \log |c|+\sum_i\log^+|x_i|\le C_0 n .
\]

Take a second such polynomial $V(z)=e\prod_j(z-y_j)$ for a quotient of order $m$. The first nonzero coefficient in powers of $t$ of the integer polynomial
\[
 \operatorname{Res}_z\big(U_Q(z),V(z+t)\big)
       =c^{\deg V}e^{\deg U_Q}\prod_{i,j}(t+x_i-y_j)
\]
has modulus at least one. It omits exactly the pairs with $x_i=y_j$ from the product of differences. Thus
\[
 \sum_{x_i\ne y_j}\log\frac1{|x_i-y_j|}
 \le (\deg V)\log|c|+(\deg U_Q)\log|e| .
\]
Replacing the Euclidean distance by the chordal distance adds at most $O(nm)$ by the preceding Jensen bounds, since
$\log\sqrt{1+|x|^2}\le\log^+|x|+\log\sqrt2$. Pairs with exactly one point at infinity have the same bound in total after including the missing multiplicities. The chordal summands are nonnegative, so restricting to the gcd roots and dividing by $b^2nm$ gives \eqref{p54:crossenergy}. With value zero on the diagonal the kernel is lower semicontinuous. Weak convergence of product laws proves the bound throughout the closure.

Fix $z$ and put $u=\eta(\{z\})\ge v=\xi(\{z\})$. An optimal coupling moves at most $W_1/r$ mass from $z$ to distance at least $r$. Write $w=\xi\{y:0<\chi(z,y)<r\}$. Then
\[
 u-v\le w+W_1/r,\qquad uw\log(1/r)\le C .
\]
Use $u-v\le u$ and $\min(u,w)\le\sqrt{uw}$, then exchange $\eta,\xi$. This proves \eqref{p54:wat}.

On the stated tower the good denominator fibres in Theorem~\ref{p54:finite} have full polynomial degree, so the assigned mass at infinity tends to zero. Equation~\eqref{p54:wat} with $W_1\to0$ and then $r\downarrow0$ identifies all the limiting atoms by that theorem. On the diffuse part the diagonal has product measure zero. Apply \eqref{p54:crossenergy} with equal laws and use $\chi(x,y)\le\min(1,|x-y|)$ for finite points.
\end{proof}
\par\endgroup

\begingroup
\piece{II}{Matrix pencils in permutations and finite quotients}{53}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\law}{\operatorname{law}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p53:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p53:#1}, \hyperref[p53:proof:#1]{proof on p.~\pageref*{p53:proof:#1}}}
\section{Two approximation problems}\label{p53:sec1}

Send $d$ scalar inputs through a fixed matrix and permute the values of each output separately among $N$ copies. In one model the permutations are chosen independently. In another they act by translation on a finite group. The traces of words can have identical limits in the two models while their eigenvalue laws differ. We give a convergence theorem for the first model and construct a single sequence of finite groups giving the free law in the second.

Let $D$ have order $b$, let $V$ and $W$ have sizes $b\times d$ and $d\times b$, and let $C$ have order $d$. Write $\Pi=\operatorname{diag}(U_1,\ldots,U_d)$ and suppress tensor products with identity matrices. Set
\begin{equation}\label{p53:input}
 X(\Pi)=D+V(\Pi-C)^{-1}W.
\end{equation}
For the first two statements we assume that $\rho(C)<1$ and that $(\Pi-C)^{-1}$ exists with uniformly bounded norm under all unitary substitutions on Hilbert space. For example it suffices that the matrix of absolute values of the entries of $C$ have spectral radius less than one, by the geometric series. With strictly triangular $C$ the formula is a polynomial. When $C=0$ it gives $D+\sum_j V_{\cdot j}W_{j\cdot}U_j^{-1}$, allowing arbitrary rank-one coefficients. Inversion preserves both independence and the free Haar laws.

Let $X$ be the value on free Haar unitaries. Its Brown measure $\mu_X$ has logarithmic potential $\tau\log|zI-X|$, where $\tau$ is normalized matrix trace times the group trace \cite{b54-brown}. All finite measures count algebraic multiplicity and have total mass one.

\begin{maintheorem}\label{p53:random}
In \eqref{p53:input} suppose either that $C$ has acyclic directed support with arbitrary complex coefficients throughout, or that all four matrices have algebraic entries. Take the $U_j$ to be independent uniform permutations of order $N$. The empirical eigenvalue measure of $X(\Pi)$ converges weakly in probability to $\mu_X$.
\end{maintheorem}

\begin{maintheorem}\label{p53:regular}
Let $F$ be a finitely generated free group of rank at least two. There is a descending sequence of finite-index normal subgroups cofinal among all finite-index subgroups with the following property. For every $d$, every tuple $w_1,\ldots,w_d$ freely generating its subgroup of $F$ and every complex choice of the matrices in \eqref{p53:input}, take the $U_j$ to be the right shifts by $w_j$ on the finite quotients. Then the eigenvalue measures converge to $\mu_X$. The sequence is the same for all the data.
\end{maintheorem}

For instance, put $D=0$, $V=I$ and $C=0$ and take any dense matrix $W$. The operator is a matrix of multiples of $U_i^{-1}$, with the same permutation at every entry of row $i$. Even the four-edge rectangle on two rows and columns has trivial alternating word. A hypothesis that the path labels induce an injection on fundamental groups would exclude this example. The determinant detects $\det W$ on using both rows at a site. Replacing that determinant by a sum of unsigned products would lose its cancellation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 a/.style={draw=MidnightBlue,circle,fill=MidnightBlue!6,inner sep=2.6pt},
 d/.style={draw=BrickRed,rectangle,fill=BrickRed!6,inner sep=2.8pt}]
 \foreach \j/\y in {1/1.9,2/0}{
 \node[a] (x\j) at (0,\y) {$x_{\j}$};
 \node[d] (y\j) at (3.2,\y) {$y_{\j}$};
 \node (b\j) at (5.88,\y) {$x'_{\j}$};
 \draw[->,thick,MidnightBlue] (y\j)--node[above]{$U_{\j}^{-1}$}(b\j);}
 \foreach \j in {1,2}{\foreach \k in {1,2}{\draw[->] (x\j)--(y\k);}}
 \node[fill=white,inner sep=2pt] at (1.6,.95) {$W$};
 \draw[->,line width=.85pt] (6.5,.95)--(7.43,.95);
 \node[align=left,anchor=west] at (7.6,.95) {$\det(I+\Pi^{-1}W)$\\[4pt]
 $\quad=1+w_{11}u_1^{-1}+w_{22}u_2^{-1}$\\[4pt]
 $\qquad+\underbrace{(w_{11}w_{22}-w_{12}w_{21})}_{\text{one coefficient}}(u_1u_2)^{-1}$};
\end{tikzpicture}
\caption{A local two-dimensional map followed by separate shifts. On the right the shifts are scalar phases. In a cover, fixing which shifts occur still leaves two ways to connect the occupied inputs to the occupied outputs. Their signed sum enters the second moment before taking the modulus squared.}
\label{p53:fig:site}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Unperturbed permutations & Theorem~\go{random}. For complex coefficients see Proposition~\go{complex} and the \hyperref[p53:proof:acyclic]{conclusion}.\\
Normal quotients & Theorem~\go{regular}. The sequence works for uncountably many coefficients.\\
Tree determinant & Theorem~\go{phase}. Equality with a finite optimization, Corollary~\go{vari}.\\
General group algebra & A second-moment criterion for a given sequence of phased actions, Proposition~\go{general}.\\
Singular pencils & Theorem~\go{singular} removes the inverse assumption for the root law.\\
Small singular values & Theorem~\go{least}. The finite-field count is Lemma~\go{count}.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Prior work.}
Bordenave and Collins \cite{b53-bc} prove strong convergence away from constant vectors. Eigenvalue convergence for nonnormal operators also needs control of small singular values. He and Huang \cite[Sections 3--7]{b53-hh} obtain the oriented Kesten--McKay law for uniform regular digraphs. We use their switch, finite-field reduction and polynomial comparison. In a lift with a separate independent permutation at each entry, one can count independent inputs at a row after deleting one incidence. Here all coordinates undergo one local linear transformation. Its output counts can have deterministic relations, which enter the proof of Lemma~\ref{p53:count}.

In the normal model we use coefficient bounds for stable polynomials related to those of Gurvits \cite{b53-gur} and the multiaffine bounds discussed by Gurvits and Leake\ \cite{b53-cap}. We prove the required two-variable bound below. Boschheidgen \cite{b54-bosch} and Kammeyer \cite{b54-kam} show how strongly approximation can depend on the group, the element and the quotients. The choice of tower in Theorem~\ref{p53:regular} is part of its assertion.

\section{Reduction to a local matrix}\label{p53:sec2}

Rows and columns of the matrix $\Pi-K$ are indexed by $(x,i)$ with $1\le i\le d$ and $x$ in a set of sites. $K$ acts separately at each site. A permutation in coordinate $i$ joins these sites by arrows of colour $i$. We use $\Pi$ for the diagonal matrix of shifts in each of the finite and infinite models. Write
\[
 \mathcal L(K)=\frac1d(\Tr\otimes\tau_F)\log|\Pi-K|
\]
in the free model with identity coefficient trace $\tau_F$ on the free group algebra. Schur elimination at $z\notin\operatorname{spec}D$ gives
\begin{align}
 K(z)&=C+W(zI-D)^{-1}V, \label{p53:pencil}\\
 b\,\tau\log|zI-X|&=\log|\det(zI-D)|+
       d\,\mathcal L(K(z))-d\,\mathcal L(C). \label{p53:pot}
\end{align}
Indeed eliminate in both orders in the matrix with diagonal blocks $zI-D,\Pi-C$ and off-diagonal blocks $-V,-W$. Triangular shears have determinant one by similarity and continuity at the identity. Use multiplicativity of the Fuglede--Kadison determinant \cite{b53-fk}. The same identity holds with normalized finite log determinants, allowing $-\infty$.

In a sequence of finite actions suppose the proportion of sites fixed by any nonidentity reduced word tends to zero. This gives convergence of all normalized $*$-moments to the free values by expanding words. Arbitrary phases on individual lifted arrows preserve the conclusion, since backtracks cancel their phases. Thus all singular laws converge weakly by boundedness. In the random model convergence holds in probability by exposing the successive images of one site. For fixed word length an unintended collision has probability $O(1/N)$. The denominators in \eqref{p53:pot} stay boundedly invertible by hypothesis, so their logarithms converge too.

\begin{lemma}\label{p53:potpass}
For uniformly bounded matrices with $*$-moment convergence, suppose the normalized log determinants at shifts in a countable dense subset of an open set of full area converge to the limiting Brown potential. If that potential is continuous on the open set, the empirical measures converge weakly to Brown measure. The assertion also holds for convergence in probability.
\end{lemma}
\begin{proof}\pf{potpass}
In the probabilistic case extract from each subsequence a further subsequence along which all indicated convergences hold almost surely, using a countable collection of moments. Let $\eta$ be a weak subsequential limit of the eigenvalue laws. Their logarithmic potentials converge to $U_\eta$ in local $L^1$ by truncation of the locally integrable kernel, uniformly in the position of its pole on bounded sets. Extract almost everywhere convergence. Truncating the singular logarithms from below now gives $U_\eta\le U_X$ almost everywhere. At the dense test shifts, truncating the eigenvalue logarithm instead gives $U_\eta\ge U_X$. Upper semicontinuity of $U_\eta$ extends the latter inequality to the open set. Equality almost everywhere and distributional Laplacians identify $\eta$.
\end{proof}

\section{A determinant as a coefficient of a stable polynomial}\label{p53:sec3}
Put independent uniform phases on the arrows of arbitrary permutations. Write $Z_N=\det(\Pi-K)$ and $P_N=\E|Z_N|^2$. We say the actions approach the free action if every fixed nonidentity reduced word fixes a vanishing proportion of sites.

\begin{maintheorem}\label{p53:phase}
For every complex $K$ and every permutation action,
\[
 (2dN)^{-1}\log P_N\ge\mathcal L(K)>-\infty .
\]
For actions approaching the free action, equality holds in the limit and $(dN)^{-1}\log|Z_N|$ converges to $\mathcal L(K)$ in mean square.
\end{maintheorem}

For $t\ge0$ and diagonal $X_0=\operatorname{diag}(x_j)$, $Y_0=\operatorname{diag}(y_j)$ put
\begin{equation}\label{p53:local}
 B_t(x,y)=\det\begin{pmatrix}tI+X_0&iK\\iK^*&tI+Y_0\end{pmatrix}.
\end{equation}
Expanding the diagonal gives
\[
 B_0(x,y)=\sum_{|I|=|J|}c_{IJ}x^Iy^J,\qquad
 c_{IJ}=|\det K_{I^c,J^c}|^2 ,
\]
where $x^I=\prod_{j\in I}x_j$ and the empty determinant is one. Thus $B_t=B_0(x+t,y+t)$. Set $F_t(x,y)=y^{[d]}B_t(x,y^{-1})$ with coordinatewise reciprocals.

\begin{lemma}\label{p53:stable}
$F_t$ is real stable and multiaffine with nonnegative coefficients. In a product of $N$ copies of $F_0$ pair the incoming variable at the head of each arrow with the outgoing variable at its tail, using its colour in each case. Identify the variables of every pair. The coefficient of the product of all $dN$ resulting variables is $P_N$.
\end{lemma}
\begin{proof}\pf{stable}
Put all variables in the open upper half-plane. On changing the sign of the lower block row of \eqref{p53:local} with $y$ inverted, the off-diagonal blocks become adjoints and the imaginary part is positive definite.

Expand $Z_N$ in the entries of $\Pi$. A chosen arrow removes a row at its head and a column at its tail. The remaining minor of the direct sum of copies of $K$ vanishes unless both numbers removed at each site agree. The squared modulus of the coefficient is then the product of the local $c_{IJ}$. Different sets of arrows give orthogonal phase monomials. In $F_0$ the outgoing variables record omitted arrows, so degree one on each pair expresses agreement.
\end{proof}

For $f$ with nonnegative coefficients put $\operatorname{cap}_\alpha f=\inf_{x>0} f(x)/x^\alpha$. Write $H$ for entropy in natural logarithms and $h(p)=H(p,1-p)$.

\begin{lemma}\label{p53:extract}
On a real stable multiaffine polynomial with nonnegative coefficients, extract degree one after identifying a pair of variables with capacity exponents $p,1-p$. The new capacity at the remaining exponents is at least $e^{-h(p)}$ times the old one. The result is stable or zero.
\end{lemma}
\begin{proof}\pf{extract}
Identification, differentiation and specialization at zero preserve stability or give zero by the univariate root condition and passage to limits. At fixed positive remaining variables write the slice $a+bx+cy+exy$. Solving for $y$ gives $ae\le bc$ by stability. Optimizing the common scale at fixed ratio gives
\[
 \inf_{x,y>0}\frac{a+bx+cy+exy}{x^py^{1-p}}
 \le\inf_{x,y>0}\frac{(\sqrt{bx}+\sqrt{cy})^2}{x^py^{1-p}}
 =e^{2h(p)}b^pc^{1-p}\le e^{h(p)}(b+c).
\]
The same bounds at zero coefficients and at the endpoints follow by taking limits in the scale and ratio. Divide by the remaining monomial and take infima.
\end{proof}

For a probability vector $\pi$ on pairs with $c_{IJ}>0$, impose
$\Prb_\pi(j\in I)=\Prb_\pi(j\in J)=p_j$. Define
\[
 \mathcal B(\pi)=H(\pi)+\sum_{I,J}\pi_{IJ}\log c_{IJ}-\sum_j h(p_j).
\]
Weighted arithmetic-geometric mean gives a lower bound of $\exp(H(\pi)+\sum\pi_{IJ}\log c_{IJ})$ for the capacity of $F_0$ at $(p,1-p)$. Capacities multiply for disjoint variables. Hence
\begin{equation}\label{p53:below}
                     \log P_N\ge N\mathcal B(\pi).
\end{equation}

\section{The optimization on the tree}\label{p53:sec4}

Let $H_0$ be the self-adjoint dilation of $\Pi-K$ in the free action, with upper right block $\Pi-K$ and diagonal zero. Write $\nu$ for its spectral law. At one site there are $d$ row and $d$ column coordinates. The internal coupling is $-K$ and each external arrow joins one column to one row. Between sites the graph is the free tree.

\begin{lemma}\label{p53:tree}
For $t>0$ there are positive vectors $x,y$ satisfying
\begin{align}
 x_j\partial_{x_j}\log B_t=y_j\partial_{y_j}\log B_t
    &=p_j=\frac{x_j y_j}{1+x_j y_j},\label{p53:balance}\\
 d\int\log(t^2+s^2)\,d\nu(s)
    &=\log B_t(x,y)-\sum_j\log(1+x_j y_j).\label{p53:energy}
\end{align}
If $\mathcal L(K)$ is finite, then $2d\mathcal L(K)\le\mathcal B(\pi)$ for some feasible $\pi$, and $\nu([-t,t])\le C_1t^\gamma$ for some $\gamma>0$.
\end{lemma}
\begin{proof}\pf{tree}
Use the inverse of $tI-iH_0$ on the tree and its branches. At an arrow of colour $j$, remove the arrow. Take $x_j$ to be the diagonal entry of the branch inverse at the tail column, $y_j$ that at the head row. They are positive since the spectral measures there are symmetric and the integrand reduces to $t/(t^2+s^2)$. Left translation makes the values independent of the site. Eliminating the detached branches adds $x_j$ at the row and $y_j$ at the column. This gives the matrix in \eqref{p53:local}. Restoring the arrow changes the row diagonal of the inverse from $y_j$ to $y_j/(1+x_j y_j)$ by the rank-one inverse formula, and likewise at the column. This proves \eqref{p53:balance}.

On differentiating the right side of \eqref{p53:energy}, all derivatives of $x,y$ cancel by \eqref{p53:balance}. The partial derivative in $t$ is the sum of the full diagonal entries, as on the left. Both sides are $2d\log t+o(1)$ at infinity.

Give the monomials of $B_t$ probabilities proportional to their values at $x,y$. Their two marginal inclusion probabilities at $j$ both equal $p_j$. The right side of \eqref{p53:energy} is the entropy plus the average of the logarithms of the coefficients of $B_t$, less $\sum_j h(p_j)$, since $p_j/(1-p_j)=x_j y_j$. Take a converging subsequence of the distributions as $t\downarrow0$. A monomial whose coefficient tends to zero must have limiting probability zero if the energy is bounded below. Its contribution to the average logarithm has nonpositive upper limit. This proves the inequality.

The recursions are rational. Each branch variable is a diagonal entry of the inverse in \eqref{p53:local} with the added term at that coordinate set to zero. With $u=1/t$ and the unknowns divided by $u$, the equations at $u=0$ set each rescaled unknown equal to one with identity Jacobian after moving the right sides to the left. Clearing denominators gives algebraic germs by the algebraic implicit function theorem. The same holds for $f(t)=\int t^2/(t^2+s^2)\,d\nu(s)$, using the full inverse. The relation extends to all $t>0$ by analyticity. Remove common powers of $t$ so the term at zero is a nonzero polynomial in $f$. Since $f(t)\to0$, zero has some finite multiplicity $k$ in this polynomial. Thus $f(t)^k=O(t)$ and $\nu([-t,t])\le2f(t)$.
\end{proof}

\begin{corollary}\label{p53:vari}
For every complex $K$, the logarithm $\mathcal L(K)$ is finite and continuous in $K$, and
\[
                   2d\mathcal L(K)=\max_\pi\mathcal B(\pi).
\]
\end{corollary}
\begin{proof}\pf{vari}
Take any sequence approaching the free action, for instance finite regular quotients separating longer and longer words. Uniformly over phases the singular laws converge. Truncation gives
\[
 \limsup_N\frac{\log P_N}{2dN}
 \le\limsup_N\sup_{\rm phases}\frac{\log|Z_N|}{dN}\le\mathcal L(K).
\]
The all-arrow monomial has coefficient of modulus one, giving finiteness. Lemma~\ref{p53:tree} gives $2d\mathcal L(K)\le\mathcal B(\pi)$, and \eqref{p53:below} gives the converse for every feasible distribution. A maximizing distribution stays admissible under small changes of the matrix since the minors used stay nonzero. This gives lower semicontinuity. Truncated singular logarithms give upper semicontinuity.
\end{proof}

\section{From the second moment to the logarithm}\label{p53:sec5}

The uniform upper bound just used allows us to dispense with a fourth moment estimate. We record this for the full group algebra.

\begin{proposition}\label{p53:general}
Let $T$ be a square matrix of order $b$ over the complex group algebra of a finitely generated free group. Suppose its logarithmic determinant $L$ is finite for normalized trace. On any sequence of permutation actions approaching the free action, substitute independent uniform phases on the generator arrows and use adjoints on inverse letters. Write $Z_N$ for the resulting determinant. Then
\[
 \frac{\log|Z_N|}{bN}\longrightarrow L\text{ in mean square}
 \quad\Longleftrightarrow\quad
 \liminf_N\frac{\log\E|Z_N|^2}{2bN}\ge L .
\]
The equivalence concerns the tail of the sequence.
\end{proposition}
\begin{proof}\pf{general}
Singular truncation gives $\sup\log|Z_N|\le bNL+o(N)$. Under the right side $Z_N$ is a nonzero Laurent polynomial for all large $N$ and
\[
 \Prb\{\log|Z_N|\ge\tfrac12\log(\E|Z_N|^2/2)\}
 \ \ge\ \frac{\E|Z_N|^2}{2\sup|Z_N|^2}=\exp(-o(N)).
\]
For each phase separately the range of exponents is bounded independently of $N$. Indeed varying one arrow in a word changes each occurrence by rank one. Telescoping with the unchanged prefix at each occurrence puts the whole change in a fixed dimensional column space for that phase. Each entry has bounded Laurent degree, so expansion along a basis of that space proves the assertion.

Expose the phases successively. With all other phases fixed, the centred log modulus is a sum of boundedly many functions distributed individually as $\log|1+r\zeta|$, $0\le r\le1$, with $\zeta$ uniform on the circle. Factor the univariate polynomial and use Jensen's formula. These terms are bounded above by $\log2$ and have uniformly bounded second moments by their cosine series. The logarithm is square integrable by induction, since the circle mean is bounded above and bounded below by the log modulus of a nonzero coefficient polynomial minus a degree-dependent constant, by the same factorization. Exceptional zero slices have measure zero.

Each martingale difference is an average of such centred functions over unexposed variables. It has uniformly bounded upper endpoint and conditional second moment. Hence its conditional exponential moment at $0\le s\le1$ is at most $\exp(C_1s^2)$ by Taylor's inequality. The variance of the sum is $O(N)$, and an upward deviation by $\epsilon N$ has probability at most $e^{-c_\epsilon N}$. The displayed lower probability forces the means divided by $bN$ to tend to $L$. The converse is Jensen's inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p53:phase}]\pf{phase}
Apply \eqref{p53:below}, Corollary~\ref{p53:vari} and Proposition~\ref{p53:general} to $\Pi-K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p53:regular}]\pf{regular}
Start with any sequence of finite quotients $Q=F/R$ eventually refining every finite quotient. Give the generator arrows of $Q$ independent uniform phases. For the original free basis, \eqref{p53:pot}, Theorem~\ref{p53:phase}, Corollary~\ref{p53:vari} and Lemma~\ref{p53:potpass} give weak convergence in probability. The required moment convergence follows by expanding the uniformly bounded inverses via polynomial approximation of the reciprocal on a common compact positive interval for $(\Pi-C)^*(\Pi-C)$. In particular the expected eigenvalue measures converge.

Consider a free tuple generating a subgroup $G$. On every left coset of its image in $Q$, for all sufficiently fine $Q$, the phased word permutations again have independent uniform phases. To see this, take the finite connected union of the based word loops in the Schreier graph of $G$. Its fundamental group injects with image $G$. Complete the partial permutation of each colour to a permutation of its vertices. The resulting finite cover represents a finite-index subgroup $J$ with $G$ a free factor, by a spanning tree. Eventually $R$ lies in the normal core of $J$. Above the graph of $J$, make all phases on lifts of a spanning tree one by a diagonal gauge, fixed at one above the basepoint. Conditional on those tree phases, the remaining phases are still independent uniform. These are the phases of the corresponding basis of $J$ acting on the fibre $J/R$.

Complete the given tuple to a basis of $J$. The change of basis on phases is an automorphism of the torus, since the word substitutions are monomials and the inverse substitutions cancel by backtracking. Hence it preserves Haar measure. Restrict to the image of $G$ and use left translation for each coset. Independence across cosets is unnecessary for expectation. The coset actions approach the free action of $G$, proving convergence of the expected measures for this tuple as well.

For a fixed $Q$ of order $q$ replace the circle by the $M$th roots of unity. Let $a_j$ be the original generators, $r$ their number, and take the image of $F$ under
\[
 a_j\longmapsto(\delta_{(1,j)},\bar a_j)
 \quad\text{in}\quad
 (\Z/M\Z)^{Q\times [r]}\rtimes Q ,
\]
where $Q$ acts by left translation. The image refines $Q$. Right shifts on the entire group consist of copies of the regular action of the image. At $(v,x)$ the shift adds $\delta_{(x,j)}$ to $v$ and sends $x$ to $x\bar a_j$. Fourier decomposition in $v$ therefore gives the phase average as the eigenvalue law of one finite regular quotient, including for inverses and \eqref{p53:input}.

Enumerate all tuples, sizes and a compact exhaustion of the coefficient sets. For the inverse bound use sublevel sets of the supremum of the norms of the inverses, assigning infinity at singular substitutions. These sets are closed by the inverse perturbation inequality. Also bound the entries and take $\rho(C)\le1-1/k$ at level $k$. At each stage first intersect the preceding kernel with the next listed finite quotient kernel, using all such kernels successively. At this fixed $Q$ the empirical measure is continuous in phases and coefficients by continuity of polynomial roots. In the bounded Lipschitz metric, grid averages thus approximate circle averages uniformly on each compact test. Take $M$ large enough for error below $1/n$ on the first $n$ tests. The preceding convergence for continuous phases applies along the intermediate quotients. This gives the asserted single chain.

One may impose $M\ge nq$ as well. The image above is precisely $F/([R,R]R^M)$. Indeed on $R$ the lamp coordinate records the signed traversal counts of the edges of the Cayley graph of $Q$ modulo $M$. A spanning tree identifies the non-tree counts with coordinates of the abelianization of $R$, and conservation determines the tree counts. The kernel is therefore $[R,R]R^M$. Thus the same tower gives Theorem~\ref{p54:normal} on simultaneous algebraic multiplicities for arbitrary matrices over $\C F$.
\end{proof}

\begin{corollary}\label{p53:brownformula}
For every complex choice in \eqref{p53:input}, the Brown measure is the distributional Laplacian divided by $2\pi$ of the potential in \eqref{p53:pot} divided by $b$, with each $\mathcal L$ given by the finite optimization of Corollary~\ref{p53:vari}. This includes all masses at eigenvalues of $D$ by taking the distribution on the entire plane.
\end{corollary}
\begin{proof}\pf{brownformula}
The formula holds away from a finite set. Brown potentials are locally integrable, so this determines the distribution everywhere.
\end{proof}

\section{Approximate null vectors of the permutation model}\label{p53:sec6}

We now remove all phases. Let $K$ have strongly connected directed support, with an arrow $j\to i$ when $K_{ij}\ne0$. Assume the support is neither a single directed cycle nor the isolated one-vertex graph, and $I-K$ is invertible. Put $B=\Pi-K$, where $(U_i x_i)(s)=x_i(\sigma_i(s))$ with the $\sigma_i$ independent uniform permutations. The equation at a site is
\begin{equation}\label{p53:site}
  Y(s)=KX(s)+F(s),\qquad Y_i(s)=X_i(\sigma_i(s)).
\end{equation}
It is useful to regard $(s,i)$ as the incoming end of the arrow carrying $X_i(s)$, with outgoing end at $\sigma_i^{-1}(s)$. The same notation will apply to several right sides, so that a letter $X_i(s)$ can be a vector.

\begin{maintheorem}\label{p53:least}
With singular values in increasing order there is a constant $a>0$ such that $\Prb(s_2(B)\le N^{-a})=o(1)$. Suppose also that $K$ has algebraic entries and
\begin{equation}\label{p53:nonres}
               \det(I-K^{\otimes j})\ne0,\qquad 1\le j\le d .
\end{equation}
Then for each $\epsilon>0$, $\Prb(s_1(B)\le e^{-\epsilon N})=o(1)$.
\end{maintheorem}

\begin{lemma}\label{p53:expand}
For complex scalar letters let $S_u$ be the set of arrows with modulus at least $u$. There are constants $\eta,\delta,c>0$ and $A>1$ such that, with probability tending to one, all solutions with $\|F\|_\infty\le cu$ satisfy
\[
 |S_{u/A}|\ge(1+\eta)|S_u|,\qquad 1\le|S_u|\le\delta N .
\]
Over a field with the same support, suppose the letters are vectors and $F$ is supported on a fixed bounded set of sites. With probability tending to one no solution has between one and $\delta N$ letters outside a given linear subspace if the exceptional sites are the only ones where $F$ can be nonzero. This holds simultaneously for all the subspaces.
\end{lemma}
\begin{proof}\pf{expand}
For any small fixed $\alpha>0$, with probability tending to one every set of $u\le 2\delta N$ sites spans at most $(1+\alpha)u$ arrows. Indeed for $k$ prescribed internal arrows, summing over their tails and colours costs at most $2^{du}$ choices and the probability of the specified targets lying inside is at most $(u/N)^k$. After choosing the sites the bound sums to at most $\sum_{u\le2\delta N}(C_2(u/N)^\alpha)^u=o(1)$. For bounded $u$ and a fixed exceptional set, with the same high probability any set containing $f$ exceptional sites spans at most $u-f$ arrows. There are $O(N^{u-f})$ choices and one extra arrow costs an additional power of $N^{-1}$.

Mark the arrows of $S_u$. Call an incident site exceptional if it meets an arrow of $S_{u/A}\setminus S_u$. At every other incident site the marked degree, counting both ends, is at least two. At degree two the site either has two entrances and no exit or it has one entrance of colour $j$ and one exit, and column $j$ has only that one nonzero entry. Indeed without a marked entrance all outputs have size below $u$ for $A$ large and $c$ small. With a single marked entrance every nonzero entry of its column gives an output above $u/A$, hence marked. Use the smallest nonzero modulus in $K$ in choosing $c$ and $A$. The identical degree assertions hold modulo a subspace away from the prescribed exceptional sites.

A chain of consecutive one-entrance one-exit sites has length at most $d$. Repetition of a colour would give a closed deterministic cycle, excluded by the support hypothesis. If $s$ arrows meet $v$ sites, $f$ of them exceptional, and $h$ nonexceptional sites have degree at least three, following each arrow backwards gives
\[
 s\le d(d+1)(h+f),\qquad 2s\ge2v+h-f.
\]
Thus $v\le(1-c_0)s+f$ for a constant $c_0>0$. The first counting estimate forces $f\ge c_0s/2$ on choosing $\alpha$ small. Each newly admitted arrow accounts for at most two such sites. This proves growth. In the field case it leaves only bounded $s$. Then $s\le v-f$ contradicts the last bound for $v$.
\end{proof}

\begin{lemma}\label{p53:types}
With probability tending to one, simultaneously for all finite labellings of the arrows with at most $\lfloor\log\log N\rfloor$ symbols, the empirical laws at a uniform site satisfy
\[
 \sum_i H(X_i)-H(X)\le H(Y\mid X)+o(1).
\]
For a fixed alphabet the error is $O(\log N/N)$.
\end{lemma}
\begin{proof}\pf{types}
For a prescribed empirical joint law $\lambda$ of $(X,Y)$, with common input and output marginals $\mu_i$ in colour $i$, the expected number of such labellings equals $M(\lambda)/\prod_i M(\mu_i)$ where $M(\mu)=N!/\prod_a(N\mu(a))!$. Count all site assignments and the probability that every permutation matches. For an alphabet of size $q$, Stirling errors and the log number of type lists are $O(q^{2d}\log N)$. Use a union bound.
\end{proof}

\begin{lemma}\label{p53:atoms}
For a fixed sufficiently large $a_0$, with probability tending to one all unit vectors with $\|BX\|\le N^{-a_0}$ satisfy
\[
 \max_i\sup_{w\in\C}N^{-1}\#\{s:|X_i(s)-w|\le N^{-a_0}\}=o(1).
\]
The assertion also holds for $B^*$.
\end{lemma}
\begin{proof}\pf{atoms}
Work on the preceding events. Choose $\beta>0$ so that $A^\beta<1+\eta$, and take $a_0>2+1/\beta$. Maximize $u^\beta |S_u|$ at $u=l$. The largest coordinate gives $l\ge(dN)^{-1/2-1/\beta}$, hence $|S_l|>\delta N$ and $|S_{Rl}|\le dNR^{-\beta}$ for $R\ge1$. Divide by $l$ and take a weak limit of offending joint laws. The resulting random vectors $X,Y$ satisfy $Y=KX$ and $\law(Y_i)=\law(X_i)$. Some marginal has positive mass on $|x|\ge1$ and a marginal has an atom, since the offending disks have shrinking radii after rescaling and their centres stay bounded.

Apply Lemma~\ref{p53:types} before passage to the limit to any fixed quantization with null cell boundaries. Use translated square grids of mesh $2^{-m}$ in a box of radius $2^m$ with a single outside cell. The conditional entropy is bounded independently of $m$. Given the cells of the inputs inside the box the outputs have only boundedly many possible cells by linearity. Outside, the entropy cost is $O(m2^{-m\beta})$. The left side is the relative entropy from the product of the input marginals on the grid. Its boundedness implies that the joint law of $X$ is absolutely continuous with respect to that product. Indeed approximate any Borel set in both measures by unions of grid cells and use the binary relative entropy bound.

Whenever $Y_i$ takes an atomic value every contributing $X_j$ takes an atomic value almost surely on this event. Under the product measure, fixing the other coordinates forces $X_j$ to one value and its nonatomic part gives that value zero mass. Thus atomic masses are nonincreasing along arrows of the support and coincide by connectivity. Denote the common mass by $a$. The indicators of atomic values of $Y_i$ and each contributing $X_j$ coincide almost surely. Apply the type inequality to the indicators by approximation by continuity sets in each colour. It says $\sum H(X_i^{\rm at})\le H(X^{\rm at})$ since the output indicators are determined. The input indicators are therefore independent. At a row with two nonzero coefficients they also coincide, so $a=1$ since some marginal has an atom.

Now the grid conditional entropy tends to zero. Retain finitely many input tuples of total mass at least $1-\epsilon$. Their cells eventually distinguish the tuples. Conditioning on membership costs at most $h(\epsilon)$ for small $\epsilon$, and on the complement the preceding cell bound costs $O(\epsilon)+o(1)$. Consequently the coordinates of $X$ are independent. The largest point probability cannot increase on adding an independent summand. Connectivity again gives a common maximum. At a branching row equality forces the support of every other summand to be finite, since the first summand has only finitely many maximizers. Two independent summands with the common maximum $m_0$ giving that maximum in the convolution must each be uniform on $1/m_0$ points. Indeed each support fits in a translate of the other's maximizing set, and the same holds after fixing any further summands.

For completeness, all the supports are finite. Finiteness propagates backwards from a finite output since a sum of independent discrete variables contains a translate of each support. Cardinalities then cannot decrease along any arrow. In $\C$ a sum of finite sets with at least two points each strictly increases cardinality by ordering along a generic real direction. Thus all marginals are point masses. Their vector satisfies $(I-K)x=0$, contradicting the mass away from zero. Apply the argument also to $K^*$ and inverse permutations.
\end{proof}

\section{A count with balanced histograms}\label{p53:sec7}

In this section the entries of $K$ are in $\F_p$ with $p>d+1$. Keep the support hypotheses and \eqref{p53:nonres}. Use letters in $E=\F_p^r$, $q=p^r$, with $r$ fixed. The right side $F$ in \eqref{p53:site} is deterministic and supported on boundedly many sites. Rank $r$ means that the $dN$ input vectors span $E$.

\begin{lemma}\label{p53:uniform}
Except on an event of probability $o(1)$, every solution of rank $r$ has all symbol counts in each colour within $C_3\sqrt{N\log N}$ of $N/q$. The exceptional probability is uniform for fixed bounds on the support of $F$.
\end{lemma}
\begin{proof}\pf{uniform}
The type bound and $H(Y\mid X)=O(\log N/N)$ give distance $O(\sqrt{\log N/N})$ of the input law from the product by Pinsker's inequality. Any limit has independent inputs with the output laws equal to the respective input laws. Entropy of a sum is at least that of each independent summand, so the entropies agree throughout. At a branching row, equality makes each summand invariant under translations by differences from the other supports. Indeed equality means the sum is independent of the other summands jointly. Hence the law is uniform on a coset of a subspace, the common span of support differences. More explicitly the span of differences of an output is the sum of the input spans, so connectivity gives one common span $E_0$ since the coefficients are nonzero prime-field scalars. Uniformity propagates to all rows. Modulo $E_0$ the coset representatives solve $(I-K)x=0$. If $E_0$ is proper, full rank gives a positive but vanishing fraction outside it, impossible by Lemma~\ref{p53:expand}.

The maximum modulus $\rho_0$ of a nontrivial Fourier coefficient of any marginal therefore tends to zero. Each branching row has maximum at most $\rho_0^2+O(\sqrt{\log N/N})$. Follow singleton rows backwards until reaching a branching row. This takes at most $d$ steps, so the same bound applies to $\rho_0$ itself. Fourier inversion proves the estimate.
\end{proof}

For $x\in E^d$ let $a(x)$ concatenate the indicator vectors of all nonzero symbols in each coordinate. It lies in $\Z^s$ with $s=d(q-1)$. For uniform $x$, set $A=a(x)$ and $B_0'=a(Kx)$. Write $\mu$ for their common mean and $\Sigma=\operatorname{Cov}(A)>0$. A singleton row of $K$ copies a symbol after permuting its values by a scalar.

\begin{lemma}\label{p53:difference}
The differences $a(x)-a(Kx)$ generate $\Z^s$. In the linear regression of $B_0'-\mu$ on $A-\mu$ the matrix $T$ copies the singleton rows and vanishes at every branching row. In particular $T$ is nilpotent.
\end{lemma}
\begin{proof}\pf{difference}
A branching sum is independent of any one input, which gives the regression. The singleton rows have no directed cycle. To prove the lattice assertion, use a character of $\Z^s$ trivial on the differences. Its coordinate functions $f_i:E\to\mathbb R/\Z$ satisfy $f_i(0)=0$ and
\[
                 \sum_i f_i(x_i)=\sum_i f_i((Kx)_i).
\]
Move singleton terms to the left. To isolate the new function $g_j$ of $x_j$, take one finite difference for each branching row, in a direction killing that row with arbitrary prescribed $j$th component. Follow by one further difference only in coordinate $j$. The result is zero, so $g_j$ has differences of order $1+$ the number of branching rows identically zero. Substitution back along the acyclic singleton dependencies gives the same assertion for all $f_i$.

A function with values in $\mathbb R/\Z$, zero at zero, whose differences of order $k+1$ vanish for $k<p$, is an ordinary polynomial of degree at most $k$ over $\F_p$ with values embedded additively as $p$-torsion. Indeed its $k$th difference is a constant symmetric multiadditive form. Subtract the form on the diagonal divided by $k!$ in the $p$-torsion group and descend in $k$. Thus the character identity is a polynomial identity since each variable degree is less than $p$. In homogeneous degree $j>0$ the polynomial on the left is invariant under $K\otimes I_r$. By polarization its form is fixed by the corresponding tensor power, impossible by \eqref{p53:nonres} unless zero. Setting all but one input to zero finishes the proof.
\end{proof}

\begin{lemma}\label{p53:count}
Count solutions whose input counts satisfy Lemma~\ref{p53:uniform}, without a rank requirement. Their expected number is at most $1+o(1)$. Prescribe $k$ matches $\sigma_i(s_j)=t_j$ of one colour, with the $2k$ sites distinct. Conditional on these matches, the expected number with any prescribed list of values of $X_i(t_j)$ is at most $q^{-k}+o(1)$. The bounds are uniform for fixed $k$ and bounded support of $F$.
\end{lemma}
\begin{proof}\pf{count}
Generate the $X(s)$ independently and uniformly on $E^d$ and form $Y=KX+F$. Let $a_*,b_*$ be the sums of their respective indicator vectors and put
\[
 u=(a_*-N\mu)/\sqrt N,\qquad v=(a_*-b_*)/\sqrt N.
\]
For a vector of counts let $M_i$ be the corresponding multinomial coefficient in colour $i$, including the missing zero count. The desired expectation without pins is
\begin{equation}\label{p53:clt}
 \E\left[{\bf1}_{v=0}{\bf1}_{\rm counts}\,
     q^{dN}\prod_i M_i^{-1}\right].
\end{equation}
Indeed equality of histograms is necessary and the product of reciprocal multinomials is the probability of matching them. On the indicated count range Stirling's formula gives, uniformly,
\[
 q^{dN}\prod_i M_i^{-1}
 =(1+o(1)) N^{s/2}/\phi_\Sigma(u),
\]
where $\phi_\Sigma$ is the centred Gaussian density of covariance $\Sigma$.

Condition on the letters at any bounded number of exceptional sites, including the support of $F$. On ordinary sites consider the centred joint increments of $(a_*,a_*-b_*)$. Their Gaussian limit has the form
\begin{equation}\label{p53:gauss}
             (U,(I-T)U-R),
\end{equation}
where $U$ has density $\phi_\Sigma$ and $R$ is an independent centred Gaussian on a subspace $L\subseteq\mathbb R^s$, possibly zero. Denote its density in orthonormal coordinates of $L$ by $\psi$, using mass one for dimension zero. The regression in Lemma~\ref{p53:difference} gives this decomposition. It suffices to use a local limit theorem in the span of these increments, with the lattice generated by differences of possible increments.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small}]
\draw[->] (-.45,0)--(5.6,0) node[right]{$u$};
\draw[->] (0,-.45)--(0,3.05) node[above]{$v$};
\foreach \i in {0,...,7}{\foreach \j in {0,...,4}{
\fill[black!53] (.68*\i+.19*\j,.6*\j) circle(1.3pt);}}
\draw[MidnightBlue,line width=1pt] (0,0)--(4.76,0);
\foreach \i in {0,...,7}{\fill[MidnightBlue] (.68*\i,0) circle(2.3pt);}
\draw[->,thick] (5.15,1.55)--(6.85,1.55);
\node[align=left,anchor=west] at (7,1.55) {$v=0\quad\Longrightarrow\quad u=(I-T)^{-1}R$\\[8pt]
 $\displaystyle\int_L\frac{\phi_\Sigma((I-T)^{-1}r)}{\phi_\Sigma((I-T)^{-1}r)}\,\psi(r)\,dr=1$};
\end{tikzpicture}
\caption{Projection onto histogram differences has lattice index one. On the horizontal slice the matching probability cancels the input density. The remaining integral is on the support of the regression error, even if some output counts agree identically.}
\end{figure}

We give the lattice and uniformity details. Projection to the difference coordinates maps the lattice onto $\Z^s$ by Lemma~\ref{p53:difference}, since the zero input gives zero difference. Lift its standard basis and extend by a lattice basis of the kernel. In these coordinates the first $s$ lattice directions record the difference exactly. If $l=\dim L$, the remaining $l$ coordinates run on a full translated mesh of size $1/\sqrt N$ when $v=0$. The exceptional sites shift the prescribed unscaled difference by a bounded integer vector. The first coordinate $u$ may also have a shift transverse to the ordinary span of size $O(1/\sqrt N)$.

For these coordinates the usual Gaussian lattice formula has relative error $o(1)$ uniformly within $O(\sqrt{\log N})$ of the scaled centre. Indeed the ordinary law has finite support, nonsingular covariance in its span and differences generating the coordinate lattice. Tilt by the exponential of a linear form to put the target at the mean. The parameter is the inverse covariance times the per-site displacement plus its quadratic error. Undoing the tilt gives the Gaussian exponential with log error $O((\log N)^{3/2}/\sqrt N)$. Fourier inversion at the mean has only one maximum in a period cell. Off a fixed neighbourhood the modulus is bounded below one uniformly under the small tilts. At frequency $t/\sqrt N$ the centred integrand converges to the Gaussian transform and is bounded by $e^{-c|t|^2}$ there. This gives the stated formula, also after removing a bounded number of sites.

In \eqref{p53:clt} the factor $N^{s/2}$ cancels the mesh in $v$. In the Gaussian law \eqref{p53:gauss} use coordinates $(v,R)$ instead of $(U,R)$. The Jacobian is $|\det(I-T)|=1$. Since the first $s$ lattice coordinates are precisely $v$ after scaling, changing the remaining coordinates to $R$ changes both the density and the integration element by reciprocal factors. The integral on $v=0$ after division by $\phi_\Sigma(u)$ is therefore $\int_L\psi=1$. This also bounds the truncated sum by $1+o(1)$. Indeed the bounded exceptional shifts change the log density and the log Stirling factor by $O((1+\sqrt{\log N})/\sqrt N)$ on the indicated range, where $v$ is fixed and $u=O(\sqrt{\log N})$. The remaining Gaussian Riemann sum is bounded by the full sum on a translated lattice of vanishing mesh. This argument includes dimension zero.

For the prescribed matches also fix the letters at the $2k$ sites. At compatible values the conditional matching probability is multiplied by
\[
              (N)_k\Big/\prod_{a\in E}(n_a)_{k_a}
              =q^k(1+o(1)),
\]
with falling factorials, input counts $n_a$ and pinned counts $k_a$. The prescribed $X_i(t_j)$ and $Y_i(s_j)$ have probability $q^{-2k}$ under the independent site sampling, since each row is nonzero. Use the uniform bound just proved conditional on these sites. This gives $q^{-k}+o(1)$.
\end{proof}

\section{Switching one permutation}\label{p53:sec8}

Fix a colour $i$ and two sites $s,t$. Write $a_{st}$ for the difference of their basis vectors in that row colour, and $b_{st}$ for the column difference at $\sigma_i(s),\sigma_i(t)$. Swapping the images changes $B$ to $B'=B-a_{st}b_{st}^{\,t}$. The superscript $t$ denotes transpose. On invertibility put $G=B^{-1}$.

\begin{lemma}\label{p53:border}
Under the algebraic hypotheses of Theorem~\ref{p53:least}, for a uniform distinct pair independent of the permutations and each $\kappa>0$,
\[
 \Prb(B\text{ singular})+
 \Prb(B\text{ invertible},\ |1-b_{st}^{\,t}Ga_{st}|\le e^{-\kappa N})=o(1).
\]
\end{lemma}
\begin{proof}\pf{border}
First work over a prime field satisfying the conditions of the preceding section. Apply Lemmas~\ref{p53:uniform} and \ref{p53:count} with $r=1,F=0$. On the event of Lemma~\ref{p53:uniform}, singularity gives at least $p-1$ counted solutions. Thus its probability is at most $1/(p-1)+o(1)$.

Take disjoint lists $x_0,\ldots,x_l$ and $y_0,\ldots,y_l$ of distinct sites. Let $L_x,R_x$ have columns $a_{x_jx_0},b_{x_jx_0}$ for $1\le j\le l$ and use the same notation for $y$. On invertibility the unique solution of $BZ=(L_x,L_y)$ has rank $2l$. Apply Lemma~\ref{p53:uniform} before exposing the images of the lists. Except with probability $O_l(1/N)$ those images avoid both lists. By the pinned count in Lemma~\ref{p53:count}, each assignment of values of the solution at the images in the selected colour has probability on the retained invertible event bounded by its uniform probability plus $o(1)$, conditionally on the pins. There are only boundedly many assignments at fixed $p,l$. Under uniform assignment the matrix
\[
                 M=R_x^tG L_y+(R_y^tG L_x)^t
\]
is uniform of order $l$, as the first term is uniform independently of the second. Thus the probability of singular $M$ together with invertible $B$ is at most $\sum_{j=1}^l p^{-j}+o(1)$.

Return to the number field of the entries and let $m$ clear their denominators. Write $A=mB$. Suppose all cross pairs of the lists meet the event in the statement. If $B$ is invertible then all entries of $M$ are bounded by $4e^{-\kappa N}$. Indeed for $g(s,t)=b_{st}^tGa_{st}$ the $(j,k)$ entry is
$g(x_j,y_0)+g(x_0,y_k)-g(x_j,y_k)-g(x_0,y_0)$.
The algebraic integer
\[
 J=\det\begin{pmatrix}
 A&0&L_y\\
 0&A^t&R_y\\
 R_x^t&L_x^t&0
 \end{pmatrix}
 =(\det A)^2\det(-M/m)
\]
has conjugates bounded by $C_l C_4^N$ by Hadamard's inequality, with $C_4$ independent of $l$. Only $O(l)$ rows are changed by the borders. At the indicated embedding the Schur formula gives the additional factor $e^{-l\kappa N}$ after enlarging constants. Choose $l\kappa$ larger than the field degree times $\log C_4$. Then the absolute norm is below one, forcing $J=0$. Thus $(\det A)J=0$ also allowing singular $B$.

Reduce at arbitrarily large degree-one primes, excluding divisors of the denominators, nonzero entries and determinants in \eqref{p53:nonres}. Such primes exist by using an integral primitive element and prime divisors of values of its minimal polynomial. For a nonconstant polynomial $f$ with integer coefficients and $f(0)=a\ne0$, the integers $f(aLt)/a$ are one modulo $L$ and unbounded for integer $t$, giving primes outside any finite list. Reduction bounds the probability of a bad rectangle by $2/(p-1)+o(1)$. Take $N$ and then $p$ to infinity.

Given the permutations, put zeros on the diagonal of the bad pair indicator. Two applications of Jensen show that uniformly sampled independent lists form a bad rectangle with probability at least the pair density to the power $(l+1)^2$. Repeated sites cost $O_l(1/N)$. Average and use Jensen again.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p53:least}]\pf{least}
Use a uniform pair $s,t$. Choose a least right singular vector $v$ from the original permutations and a least left singular vector $u$ from the switched ones, with fixed tie rules. Then
\[
        |u^*a_{st}|\,|b_{st}^t v|\le s_1(B)+s_1(B').
\]
With $a>2a_0+1$ the event that both minima are below $N^{-a}$ has probability $o(1)$. Indeed one of the two differences must be at most $N^{-a_0}$ on that event. For the input condition on the original permutations, so the images are a uniform pair. For the output condition on the switched permutations, independent of $s,t$. Apply Lemma~\ref{p53:atoms} on each side. Since $s_1(B')\le s_2(B)$ this proves the first part, with weak inequalities as well.

When $s_1(B)>N^{-a}$ and the pair is good in Lemma~\ref{p53:border} for $\kappa=\epsilon/2$, the rank-one inverse formula gives
$\|(B')^{-1}\|\le N^a+2N^{2a}e^{\epsilon N/2}<e^{\epsilon N}$
for large $N$. Use this implication starting with $B'$ and switching back. If $s_1(B)\le e^{-\epsilon N}$ either both minima are at most $N^{-a}$ or the reverse pair is bad. Both probabilities tend to zero.
\end{proof}

\section{The singular logarithm}\label{p53:sec9}

\begin{lemma}\label{p53:polynomial}
For an algebraic matrix $K$ satisfying the hypotheses of Theorem~\ref{p53:least} including \eqref{p53:nonres},
\[
             (dN)^{-1}\log|\det(\Pi-K)|\longrightarrow \mathcal L(K)
             \quad\text{in probability}.
\]
\end{lemma}
\begin{proof}\pf{polynomial}
Write $\nu_N$ for the empirical spectral measure of the self-adjoint dilation and choose $M_0$ bounding all the norms. For a polynomial $f$ of degree at most $l\ge1$, with supremum norm on $[-M_0,M_0]$, we have
\[
 \left|\E\int f\,d\nu_N-\int f\,d\nu\right|\le C_5 l^4\|f\|_\infty/N.
\]
We apply the interpolation of \cite[Lemma 7.1]{b53-hh}. In the trace expansion, a walk pattern with $v$ distinct sites and $h_i$ distinct consistent matches in colour $i$ has factor $(N)_v/(N\prod_i(N)_{h_i})$. The other factors are fixed entries and the trace convention. Internal steps do not change site. Connectivity implies $v\le1+\sum_i h_i$. For $N>l$ the difference times $Q(1/N)$ is therefore $P(1/N)$, with
\[
 Q(x)=\prod_{i=1}^d\prod_{j=0}^{l-1}(1-jx),\qquad
 \deg P\le dl,\qquad P(0)=0.
\]
The last equality follows by fixed moment convergence. On $[0,1/n_0]$ with $n_0=\lceil C_6 l^2\rceil$ and $C_6$ sufficiently large, $1/2\le Q\le1$. Every point is within $n_0^{-2}$ of zero or a sample $1/n$ in the interval. Markov's inequality $\|P'\|\le2n_0(dl)^2\|P\|$ and absorption give $\|P\|\le4\|f\|_\infty$. Use the derivative estimate again at zero, with the trivial estimate for $N<n_0$.

Majorize the indicator of $[-t,t]$ by a tent with plateau and support in $[-2t,2t]$, of Lipschitz constant $1/t$. Its Bernstein polynomial of degree $l$ on the norm interval is bounded by one with error $O(1/(t\sqrt l))$ by the binomial variance. By Lemma~\ref{p53:tree} and Corollary~\ref{p53:vari}, taking $l=\lfloor N^{1/8}\rfloor$ gives
\[
 \E\nu_N([-t,t])\le C_7(t^\gamma+N^{-1/32})
                  \quad(N^{-1/32}\le t\le1).
\]
Integrate against $dt/t$ up to fixed $\delta$ to get $O(\delta^\gamma)+o(1)$. Below $N^{-1/32}$ use the endpoint bound times $a\log N$ down to $N^{-a}$. Below that Theorem~\ref{p53:least} leaves at most one singular value with high probability and its negative log divided by $N$ tends to zero in probability. This gives the assertion by weak convergence and truncation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p53:random} for algebraic coefficients]\pf{random}
Order the strongly connected components of the nonzero rational entries of $K(z)$ from \eqref{p53:pencil}. Both determinants factor over the diagonal blocks, by triangularity and the block triangular determinant formula \cite[Theorem 3.14]{b54-luck}. All free blocks are injective of determinant class by Corollary~\ref{p53:vari}. Away from finitely many shifts the support is fixed. Condition \eqref{p53:nonres} on each block fails at only finitely many further shifts since at infinity the limit is a diagonal block of the same block triangular decomposition of $C$, of spectral radius less than one. An isolated coordinate with zero block gives determinant of modulus one.

For a directed cycle block with weight product $c(z)$ the finite determinant in modulus is $|\det(I-c(z)P)|$ for a single uniform permutation $P$, by elimination. Exclude $|c(z)|=1$, a set of area zero since $|c(\infty)|<1$. Off that set weak convergence to uniform circle measure gives the free log determinant, by the same elimination with the product of the free generators. For every other component at algebraic shifts outside the exceptional sets apply Lemma~\ref{p53:polynomial}. Thus \eqref{p53:pot} gives convergence in probability on a countable dense subset of an open set of full area. The potential is continuous there by Corollary~\ref{p53:vari}. Moment convergence for \eqref{p53:input} follows by the inverse approximation in the proof of Theorem~\ref{p53:regular}. Apply Lemma~\ref{p53:potpass}.
\end{proof}

\section{Complex coefficients and short paths}\label{p53:sec10}

The field norm in Lemma~\ref{p53:border} applies at a fixed shift. For arbitrary complex coefficients we shall use variation in the shift. The key point is that taking a rectangle of side $l+1$ amplifies a small ratio to its $l$th power, while a polynomial representing the bordered determinant still has degree bounded by a constant times $N$ independently of $l$. We first find a coefficient that cannot be too small. To avoid any separation hypothesis on sums of complex numbers, we expose the paths contributing to this coefficient at random.

Put $t=1/z$. In this section $K=K(1/t)$ denotes a strongly connected block of the rational matrix in \eqref{p53:pencil}, with branching and with acyclic support at $t=0$. Fix a colour $i$. We read matrix products from row to column, so a transition $j\to k$ now uses $K_{jk}$, reversing the earlier support graph. For each nonzero entry give the transition cost $r_{jk}$, its order at zero, and leading coefficient $w_{jk}\ne0$. Every cycle costs at least one. A path starting in colour $i$ is encoded by its successive new colours, each step of colour $k$ sending its site $u$ to $\sigma_k^{-1}(u)$. In particular, between sites $u,v$ we have
\begin{equation}\label{p53:paths}
 (\Pi B^{-1})_{(u,i),(v,i)}
 =[(I-K\Pi^{-1})^{-1}]_{(u,i),(v,i)}
 =\sum_{\gamma:u\to v}\prod_{j\to k\text{ in }\gamma}K_{jk},
\end{equation}
where the initial and final colours are $i$. This is a formal series because the constant matrix in this coordinate has acyclic support. Each coefficient uses finitely many paths.

There is a number $\alpha>1$ such that the number of colour strings of cost at most $m$ is $O(\alpha^m)$, and at some cost in $[m,m+c]$ at least $c_1\alpha^m$ strings go from $i$ to $i$, for fixed $c,c_1>0$ and all large $m$. Indeed replace a step of positive cost by a chain of unit steps, keeping zero steps. Between successive unit steps the zero paths form a finite set. Use the graph whose vertices are unit edges, with one transition for each intervening zero path, including the empty path. It is strongly connected by the original strong connectivity. Its spectral radius exceeds one since iterated choices of two different returns at a branching vertex give exponential growth at bounded cost per choice. Perron--Frobenius on its cyclic classes gives both estimates, by adjoining the initial and final zero paths. The upper estimate applies also in reverse, and every string has length $O(m+1)$.

\begin{lemma}\label{p53:hit}
Mark a fixed number of distinct sites. For each ordered pair of different marks and each colour string from $i$ to $i$ of cost at most
$T=\lfloor\log_\alpha N\rfloor+C$, record whether the path goes from the first mark to the second. For fixed integer $C$ the joint law of these indicators differs in total variation by $o(1)$ from independent Poisson variables of means $1/N$, one per string and ordered pair.
\end{lemma}
\begin{proof}\pf{hit}
Write $h=\lfloor(2/3)\log_\alpha N\rfloor$. Split each string at the first prefix having cost at least $h$. Strings of cost below $h$ or with empty suffix can be ignored. There are $O(N^{2/3})$ of them and each hits a prescribed different site with probability at most $1/(N-1)$ by conjugation invariance. The two string lists are prefix trees read from the start and suffix trees read backwards from the end. The first have $O(N^{2/3})$ nodes and the second $O(N^{1/3})$. For the latter count one may allow any starting colour of the suffix. A reversed string is stored just once at each root, irrespective of the possible colour before it.

Expose all forward trees, stopping a branch whenever it meets a previously visited site, including a mark. Retain each unpruned terminal prefix as a distinct site. No forward step out of such a site was exposed. Expose the reverse trees, again stopping at every visited site. On the last step of any nonempty suffix, record a hit if the resulting site is a retained prefix compatible with the suffix, the marks and the cost bound. Stop also on such a hit.

We justify pruning even though branches in both searches can meet. For one prescribed string, with length $s=O(\log N)$, a repeated site has probability $O(s^2/N)$ by exposing until the first repeat. The event is invariant under permutations fixing the starting site. Its intersection with arrival at a prescribed different mark has probability $O(s^2/N^2)$. For a simple path ending there, the internal sites are uniform without replacement, and the chance of another mark among them is $O(s/N)$. Condition on any such simple marked path avoiding the other marks. The remaining maps are uniform bijections between the remaining slots of each colour. In the two searches a newly revealed match outside the prescribed edges meets the prescribed path with conditional probability $O(s/N)$, since $N-O(N^{2/3})$ slots remain. Except on one of these events, the two prescribed branches survive up to their meeting. Indeed their common parts with other branches are stored just once. The exposed forward path stops at the split, and the reverse branch uses the other edges up to that site. A slot already assigned outside these common parts could suppress one of the two branches only by a previous contact with the path. The union bound, multiplied by the probability at most $1/(N-1)$ of the prescribed arrival and summed over $O(N)$ strings and pairs, is $o(1)$.

For clarity, consider the distribution of the recorded hits. Each unpruned reverse query at a new site asks for a fresh match. At a marked root the forward exploration might have entered the root, an event of probability $O(N^{-1/3})$ in total which we discard. In a given colour every retained terminal prefix is an available answer unless already used by a previous reverse query of that colour. For each reverse query compare its vector of hits to independent Poisson variables of means $1/N$ over compatible terminal prefixes. With $a=O(N^{2/3})$ available compatible prefixes, replacing the denominator $N-O(N^{2/3})$ by $N$ and discarding multiple Poisson hits costs
\[
                 O(a N^{-4/3}+a^2/N^2)=O(N^{-2/3}).
\]
Previously used reverse slots cost at most $O(N^{1/3}/N)$ per query. Summing over the reverse trees gives $o(1)$. This sequential comparison can be made with fresh independent Poisson variables at each query.

Finally count the Poisson entries omitted by pruning. Along a specified forward or reverse branch the chance of an unintended collision before the relevant last step is $O((\log N)N^{-1/3})$ by the bounds on the two searches. This includes collisions at the terminal forward step. Thus the expected number of omitted pairs of strings and endpoints is $o(N)$. The omitted coordinates, sampled independently when skipped, contribute $o(1)$ in probability. This proves the joint assertion.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\draw[MidnightBlue,thick] (0,0)--(2,1)--(5,1.5) (2,1)--(5,.65) (0,0)--(2,-1)--(5,-1.5) (2,-1)--(5,-.65);
\draw[BrickRed,thick] (10,0)--(8,.8)--(5,.65) (8,.8)--(6,1.5) (10,0)--(8,-.8)--(6,-.25) (8,-.8)--(6,-1.5);
\foreach \x/\y in {0/0,2/1,2/-1,5/1.5,5/.65,5/-.65,5/-1.5,10/0,8/.8,8/-.8,6/1.5,6/-.25,6/-1.5}
 \fill (\x,\y) circle (1.6pt);
\draw[thick] (5,.65) circle (4pt);
\node[left] at (0,0) {$u$}; \node[right] at (10,0) {$v$};
\node[MidnightBlue] at (2.2,-2) {prefixes of cost reaching $h$};
\node[BrickRed] at (8.1,-2) {reversed suffixes};
\end{tikzpicture}
\caption{A single meeting contributes a product of complex coefficients. Each query from the right samples among the unexposed slots of a permutation. The number of possible answers on the left is of order at most $N^{2/3}$. Reversing fewer than order $N^{1/2}$ queries lets us couple all the labelled meetings at once.}
\end{figure}

\begin{lemma}\label{p53:coefficient}
Use the two lists of $l+1$ sites and $M$ of Lemma~\ref{p53:border}. Choose a common scalar polynomial denominator $q(t)$ of the entries of $K$, normalized by $q(0)=1$. For fixed $l$ and every $\delta>0$ the polynomial
\[
         J_l(t)=\det(q(t) B)^2\det M
\]
has a coefficient of modulus at least $e^{-\delta N}$ with probability tending to one. Its degree is at most $C_8 N$ for $N$ sufficiently large depending on $l$, with $C_8$ independent of $l$.
\end{lemma}
\begin{proof}\pf{coefficient}
Use the bordered matrix of Lemma~\ref{p53:border}, replacing $A$ by $qB$ and multiplying the right border by $q$. This proves polynomiality up to an irrelevant sign, with the indicated degree. Its factor $\det(qB)^2$ equals one at zero. On a fixed small circle its reciprocal has modulus at most $e^{C_9 N}$, but we need a better estimate for its low coefficients. On $|t|\le 1/N$ it has bounded modulus by the determinant bound $(1+C_{10}/N)^{2dN}$ applied to the inverse relative to the constant term. The inverse at zero is uniformly bounded by acyclicity. Accordingly its reciprocal series through order $O_l(\log N)$ has coefficients at most $\exp(O_l(\log^2 N))$.

Put $m=\lfloor\log_\alpha N\rfloor$. Given an arbitrarily small error probability, choose $L$ large so that with at least the complementary probability no path between any two distinct marks has cost below $m-L$, by the counting bound. Choose a cost $a\in[m+H,m+H+c]$ with at least $c_1\alpha^{m+H}$ strings, with $H$ large but fixed. Through degree $la$ of $\det M$ only paths of cost at most $la-(l-1)(m-L)$ can matter. This is $m+O_{L,H,l}(1)$. Apply Lemma~\ref{p53:hit} to this entire range, working henceforth in the independent Poisson model with an error tending to zero. The low-cost exclusion may be imposed first since it concerns disjoint variables.

For each $j=1,\ldots,l$ reserve the strings of cost $a$ from $x_j$ to $y_j$. By \eqref{p53:paths} they occur in $M$ only in entry $(j,j)$, by the differences defining $M$. Each contributes in degree $a$ the product of the leading coefficients along the path, with modulus at least $N^{-C_{11}}$ since the length is $O(\log N)$. No earlier degree changes. Expose the reserved families one at a time in increasing order, first conditioning on all other strings. A path contributes linearly to the determinant of the leading $j$ by $j$ submatrix, with cofactor the preceding determinant. Higher terms of that path can interact with earlier terms in the cofactor. We select one coefficient where the initial monomial controls all those terms at once.

At step zero take degree zero and value one. Inductively suppose that in the preceding determinant some coefficient through degree $(j-1)a$ has modulus at least $e^{-o(N)}$, with a deterministic bound on the exponent. For $0\le k\le(j-1)a$ let $c_k$ be the coefficients of the preceding determinant. Choose $k$ maximizing $|c_k|N^{-Dk}$, where $D$ is fixed sufficiently large. Thus $|c_k|\ge e^{-o(N)}$ and $|c_{k-r}|\le |c_k|N^{-Dr}$ for positive $r\le k$. For every reserved path, after removing its initial monomial, the remaining factor is a product of $O(\log N)$ analytic functions equal to one at zero from a fixed list. On $|t|=1/N$ it has modulus at most two for large $N$, so its coefficients in degree $r$ have modulus at most $2N^r$. In degree $a+k$ every weight therefore has modulus at least $|c_k|N^{-C_{11}}/2$. The deterministic losses incurred in $l$ steps are at most $\exp(O_l(\log^2 N))$.

Partition the weights by argument into eight equal sectors. One sector has total Poisson mean at least $c_2\alpha^H$. Condition on the other counts. In this sector sample first an infinite sequence of independent paths with probabilities proportional to the means, then take a Poisson number of them independently. In the direction of the sector each addition increases the projection by at least half the lower bound for the weight modulus. A disk of radius one eighth of that bound allows at most one count. By the maximum Poisson probability the chance of falling in it is $O(\alpha^{-H/2})$. This proves the induction with arbitrarily small error by taking $H$ large. Multiplication by the determinant factor preserves the stated subexponential lower bound by the reciprocal estimate above.
\end{proof}

\begin{proposition}\label{p53:complex}
For any bounded disk in the $t$-plane, take $t$ uniformly there, independently of the permutations. For a uniform distinct pair and each $\kappa>0$,
\[
             \Prb\{|\det B'|\le e^{-\kappa N}|\det B|\}=o(1).
\]
Poles and zeros are discarded as sets of area zero.
\end{proposition}
\begin{proof}\pf{complex}
Write $f=N^{-1}\log|\det(qB)|$ and $f_{st}$ for its switched versions. These are logarithms of nonzero polynomials of degree $O(N)$ divided by $N$. Uniformly in the polynomials, the integral over the disk of
\[
        \frac1{\pi r^2}\int_{|u-t|<r}|f(u)-f(t)|\,dA(u)
\]
tends to zero as $r\downarrow0$, and likewise for $f_{st}$. Factor the polynomial. Each root contributes a translate of $\log|t|$, continuous under translation in local $L^1$ uniformly for roots in a compact set. Distant roots obey the gradient bound.

Suppose the probability stays above $\epsilon>0$ on a subsequence. Choose $r>0$ so small that with joint probability at least $\epsilon/2$ a bad pair satisfies also the following two bounds. The displayed average is below $\kappa/16$ for $f$ and below $\kappa/32$ for $f_{st}$. For every such pair subharmonicity on disks of radius $r/2$ gives
$f_{st}(u)\le f(t)-7\kappa/8$ throughout $|u-t|<r/2$.
On at least half this smaller disk $f(u)\ge f(t)-\kappa/2$ by the average bound. This latter set depends only on the base permutations and $t$. Hence throughout the same set every retained pair has determinant ratio at most $e^{-3\kappa N/8}$.

For fixed $l$, the two applications of Jensen in Lemma~\ref{p53:border} now give with probability bounded away from zero a rectangle of retained pairs on independent random lists. On their common set the differences defining $M$ are bounded by $4e^{-3\kappa N/8}$, by the determinant formula for switching. Thus
\[
                 \log|J_l|\le C_{13}N+\log(l!4^l)-3l\kappa N/8
\]
there, with $C_{13}$ independent of $l$, by boundedness of $qB$ on the enlarged disk.

On the other hand the mean of $\log|J_l|$ on any such set is at least $-C_{14}(r)N$ with probability tending to one, with constant independent of $l$. Indeed its largest coefficient is at most $2^{\deg J_l}$ times the modulus of its leading coefficient times $\prod_\xi\max(1,|\xi|)$ over its roots. The mean of $\log|u-\xi|-\log^+|\xi|$ has a uniform lower bound there by local integrability and the area lower bound. Apply Lemma~\ref{p53:coefficient} with $\delta=1$. Choosing $l$ after $r$ gives a contradiction.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{p53:random} for acyclic feedback]\pf{acyclic}
At almost every $t$ the block has fixed support and $I-K$ is invertible, by acyclicity at zero. In the proof of Theorem~\ref{p53:least} the probability that both minima are polynomially small tends to zero at each such $t$. The exponent can be chosen uniformly on compact subsets avoiding the exceptional points, by the constants in Lemmas~\ref{p53:expand} and \ref{p53:atoms}. Integrate this assertion and apply Proposition~\ref{p53:complex} to the reverse switch. The same inverse formula gives $\Prb\{s_1\le e^{-\epsilon N}\}=o(1)$ jointly in $t$ and the permutations. The second singular value bound holds pointwise in probability. The proof of Lemma~\ref{p53:polynomial} down to $N^{-a}$ is pointwise, uses no arithmetic and gives convergence of the truncated logarithm in probability. By integration on the compact sets and then exhaustion, the log determinant converges in probability jointly in the shift and the permutations. Indeed after truncation at most the first singular value still contributes, with its normalized logarithm tending to zero in joint probability.

Cycle blocks are handled as before. Change variables back to $z$, which preserves null sets off zero. The potentials converge locally in measure in the shift and randomness. From every subsequence choose a further subsequence with almost everywhere convergence on the product by exhaustion, realizing the random matrices on a common probability space. For almost every realization this gives convergence at almost every shift by Fubini. Uniform boundedness of the matrices and local $L^1$ convergence of potentials along weak limits as in Lemma~\ref{p53:potpass} identify every weak limit with the Brown law.
\end{proof}

\section{Singular denominators}\label{p53:sec11}

There is a version of both approximation theorems in which the inverse in \eqref{p53:input} need not exist. In particular the normal approximation places no restriction at all on $C$. In dimension $N$ per colour take the polynomial matrix
\[
        P(z)=\begin{pmatrix}zI-D&-V\\-W&\Pi-C\end{pmatrix}.
\]
Let $g$ be the monic gcd of its nonzero minors of maximum rank over $\C(z)$, using $g=1$ at rank zero. Count its roots with multiplicity, adding $bN-\deg g$ copies of infinity, and normalize by $bN$. This defines a probability $\omega_P$ on the sphere since only the first $bN$ rows involve $z$. It is additive with the corresponding weights under direct sums. In fact every nonzero maximal minor of a direct sum is a product of maximal minors of its summands, and taking the minimum order at each root adds the orders. Constant invertible row and column operations preserve the gcd by Cauchy--Binet.

\begin{maintheorem}\label{p53:singular}
For all complex $D,V,W,C$, on one cofinal normal tower as in Theorem~\ref{p53:regular}, $\omega_P$ converges weakly to a probability on the plane given by
\begin{equation}\label{p53:rootlaw}
 \frac1{2\pi b}\Delta_z\big(\log|\det(zI-D)|+d\mathcal L(K(z))\big).
\end{equation}
This tower may be taken in Theorem~\ref{p53:regular}. For independent uniform permutations the same convergence holds in probability under either of the following hypotheses.
\begin{enumerate}
\item At some point of the Riemann sphere at which $K$ is regular, the directed support of its value is acyclic.
\item The data are algebraic. For each branching diagonal block $K_0$ of size $a$ in the generic strongly connected decomposition, $\det(I-K_0(z)^{\otimes j})$ is not identically zero for $1\le j\le a$. No cycle block has constant weight product of modulus one.
\end{enumerate}
The original two theorems hold with these respective hypotheses whenever the inverse bound of \eqref{p53:input} holds, without requiring $\rho(C)<1$.
\end{maintheorem}

\begin{proof}\pf{singular}
First suppose the determinant polynomial is nonzero. Write $\Phi$ for the expression inside parentheses in \eqref{p53:rootlaw} divided by $b$. The functions $f_N=(bN)^{-1}\log|\det P|$ have the form
\[
       c_N+\int \log\frac{|z-u|}{\sqrt{1+|u|^2}}\,d\omega_P(u)
\]
with integrand zero at infinity. As a function of $u$ the kernel is continuous into local $L^1$ by translation, also at infinity. Thus on any weakly converging subsequence the integral terms converge in local $L^1$ and satisfy the corresponding upper limit inequality at every point by truncation. The constants are bounded above by integrating on a unit disk and applying the uniform norm bound there. Convergence of $f_N$ to $\Phi$ at even one regular point bounds them below on that sequence.

Consequently convergence of $f_N$ locally in measure to $\Phi$ suffices to identify every weak limit on the plane. The same holds for convergence on a countable dense subset of an open set of full area on which $\Phi$ is continuous, provided $\limsup f_N\le\Phi$ there. Indeed the limiting integral plus the limiting constant dominates $\Phi$ at the dense points and hence everywhere on that open set by upper semicontinuity. The opposite inequality holds almost everywhere by local $L^1$ convergence. Taking Laplacians gives \eqref{p53:rootlaw}. No mass is lost at infinity. By continuity in Corollary~\ref{p53:vari},
$\Phi(z)=\log|z|+(d/b)\mathcal L(C)+o(1)$ there. The circle mean of the integral term divided by $\log R$ tends to the finite mass as $R\to\infty$, by the circle mean $\log\max(R,|u|)$ for the numerator and dominated convergence. Use radii with the almost everywhere identification. As before these arguments apply in probability by subsequences.

In the random permutation model use the first elimination in \eqref{p53:pot}, which requires only $zI-D$ invertible. Under the first hypothesis take a local coordinate $t=z-z_0$ at the indicated point, or $t=1/z$ at infinity. Every generic diagonal block then has acyclic support at $t=0$. All the series, polynomial degrees and probability estimates of the preceding section apply verbatim to the rational entries in this coordinate. A cycle product vanishes at the indicated point. The determinant is not identically zero since $\det(\Pi-K)$ is nonzero there. Under the second hypothesis the dense algebraic tests in the proof of Theorem~\ref{p53:random} apply unchanged. In particular a nonzero determinant at one such test has probability tending to one. Singular truncation bounds the upper limit on a subsequence with $*$-moment convergence, without an inverse bound. This proves the random assertion.

In the normal construction with continuous phases, the logarithm at each fixed regular shift converges by Theorem~\ref{p53:phase}. For a free tuple use the coset argument of Theorem~\ref{p53:regular} on one coset at a time. The determinant is a nonzero polynomial almost surely, since the term using all the arrows of $\Pi$ in $\det(\Pi-K)$ has coefficient of modulus one and on each coset the phases have product Haar law. The preceding argument therefore gives convergence of the expected root measures, by averaging identical coset expectations.

At a fixed sufficiently refined base quotient replace the phases by a grid as before. The averages of $\omega_P$ converge to their circle averages uniformly on compact sets of all four coefficient matrices. Indeed if uniformity failed take a convergent subsequence of coefficients and round a single Haar phase vector to the successive grids. Almost surely the limiting determinant is a nonzero polynomial. For all sufficiently late indices the determinants are then nonzero polynomials, and their roots, padded to fixed degree on the sphere, depend continuously on their coefficients by homogeneous factorization. Bounded convergence gives the assertion both for the grids and for the continuous averages. Only finitely many word tuples are used at a given step. Require the base to refine also their finitely many covering cores. The direct sum rule identifies the grid average with $\omega_P$ on the finite regular quotient even for singular grid fibres. Compact exhaustion as in Theorem~\ref{p53:regular} finishes the construction. With a uniformly bounded inverse the gcd is the characteristic polynomial of \eqref{p53:input} and \eqref{p53:pot} gives its Brown law.
\end{proof}
\par\endgroup

\begingroup
\piece{III}{A repeated generator and rational functions with poles}{47}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p47:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p47:#1}, \hyperref[p47:proof:#1]{proof on p.~\pageref*{p47:proof:#1}}}
\newcommand{\U}{\mathbb T}
\newcommand{\D}{\Delta}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\section{The rational functions}\label{p47:sec1}
Let $F$ be a finitely generated free group of rank at least two. Choose any tuple $s,u_1,\ldots,u_d$ freely generating its subgroup. Use the same letters for their unitaries in the group algebra and write $\Pi=\operatorname{diag}(u_1,\ldots,u_d)$. For rational matrices $D,V,W,C$ in one variable over $\C$ of respective sizes $b\times b,b\times d,d\times b,d\times d$ consider
\begin{equation}\label{p47:rat}
              X=D(s)+V(s)(\Pi-C(s))^{-1}W(s).
\end{equation}
Write these matrices with a common nonzero Laurent polynomial denominator $q$. On a finite spectrum assign the value zero to the matrix entries at zeros of this denominator. In the group algebra interpret the entries by affiliated functional calculus. Coefficient sets refer to the Laurent numerators and $q$, with both positive and negative powers bounded.

Use $\D$ for the Fuglede--Kadison determinant with ordinary matrix trace times the group trace. We include the kernel, so a singular operator has determinant zero. For Brown measure use matrix trace divided by the order. In a finite quotient use the right shifts on the whole group and replace the inverse in \eqref{p47:rat} by the Moore--Penrose inverse, which inverts on the orthogonal complement of the kernel and is zero on the orthogonal complement of the range.

\begin{maintheorem}\label{p47:normal}
The denominator in \eqref{p47:rat} has determinant at least one. The affiliated operator $X$ has integrable $\log^+|X|$. There is a descending sequence of normal subgroups of finite index in $F$, cofinal among all subgroups of finite index, on whose quotients the empirical eigenvalue laws converge weakly to the Brown measure of $X$. The sequence works simultaneously for all tuples and all coefficients. For a fixed tuple, sizes and degree bounds the convergence is uniform on compact coefficient sets with $q\ne0$ as a polynomial, in the bounded Lipschitz metric. The limiting law is continuous there.
\end{maintheorem}

For $C=0$ this includes $D(s)+\sum_j b_j(s)u_j^{-1}c_j(s)$ with arbitrary rational columns and rows. A strictly triangular $C$ gives sums of products. For $d=b=1$, $C=V=W=1$ and $D=0$, the inverse of $u_1-1$ is unbounded even in the limit. The theorem treats it together with the polynomial cases. For example one may form the nonnormal sum $s+(u_1-1)^{-1}$.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question}&\textbf{Result and proof}\\\midrule
Which tower works?&Theorem~\go{normal} allows poles on the circle and unbounded inverses.\\
What is the free determinant?&Theorem~\go{formula} integrates the local minors with mean marginal constraints.\\
How is a cycle discretized?&Lemma~\go{grid} controls all positive weights by a finite set of logarithms.\\
How do the phases enter?&Theorem~\go{mean} gives mean square convergence for every sequence approaching the free action.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

Boschheidgen \cite{b54-bosch} studies the limit problem for nonnormal operators. The construction of Theorem~\ref{p53:regular} treats constant matrices. The repeated letter changes the determinant optimization because its Fourier variable is common to all entries. A further issue is that convergence of moments need not be available for the inverses. We take the logarithm before eliminating the denominator. 

\section{A determinant over a free product}\label{p47:sec2}
Let $a\ge0$ and $G=\Z^a*F_d$. Write $B$ for a square matrix of order $m+d$ over $\C[\Z^a]$ and set
\[
          L=B+\operatorname{diag}(0_m,u_1,\ldots,u_d).
\]
Distinguish the last $d$ coordinates and write $P_{IJ}(z)=\det B_{\hat I,\hat J}(z)$ for deletion of distinguished rows $I$ and columns $J$, $|I|=|J|$. The empty determinant is one. On $\U^a$ use Haar probability. Choose a measurable family $\pi_z$ of probabilities supported on pairs with $P_{IJ}$ a nonzero Laurent polynomial. Require
\begin{equation}\label{p47:marginal}
      \int\Prb_{\pi_z}(j\in I)\,dz
           =\int\Prb_{\pi_z}(j\in J)\,dz=p_j,\qquad 1\le j\le d.
\end{equation}
Use $H$ for Shannon entropy with natural logarithms and $h(p)=H(p,1-p)$.

\begin{maintheorem}\label{p47:formula}
With an empty maximum interpreted as $-\infty$,
\begin{equation}\label{p47:maximal}
 2\log\D(L)=
 \max_{\pi}\left\{
 \int\left(H(\pi_z)+\sum_{I,J}\pi_z(I,J)\log|P_{IJ}(z)|^2\right)dz
             -\sum_j h(p_j)\right\}.
\end{equation}
For $a=1$ the determinant is continuous in the coefficients at fixed degree and order, including where it vanishes.
\end{maintheorem}

\begin{proof}\pf{formula}
We first prove the lower bound by coefficient extraction. For $t\ge0$ put
\[
 B_{t,z}(x,y)=\det\begin{pmatrix}
       tI+\operatorname{diag}(0_m,x)&iB(z)\\
       iB(z)^*&tI+\operatorname{diag}(0_m,y)
                         \end{pmatrix}.
\]
The coefficients of $x_Iy_J$ are nonnegative sums of squared minors times powers of $t$. At zero they are $|P_{IJ}(z)|^2$ for $|I|=|J|$ and zero otherwise.

For a finite substitution of the base with $N$ sites, give each distinguished row and column at each site its own variable and use the same block determinant, denoted by $F_t$. Permute the sites separately in each distinguished coordinate and put independent uniform phases on these arrows. Write $L_N$ for the sum as in $L$. Then for any $p_j\in[0,1]$,
\begin{align}
 \log\E\det(t^2 I+L_N^*L_N)
   &\ge\inf_{x,y>0}\left(\log F_t(x,y)-
         \sum_{v,j}p_j\log(x_{vj}y_{vj})\right)\notag\\
   &\hspace{35mm}{}-N\sum_j h(p_j).\label{p47:finite}
\end{align}
Indeed reciprocate the column variables and multiply by their product. The result is stable, as is seen by negating the lower block row and taking imaginary parts for $t>0$, then by passage to zero. Identifying the variables across each arrow and extracting degree one enforces equal selections on the two sides. Orthogonality of phase monomials gives the determinant expectation. In a two-variable slice $a+bx+cy+exy$, stability gives $ae\le bc$. Minimizing over a common scale and then the ratio gives
\[
         \inf_{x,y>0}\frac{a+bx+cy+exy}{x^p y^{1-p}}
                   \le e^{2h(p)} b^p c^{1-p}\le e^{h(p)}(b+c).
\]
Iterate this inequality through all arrows to get \eqref{p47:finite}. The base substitution here can be any fixed complex matrix of the required size.

For regular abelian grids, convexity in log variables permits averaging over translations, and the infimum per site becomes that of the grid average of $\log B_{t,z}$ less $\sum p_j\log(x_jy_j)$. For fixed positive $t$ the grid limit is uniform in $x,y$ after subtracting $\sum_j\log((1+x_j)(1+y_j))$, by positivity of every coefficient and compactification. Use weighted arithmetic and geometric means with $\pi_z$ on the terms surviving at zero. The linear terms cancel by \eqref{p47:marginal}. Independent permutations can be fixed to approximate the free product in moments, by exposing each fixed reduced word between translations. The phases preserve convergence uniformly since the fixed sites do not change. For $a=0$ take copies of the trivial base. The upper bound from the continuous logarithm at positive $t$ followed by $t\downarrow0$ proves the lower bound of \eqref{p47:maximal}.
For the reverse inequality assume $\D(L)>0$. Use the self-adjoint dilation $\mathcal A$ with upper right block $L$ and zero diagonal. Each coset of the abelian factor supports a copy of the convolution by $B$. Contracting the copies gives a tree of copies connected by single arrows. Indeed a nonbacktracking cycle would give a nonempty reduced word in the free product equal to an element of the abelian factor.

Remove one arrow of colour $j$. Put $x_j,y_j$ equal to the diagonal entries of $(tI+i\mathcal A)^{-1}$ in the two detached branches at the column and row endpoints respectively, $t>0$. They are positive by symmetry of the spectral measures and independent of location by translation. Eliminating all branches adjacent to one copy adds $x_j$ to the corresponding row and $y_j$ to the column at every site. This elimination is valid for the infinite direct sum since every detached inverse has norm at most $1/t$. Fourier transformation on the copy gives exactly the matrix defining $B_{t,z}$. Restoring a single removed edge, on the other hand, replaces the row value $y_j$ by $y_j/(1+x_j y_j)$ and the column value $x_j$ by $x_j/(1+x_j y_j)$. Thus with $\Phi_t=\int\log B_{t,z}(x,y)\,dz$,
\[
       x_j\partial_{x_j}\Phi_t=y_j\partial_{y_j}\Phi_t
                 =p_j(t)=x_jy_j/(1+x_jy_j).
\]
Consequently, writing $\mathcal T$ for the ordinary matrix trace times the group trace,
\begin{equation}\label{p47:energy}
     \mathcal T\log(t^2I+L^*L)=\Phi_t-\sum_j\log(1+x_jy_j).
\end{equation}
Indeed the terms involving derivatives of the branch values cancel. The remaining derivative on each side is the sum of the diagonal entries of the full resolvent at one site. Both sides are $2(m+d)\log t+o(1)$ at infinity.

Give the monomials of $B_{t,z}$ probabilities proportional to their values. The preceding equations give \eqref{p47:marginal} with $p_j(t)$, now permitting unequal cardinalities. The right side of \eqref{p47:energy} is the expression in braces in \eqref{p47:maximal} with the coefficients at $t$ in place of the squared minors. Pass along a sequence $t\downarrow0$ on which all probabilities converge weak star in $L^\infty$ and the marginals converge. The integral of the entropy is upper semicontinuous under this convergence. Indeed it is the infimum over finite measurable partitions of the entropies averaged after conditional expectation on the partition, by concavity and simple approximation. For each log coefficient truncate below at $-M$. At fixed $M$ these functions converge uniformly, so they pair with the weak star limits. Let $M$ increase. A vanished coefficient must receive mass zero since the left side has a finite limit. The remaining terms give a feasible law attaining at least that limit. This proves the formula.

For continuity the upper bound follows by truncation of the spectral logarithm. For a positive determinant use its maximizing law as a test along a convergent sequence of coefficients. Each nonzero Laurent minor remains nonzero, with log modulus converging in $L^1$ on the circle. To see this, clear a fixed power and factor at fixed homogeneous degree into linear factors with normalized coefficient vectors and an overall constant. Along subsequences these factors converge up to order and phase, with the constant bounded away from zero and infinity by compactness. Log moduli of the factors converge in $L^1$ by local integrability of the logarithm, or by the circle series for $\log|1-r e^{i\theta}|$, $0\le r\le1$. The lower bound now follows from the same law.
\end{proof}

\section{Random translations of the character grid}\label{p47:sec3}
In this section $a=1$. For $\theta$ uniform on the circle, let $A_{q,\theta}$ denote averaging over the solutions of $z^q=\theta$, and $A$ averaging over the circle.

\begin{lemma}\label{p47:grid}
Fix bounds on the number and degrees of nonzero Laurent polynomials $P_k$. Then
\[
 \E_\theta\sup_{w_k>0}
  \left|(A_{q,\theta}-A)\log\sum_k w_k |P_k|^2\right|
              \le C(1+\log q)/q
\]
uniformly in their coefficients.
\end{lemma}
\begin{proof}\pf{grid}
Assign to each grid point the following arc of length $2\pi/q$. For two arguments the difference of the two log sums is bounded in absolute value by twice the largest difference of the log moduli. Bound this maximum by the sum and integrate over the assigned arcs. Averaging over the random translation leaves, for each polynomial, the mean $L^1$ translation difference of its log modulus for shifts $0\le h\le 2\pi/q$.

Each linear factor reduces after rotation, reflection and constant scaling to $1-r e^{i\theta}$ with $0\le r\le1$. When $r\le1/2$ its log modulus is uniformly Lipschitz. Otherwise the derivative is at most $C/|\theta|$ in circular distance from zero. For $0<h<1/4$ the integral on $|\theta|\le2h$ of the two absolute log moduli is at most $C h(1+|\log h|)$ since $|1-r e^{i\theta}|\ge c|\theta|$ there and likewise about the translated zero. Integration of the derivative bound on the complement gives the same estimate. Larger shifts have bounded cost. Sum over factors.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\foreach \j in {0,1}{
 \begin{scope}[shift={({1.45+4.5*\j},0)}]
 \draw[MidnightBlue] (0,0) circle (1.22);
 \foreach \i in {0,...,6}{
  \fill[MidnightBlue] ({360*\i/7+13+19*\j}:1.22) circle (2pt);
 }
 \draw[->,teal,very thick] (0:1.35) arc (0:{13+19*\j}:1.35);
 \node at (0,0) {$\theta_{\j}$};
 \end{scope}
}
\draw[->,BrickRed] (2.64,.28) --node[above] {$u_i$} (4.87,.65);
\draw[->,BrickRed] (5.33,-1.1) --(2.39,-.83);
\node[align=left,text width=3.5cm] at (9.7,0) {The same $p_i$ is used at every endpoint. The optimizing weights may differ from cycle to cycle.};
\end{tikzpicture}
\caption{The product of phases on a cycle fixes the rotation of its character grid. The crossings between cycles pair sites, not Fourier modes. We average the logarithms of the positive variables along each cycle before diagonalizing. This leaves the same marginal condition for both ends of every crossing.}\label{p47:cycles}
\end{figure}

\begin{maintheorem}\label{p47:mean}
Let the permutations for $s,u_1,\ldots,u_d$ approach the free action, meaning that each fixed nonidentity reduced word fixes a vanishing fraction of sites. Give every generator arrow an independent uniform circle phase. For $L$ of Theorem~\ref{p47:formula} with $\D(L)>0$, on $N$ sites,
\[
        N^{-1}\log|\det L_N|\ \longrightarrow\ \log\D(L)
                      \quad\text{in mean square}.
\]
This remains true with the coefficients of $B$ varying and converging to the given ones, at bounded Laurent degree.
\end{maintheorem}
\begin{proof}\pf{mean}
Condition on the phases on the arrows of $s$. Each cycle of length $q$ is unitarily equivalent by a diagonal gauge to a constant multiple of the cyclic shift, with spectrum the grid of Lemma~\ref{p47:grid}. Its parameter $\theta$ is the product of the phases on the cycle. This gauge leaves $F_0$ unchanged since all variable matrices are diagonal. In \eqref{p47:finite} at zero use the limiting maximizing law of \eqref{p47:maximal} and its constant vector $p$. Convexity in log variables and invariance of $F_0$ under independent rotations of the cycles allow averaging to constant variables on each cycle separately. This operation takes place before the row and column identifications. The permutations of the other colours need not commute with the rotations.

Thus the infimum splits over the cycles. For the current matrix $B^{(N)}$ the contribution per site on a given cycle, before the entropy cost, is
\[
  \inf_{x,y>0}\left(A_{q,\theta}\log B^{(N)}_{0,z}(x,y)
                                -\sum_j p_j\log(x_jy_j)\right).
\]
The grid lemma bounds the expected absolute error in replacing each average by the integral uniformly over all positive variables. Zero polynomial minors may simply be omitted. The limiting nonzero minors persist, and the integral is bounded below by the value of the limiting test law with the current minors, plus the displayed linear terms before subtraction. This lower bound converges by the $L^1$ argument of Theorem~\ref{p47:formula}. A vanishing fraction of the sites lie in cycles of any bounded length since every fixed positive power has vanishing fixed fraction. Jensen's inequality on removing the conditioning therefore gives
\[
           \liminf_N N^{-1}\log\E|\det L_N|^2\ge2\log\D(L).
\]
The conditional determinants are nonzero polynomials almost surely for large $N$ by the finite lower bound. In the other direction moment convergence uniformly over phases gives $N^{-1}\sup\log|\det L_N|\le\log\D(L)+o(1)$ by singular truncation.
The log modulus $Y$ of the determinant has variance $O(N)$ and satisfies
$\Prb(Y\ge\E Y+\epsilon N)\le e^{-c_\epsilon N}$ for fixed $\epsilon>0$. Indeed its Laurent degree in each phase is bounded independently of $N$. Varying one phase changes a word by a sum of boundedly many terms with fixed one-dimensional column spaces, by telescoping with the unchanged prefix. This bounds the degree by determinant expansion in a basis adapted to their sum. For one phase, factor the polynomial. Each centred log factor has the law of $\log|1-r\zeta|$, with $0\le r\le1$ and $\zeta$ uniform. These terms are bounded above by $\log2$ with uniformly bounded second moments by their Fourier series. Square integrability of the full logarithm follows by induction in the variables. The circle mean is bounded above and bounded below by the logarithm of a nonzero coefficient in the other variables less a fixed degree cost, by factorization. In the martingale exposing the phases, the differences average the centred slices over the remaining phases. Their conditional second moments and upper endpoints are therefore bounded. The conditional exponential moments are bounded by $\exp(C h^2)$ for $0\le h\le1$ by Taylor's inequality. Iteration proves the two estimates.

Now the event $e^{2Y}\ge \E e^{2Y}/2$ has probability at least $\E e^{2Y}/(2e^{2\sup Y})=\exp(-o(N))$. The upward deviation estimate forces $N^{-1}\E Y\to\log\D(L)$. The variance bound finishes the proof.
\end{proof}

\section{From phases to finite regular representations}\label{p47:sec4}
\begin{proof}[Proof of Theorem~\ref{p47:normal}]\pf{normal}
First clear the poles without changing the coefficients on the distinguished arrows. For a block of order $k$ of the form $T=A/q+J$, where $J=\operatorname{diag}(0,\Pi)$ with a possibly empty initial block, use
\begin{equation}\label{p47:clear}
      \widetilde T=\begin{pmatrix}qI_k&-I_k\\ A&J\end{pmatrix},
      \qquad \D(\widetilde T)=M(q)^k\D(T),
      \qquad M(q)=\exp\int_{\U}\log|q|.
\end{equation}
Here $q,A$ are evaluated at $s$. The scalar inverse of $q(s)$ has integrable positive logarithm. Thus the Schur elimination is valid in the algebra of affiliated operators with integrable positive logarithm, by Haagerup and Schultz \cite[Propositions 2.5 and 2.6]{b47-hs}. The triangular shears have determinant one since they are conjugate to their squares and their inverses. Apply Theorem~\ref{p47:formula} to \eqref{p47:clear} for $T=\Pi-C(s)$. The all-deleted minor is $q^d$, so $\D(T)\ge1$. The inverse also has integrable positive logarithm since the negative logarithm of $|T|$ is integrable. The same class contains $X$. By \cite[Theorem 2.7]{b47-hs} the distributional Laplacian of its normalized potential divided by $2\pi$ gives a probability measure. Set
\[
  T(z)=\begin{pmatrix}zI-D(s)&V(s)\\ W(s)&\Pi-C(s)\end{pmatrix}.
\]
Schur elimination gives
\begin{equation}\label{p47:potential}
        \log\D(T(z))=\log\D(\Pi-C(s))+\log\D(zI-X).
\end{equation}
In particular $\log\D(T(z))$ is finite for almost every $z$.

Take a sequence of actions approaching the free action with independent phases as in Theorem~\ref{p47:mean}. Permit convergent sequences of coefficients in \eqref{p47:rat}, and use $T$ for the limiting data. Almost surely the phase product on each cycle of $s$ avoids the finite set giving a zero of $q$. The finite denominator is invertible almost surely since the monomial using all its private arrows has coefficient of modulus one conditional on the phases of $s$. Theorem~\ref{p47:mean} gives convergence in probability of
\[
       f_N(z)=N^{-1}\log|\det\widetilde T_N(z)|\quad\text{to}\quad
       f(z)=(b+d)\log M(q)+\log\D(T(z))
\]
for almost every $z$. The cleared blocks are uniformly bounded in norm on compact sets, so $f_N$ are locally bounded above.

From any subsequence extract one with almost everywhere convergence for almost every sample, by integrating the probabilities of fixed errors on disks and diagonal extraction. Factor the polynomial in $z$. It has degree $bN$ almost surely. Thus $f_N$ is a constant plus a sum of $bN$ terms
\[
                N^{-1}\log\frac{|z-\xi|}{\max(1,|\xi|)} .
\]
The logarithms before normalization have uniformly bounded local $L^2$ norms and a uniform local upper bound. Their means on the unit circle vanish. Hence the constants are bounded above by the circle bound and bounded below by evaluating at one point of finite convergence. Uniform integrability proves the assertion.

The same conclusion holds for converging free coefficient data. Indeed the free functions $f$ converge pointwise almost everywhere by Theorem~\ref{p47:formula}. Each such function has the same representation by a constant and an integral of the displayed logarithm without $N^{-1}$ against $b$ times a probability measure, by \eqref{p47:potential} and \cite[Theorem 2.7]{b47-hs}. The identical local $L^2$ argument proves convergence. In each case take Laplacians and divide by $2\pi b$. In the finite case the zeros are the eigenvalues since the denominator is independent of $z$. Vague convergence to a probability measure implies weak convergence. Thus the expected eigenvalue measures converge, uniformly for coefficients in compact sets by the convergent sequence argument.

We recall how to use phases on the original generators of $F$ for all freely generating tuples. Write $G$ for the subgroup of the tuple. The finite union of its word loops in the based Schreier graph of $G$ is connected and has fundamental group mapping isomorphically onto $G$. Complete the partial permutation of each colour on those vertices to a permutation. The resulting finite cover represents a subgroup $J$ of finite index in which $G$ is a free factor, by extending a spanning tree. Let $Q=F/R$ be any finite quotient with $R$ contained in the normal core of $J$. On the cover above $J$ gauge the phases of all lifts of a spanning tree to one, fixing the gauge on the fibre above the basepoint. Conditional on the tree phases, the other phases remain independent uniform circle variables. They give the arrow phases of a basis of $J$ on $J/R$. Changing to a basis extending the given tuple is an automorphism of the phase torus, since the word substitutions are monomials and the inverse substitutions cancel backtracking. It preserves Haar probability.

Restrict to the image of $G$ in $Q$. On this orbit the tuple therefore acts with independent phases. Every other orbit has the same law by left translation. No independence between orbits is needed for expectation. As $R$ eventually lies in each finite-index normal subgroup of $F$, these orbit actions approach the free action of $G$. The preceding convergence applies.

At a fixed $Q$, let $r$ be the rank of $F$ and $a_1,\ldots,a_r$ a basis. Use the finite image under
\begin{equation}\label{p47:lamp}
  a_j\longmapsto(\delta_{(1,j)},\overline a_j)
          \ \in\ (\Z/M\Z)^{Q\times\{1,\ldots,r\}}\rtimes Q ,
\end{equation}
where $Q$ acts by left translation. The right shifts on the whole finite group are a sum of regular representations of the image. Fourier transformation on the abelian factor gives the uniform average over independent $M$th roots of unity on all generator arrows of $Q$, since at site $x$ the added coordinate is $(x,j)$. The Moore--Penrose inverse respects direct sums and unitary conjugation, so this identification includes singular fibres.

For a fixed tuple with the above covering condition and a compact set of coefficients, these grid averages converge uniformly to the circle averages as $M\to\infty$. Otherwise choose convergent coefficients along a failing subsequence. Couple the grids to a uniform phase vector by rounding. On every orbit the limiting phase vector avoids the poles almost surely and the limiting denominator is invertible almost surely. Hence the rounded matrices eventually have invertible denominators and their eigenvalue measures converge by continuity of polynomial roots. Apply bounded convergence in the bounded Lipschitz metric to both averages. In particular singular fibres occupy a vanishing fraction uniformly, even though an individual singular fibre may have a large inverse on its support.

Enumerate tuples, sizes, degrees and closed coefficient balls of integral radii, and enumerate the finite quotients of $F$. At stage $n$ intersect the previous kernel with the next quotient kernel and the covering cores for the first $n$ tests. Use this intermediate quotient for \eqref{p47:lamp}, with $M$ large enough that the first $n$ grid average errors are below $1/n$. The resulting tower is cofinal and has the stated uniform convergence for every test. One may also take $M\ge n|Q|$ to retain the simultaneous algebraic multiplicity assertion of Theorem~\ref{p54:normal}. The kernel on $R$ records the signed counts of traversals modulo $M$ on the Cayley graph of $Q$. A spanning tree identifies them with the coordinates in the abelianization of $R$ modulo $M$, giving the kernel $[R,R]R^M$ used there.
\end{proof}

\begin{corollary}\label{p47:simultaneous}
A single cofinal normal tower has all the conclusions of Theorems~\ref{p54:normal}, \ref{p54:energy}, \ref{p53:regular} and~\ref{p47:normal}, including the prescribed finite ranges of orders and lengths in the first theorem.
\end{corollary}
\begin{proof}\pf{simultaneous}
At step $n$ take the intersection of the three required intermediate kernels and the preceding final kernel. The rank threshold in Lemma~\ref{p54:moving} can be imposed by one more finite quotient, as in the proof of Theorem~\ref{p54:normal}. All covering requirements persist on refinement. Write $q=[F:R]$ for this intermediate index. Choose one $M$ large enough for both finite lists of grid comparisons and for
\[
  2 b l(2 b+1)q/M\le\epsilon_n
\]
through the prescribed range, with $M\ge nq$. Both constructions give the same quotient $F/([R,R]R^M)$. The estimates for continuous phases hold along every such cofinal intermediate sequence. The energy argument uses only integral finite models and the multiplicity estimate. This proves the simultaneous claim.
\end{proof}

\begin{corollary}\label{p47:network}
On the tower of Corollary~\ref{p47:simultaneous} let $s,u_1,\ldots,u_d$ freely generate their subgroup. Let $A_0,U,V$ be rational matrices in $s$ with no poles on the circle. Split their state space into observed and internal coordinates and put
\[
 A=A_0+U\Pi^{-1}V=\begin{pmatrix}D&C\\ B&T\end{pmatrix},
 \qquad A_0=\begin{pmatrix}D_0&C_0\\ B_0&T_0\end{pmatrix}.
\]
Suppose $I-T_0$ is invertible on the circle and $I-T$ is invertible both in the free model and on all sufficiently deep quotients. Then the regular quotient laws of $D+C(I-T)^{-1}B$ converge to its Brown measure. In particular the conclusion holds for an acyclic directed network with rational edge weights in $s$ and with each other generator used on a single edge, in either orientation. Only the subgraph on the internal vertices need be acyclic.
\end{corollary}
\begin{proof}\pf{network}
Write $U=(U_o^t,U_i^t)^t$, $V=(V_o,V_i)$ for the two decompositions and $E=(I-T_0)^{-1}$. For observed input $x$, internal state $h$ and $y=\Pi^{-1}(V_ox+V_i h)$, the internal equation gives $h=E(B_0x+U_i y)$. Substitution yields
\[
 D+C(I-T)^{-1}B
 =D_0+C_0EB_0+
 (U_o+C_0EU_i)(\Pi-V_iEU_i)^{-1}(V_o+V_iEB_0).
\]
The two Schur complements of the system in $h,y$ are $I-T$ and $\Pi-V_iEU_i$, with respective pivots $\Pi$ and $I-T_0$. Thus the inversions are legitimate and Theorem~\ref{p47:normal} applies. For the network, invert individual generators as necessary and put the two rational weights flanking each generator in the corresponding column and row. A topological order makes $T,T_0$ strictly triangular.
\end{proof}

\begin{research}\label{question-1}
For a group matrix with positive free determinant, do independent phases give mean-square convergence of the normalized logarithm on every cofinal normal chain? A repeated generator on several coordinates allows different minors to contribute to the same phase monomial.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{IV}{Sharp word-length estimates and finite moment tests}{unitIV}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{IV:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{IV:#1}, \hyperref[IV:proof:#1]{proof on p.~\pageref*{IV:proof:#1}}}
\newcommand{\F}{\mathbb F}
\newcommand{\hS}{_{\mathrm{HS}}}
\newcommand{\nc}{\mathrm{nc}}

\section{Two estimates for the singular spectrum}
A polynomial in a single Haar unitary can vanish to order $2\ell$ on the circle if its powers run from $-\ell$ to $\ell$. An upper triangular matrix with this polynomial repeated $r$ times on its diagonal and ones just above the diagonal can multiply the order by $r$. We prove that an arbitrary number of free generators gives exactly the same worst exponent.

Write $F$ for the free group on $a_1,\ldots,a_d$, put $a_0=1$, and use left translation $u$ with group trace $\tau$. At a tuple $U$ of unitaries in a finite von Neumann algebra with faithful tracial state $\varphi$, put $U_0=1$. Write $\dim$ and $\rank$ using $\Tr\otimes\varphi$ with ordinary matrix trace. At matrices of order $N$ this divides ordinary rank by $N$. A subscript $F$ denotes evaluation at $u$. For a matrix $T$ over $\C F$ of free rank $r$ put
\[
       D_U(T,s)=r-\dim 1_{(s,\infty)}(|T(U)|),\qquad s\ge0.
\]
This counts both lost rank and small positive singular values. In the free model it is the mass of $(0,s]$.

\begin{maintheorem}\label{IV:power}
Let $r>0$ and let the reduced words of $T$ have length at most $\ell\ge1$. Set $p=2r\ell$, or $p=r\ell$ if only words without inverses occur. Then
\[
                     D_F(T,s)\le C_T s^{1/p}\qquad (0<s\le1).
\]
In particular the Novikov--Shubin invariant defined from $|T|$ is at least $1/p$. Both exponents are best possible for every $r,\ell$.
\end{maintheorem}

\begin{maintheorem}\label{IV:ranks}
Suppose $\varphi(U_g)=0$ for each nonidentity reduced word $g$ of length at most $4R$, with $R\ge1$ an integer. Then simultaneously for all complex rectangular affine pencils $L=A_0+\sum_{i=1}^d A_i x_i$ of noncommutative rank $r$,
\[
        0\le r-\rank L(U)\le\frac{r}{R+1}.
\]
For every $T$ as in Theorem~\ref{IV:power} one has
\[
        0\le D_U(T,s)\le C_T\big(s^{1/p}+(R+1)^{-1}\big)\qquad(0\le s\le1).
\]
At zero the constant multiplying $(R+1)^{-1}$ can be taken to be the free rank of any affine linearization obtained by the eliminations in Section~\ref{IV:linearization}.
\end{maintheorem}

Here noncommutative rank is rank over the free skew field. The first bound applies even when the pencil size varies with $R$. The power of $R$ is optimal. For a cyclic shift of order $4R+1$ with $d=1$, the rank loss of $(1-x_1)I_r$ is $r/(4R+1)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,line width=.68pt]
\definecolor{leaf}{RGB}{16,108,103}
\tikzset{var/.style={circle,draw=MidnightBlue,fill=MidnightBlue!5,inner sep=2.4pt},eq/.style={rectangle,draw=black!65,fill=black!6,inner sep=2.5pt}}
\node[var] (w) at (0,0) {$v$};
\node[eq] (r) at (2.1,0) {$0$};
\draw[->,MidnightBlue] (w)--node[above]{$q_i(v)$}(r);
\foreach \v/\h/\j in {a/1.03/j,b/-1.03/k}{
\node[var] (\v) at (4.65,\h) {$v_{\j}$};
\draw[->,leaf] (r)--node[sloped,above]{$\sum_{h\ne\j}q_h(v_{\j})$}(\v);
\foreach \t/\b in {.45/i,-.45/{}}{
\node[eq] at (6.4,\h+\t) {$0$};
\draw[->,leaf] (\v)--(6.17,\h+\t);
}}
\draw[black!28] (7.15,-1.73)--(7.15,1.73);
\node[anchor=west] at (7.48,1.37) {$\displaystyle A_i v+A_jv_j+A_kv_k=0$};
\node[anchor=west,text=MidnightBlue] at (7.48,.42) {$\displaystyle q_i(v)\ \le\ \sum_{h\ne j}q_h(v_j)+\sum_{h\ne k}q_h(v_k)$};
\node[anchor=west] at (7.48,-.61) {$\displaystyle \sum_i q_i(v)=\|v\|^2$};
\node[anchor=west] at (7.48,-1.42) {after a fixed change of coordinates.};
\end{tikzpicture}
\caption{Propagation at one equation with three colours. The square receives the part $q_i$ of the incoming vector. Each new circle sends on everything except the part assigned to its edge back to the square. The inequality charges disjoint forward edges, so summing it costs nothing at a branching vertex. The weights come from the inverse on a tree with one edge deleted.}\label{IV:fig}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Sharp powers&Theorem~\go{power}. The count of factors by word length is Lemma~\go{count}.\\
Uniform ranks&Theorem~\go{ranks}. The Gram matrix version is Proposition~\go{gram}.\\
One finite quotient&Corollary~\go{finite} recovers all ranks in a prescribed size range.\\
Permutation models&Proposition~\go{local} allows exceptional vertices and arbitrary unitary maps along edges.\\
Unperturbed law&Theorem~\go{scalar} expresses the deficit in the second radial moment by one integral.\\
Brown measure&Theorem~\go{smooth} gives a sufficient perturbation rank and norm at radius $R$.\\
Jordan blocks&Corollary~\go{powers} bounds the number of long chains at every shift.\\
Singular logarithm&Corollary~\go{log} allows logarithmic cutoff cost $o(R)$.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Relation to earlier work.}
Sauer \cite[Section 3]{b54-sauer} proves positivity and rationality of the finite Novikov--Shubin invariants for virtually free groups by algebraicity. L\"uck \cite{abel} gives quantitative estimates over free abelian groups. We seek the optimal exponent in terms of rank and word length. For a fixed matrix on sofic approximations see Jaikin-Zapirain \cite[Theorem 1.3]{jai}. We use the rank theorem of Mai, Speicher and Yin \cite{b54-msy} to obtain estimates at a single substitution, uniform over the coefficients at zero. The finite-dimensional rank criteria used below are collected in \cite[Theorem 1.4]{b54-scale}.
\section{From a branch inverse to a quadratic inequality}
The free rank of a polynomial matrix equals its inner rank by \cite[Theorem 1.1]{b54-msy} for the free Haar tuple. A factorization through that many columns gives the upper bound on rank at every substitution. One may pad rectangular matrices by zeros. Every matrix of rank $r$ in the free skew field has an invertible submatrix of order $r$, by elimination over a division ring. For group matrices the same conclusions follow on removing inverse letters by Schur complements as in Section~\ref{IV:linearization}.

Call a square pencil of order $m$ full if its free rank is $m$. Then
\[
                \dim\sum_i A_i V\ge \dim V\quad(V\subset\C^m)
\]
by restriction of the free operator to $V$. Call the inequality strict if it is strict for every proper nonzero $V$. Equality gives a simultaneous block upper triangular form by choosing bases adapted to $V$ and its image sum. Both diagonal pencils are full, by invertibility over the skew field. Iteration gives full diagonal pencils with strict inequality. The adjoint coefficient tuple also has strict inequality in this case, by taking orthogonal complements.

\begin{lemma}\label{IV:weights}
For a full pencil with strict inequality there are coordinates in the domain and positive semidefinite matrices $Q_i$ with $\sum_i Q_i=I$ such that every relation $\sum_i A_i v_i=0$ satisfies
\begin{equation}\label{IV:relation}
        \|v_i\|^2\le\sum_j \langle(I-Q_j)v_j,v_j\rangle\quad\text{for every }i.
\end{equation}
Here and below the $A_i$ are written in the indicated coordinates.
\end{lemma}
\begin{proof}\pf{weights}
Make a bipartite graph with column and row copies of $F$. Join column $g$ to row $a_i g$ by colour $i$. Contracting the matching of colour zero gives the Cayley tree, so the graph is a tree. On rows followed by columns put
\[
             H=\begin{pmatrix}0&L(u)\\L(u)^*&0\end{pmatrix}.
\]
For $t>0$ let $X,Y$ be the row and column diagonal blocks of $(tI-iH)^{-1}$ at one site. Right translation makes them independent of the site. They are positive definite since the diagonal blocks come from $t(t^2+H^2)^{-1}$. Write $X_j,Y_j$ for the corresponding endpoint blocks after removing an edge of colour $j$. Schur complementation of the disjoint branches gives
\begin{align*}
 X^{-1}&=tI+\sum_j A_jY_j A_j^*,& X_j^{-1}&=X^{-1}-A_jY_j A_j^*,\\
 Y^{-1}&=tI+\sum_j A_j^*X_j A_j,&Y_j^{-1}&=Y^{-1}-A_j^*X_j A_j .
\end{align*}
For this paragraph put
\[
 C_j=X^{1/2}A_jY_j^{1/2},\quad B_j=Y_j^{-1/2}Y^{1/2},\quad
 Q_j(t)=Y^{1/2}A_j^*X_j A_jY^{1/2}.
\]
The row $C=[C_0\ \cdots\ C_d]$ is a contraction, and
\[
 B_j^* B_j=I-Q_j(t),\quad I-C_j^*C_j=B_jB_j^*,\quad
 \sum_j Q_j(t)=I-tY .
\]
The middle identity follows by inverting $Y^{-1}=Y_j^{-1}+A_j^*X_j A_j$ and using $X=(X_j^{-1}+A_jY_j A_j^*)^{-1}$.

For an original relation $\sum A_j v_j=0$ set $w_j=Y^{-1/2}v_j$. Then $z=(B_j w_j)_j$ belongs to $\ker C$. The projection onto this kernel is at most $I-C^* C$. Hence the map from $\ker C$ to its $i$th coordinate, followed by $B_i^{-1}$, is a contraction. Indeed its product with its adjoint is at most $B_i^{-1}(I-C_i^* C_i)B_i^{-*}=I$. This proves $\|w_i\|^2\le\sum\|B_j w_j\|^2$.

Put $a=\Tr Y^{-1}$. Along a sequence $t\downarrow0$ take limits
\[
 W=\lim Y^{-1}/a,\qquad H_j=\lim Y^{-1/2}Q_j(t)Y^{-1/2}/a .
\]
They exist after passage to a subsequence by positivity and the trace bound. Fullness gives $tY\to0$ by spectral calculus, since $\ker L(u)=0$. Thus $t/a\to0$, $\Tr W=1$ and $\sum H_j=W$. The inequality just proved gives
\begin{equation}\label{IV:semi}
 \langle Wv_i,v_i\rangle\le \sum_j\langle(W-H_j)v_j,v_j\rangle .
\end{equation}

We show that $K=\ker W$ attains equality in the subspace inequality. Put $V=K^\perp$, $n=\dim V$, $J=\sum A_jK$. Pass to the quotient of the target by $J$. Every relation there on $V$ lifts to one on $\C^m$ by adding elements of $K$ to the inputs. These additions cost zero in \eqref{IV:semi}. Make $W$ the identity on $V$, and write $Q_j$ for the resulting forms $H_j$ on $V$. They sum to the identity.

For $\epsilon>0$ change each input in the quotient relation to $z_j=(I-Q_j+\epsilon I)^{1/2}v_j$. If $P$ projects onto this space of transformed relations, \eqref{IV:semi} gives
\[
           P_{ii}\le I-Q_i+\epsilon I .
\]
Indeed the $i$th coordinate followed by the inverse square root is a contraction there. Taking traces shows
\[
     m-\dim J\ge\rank(I-P)\ge n-(d+1)n\epsilon.
\]
Thus $\dim J\le\dim K$ and fullness forces equality. Since $W\ne0$, strictness gives $K=0$. This proves the assertion on the entire space.
\end{proof}

\section{Propagation and rank}
Use the coordinates in Lemma~\ref{IV:weights}, and write $q_i(v)=\langle Q_i v,v\rangle$. For matrices $v$ sum over columns, with Hilbert--Schmidt norm. At a row with incoming colour $i$, \eqref{IV:relation} says precisely
\[
                     q_i(v_i)\le\sum_{j\ne i}\sum_{h\ne j}q_h(v_j).
\]
For an inhomogeneous equation with right side $b$ this becomes
\begin{equation}\label{IV:source}
        q_i(v_i)^{1/2}\le
        \left(\sum_{j\ne i}\sum_{h\ne j}q_h(v_j)\right)^{1/2}+c\|b\| .
\end{equation}
Subtract a fixed linear right inverse on the range of the row $[A_j]_j$, then use the triangle inequality for each seminorm. This is the estimate at the square in Figure~\ref{IV:fig}.

Let $B_R$ consist of the column vertices within $2R$ edges of column $1$. Put
\[
 G_R=(\varphi(U_g^* U_h))_{g,h\in B_R},\qquad \Gamma_R=\|G_R\|.
\]
Every row within $2R-1$ edges has a label in $B_R$, by the edge of colour zero. Every label in $B_R$ has word length at most $2R$, so the moment hypothesis gives $\Gamma_R=1$.

\begin{proposition}\label{IV:gram}
For a full pencil of order $m$ the rank loss is at most $m\Gamma_R/(R+1)$. Under strict inequality,
\[
        D_U(L,s)\le c_L\Gamma_R\big(s+(R+1)^{-1}\big),\qquad 0\le s\le1 .
\]
\end{proposition}
\begin{proof}\pf{gram}
First assume strictness. Use the changed coordinates and let $E$ be the spectral projection of $|L(U)|$ on $[0,s]$, of dimension $\delta$. Write $v_g$ for the matrix obtained from $E$ entrywise by $x\mapsto\varphi(U_g^*x)$ and $b_h$ for the corresponding matrix of $L(U)E$ at row $h$. The equations and the Gram bound give
\[
 \sum_i A_i v_{a_i^{-1}h}=b_h,\quad
 \sum_{g\in B_R}\|v_g\|\hS^2\le\Gamma_R\delta,\qquad
 \sum_{h\in B_R}\|b_h\|\hS^2\le\Gamma_R s^2\delta .
\]
Indeed synthesis of the $U_g$ in tracial $L^2$ has squared norm $\Gamma_R$. Also $\Tr v_1=\delta$, so $\|v_1\|\hS\ge\delta/\sqrt m$.

At distance $2k$ sum $q_i(v_g)$ on the edges going away from the root and call the sum $E_k$. At $k=R$ use the same outgoing weights without further equations. Write $F_k$ for the sum of squared row errors at distance $2k+1$. Each forward column has a unique parent. Thus \eqref{IV:source} and the triangle inequality in Euclidean space give
\[
 E_0=\|v_1\|\hS^2,\quad \sqrt{E_k}\le\sqrt{E_{k+1}}+c\sqrt{F_k},\quad
 \sum_{k=0}^R E_k\le\Gamma_R\delta .
\]
For $s=0$ the energies are nondecreasing. For $0\le n\le R$ average the inequalities from the root to levels $0,\dots,n$ and use Cauchy--Schwarz to get
\[
 \frac{\delta}{\sqrt m}\le\sqrt{\Gamma_R\delta}
          \left((n+1)^{-1/2}+c s\sqrt n\right).
\]
Use $n=R$ at zero and $n=\min(R,\lfloor 1/s\rfloor)$ otherwise. Undoing the fixed coordinate change rescales the threshold by at most a fixed factor, by the variational principle. The zero estimate is unchanged.

For a block upper triangular matrix the kernel dimension is at most the sum for the diagonal blocks. Project onto the last coordinates and use additivity of dimension for the kernel and closed image, then iterate. The decomposition preceding Lemma~\ref{IV:weights} proves the general rank assertion.
\end{proof}

In particular, if each nonidentity moment through length $4R$ has absolute value at most $\eta$, one may use $\Gamma_R\le1+(|B_R|-1)\eta$. The row error and the kernel use the same word set.
\section{Counting the diagonal factors}\label{IV:linearization}
For a full square group matrix $P$ of order $r$, replace a term $U x_i^{-1}V$ by the Schur complement with corner $x_i$ and off-diagonal entries $U,-V$, including their positions and scalar coefficients. After removing the inverses, split nonconstant products in the same manner with corner $1$. This gives a full affine pencil $L$. At a unitary substitution it is equivalent to $P\oplus I$ by operations whose norms and inverse norms are bounded in terms of the original expression. At arbitrary invertible substitutions of size $n$ we have
\begin{equation}\label{IV:det}
      \det L(X)=\det P(X)\prod_i(\det X_i)^{e_i}
\end{equation}
with nonnegative integers $e_i$ counting the removed inverse letters. For words without inverses this holds at every substitution with all $e_i=0$.

Decompose $L$ as before. Call a diagonal block a unit if it has an inverse over $\C F$, or over the free polynomial algebra when using only nonnegative words. Such blocks have uniformly bounded inverses on unitary tuples. In counting the remaining blocks the next divisibility is useful.

\begin{lemma}\label{IV:degree}
Let an ordinary matrix be formed from $k$ by $k$ blocks by rational operations on independent generic $k$ by $k$ matrices and a central variable $z$. Scalar entries in the block formulas stand for scalar multiples of the identity. If its determinant is nonzero, its degree at infinity in $z$ is a multiple of $k$, with a polynomial of degree $h$ assigned degree $h$.
\end{lemma}
\begin{proof}\pf{degree}
Over $\C(s,t)$ take generators $a,b$ with $a^k=s$, $b^k=t$, $ba=\zeta ab$ for a primitive $k$th root $\zeta$. The $a^i b^j$ for $0\le i,j<k$ become a matrix basis after adjoining $k$th roots of $s,t$, by the diagonal clock and cyclic shift matrices scaled by these roots. The algebra is a division algebra. After clearing denominators its elements are finite sums of distinct monomials in $a,b$ with complex coefficients, and the lexicographically highest monomials multiply without cancellation. The same proof works after adjoining independent central indeterminates.

Use independent generic linear combinations of this basis for the generic matrices. Over the splitting field the change of variables is invertible, so it preserves the degree under discussion. Eliminate the block matrix over the division algebra with central indeterminate $z$. Every nonzero pivot has a Laurent expansion at infinity with invertible leading coefficient. Its split determinant has degree $k$ times its leading exponent, and elimination adds these degrees. The Laurent expansions follow by a geometric series for each inversion. This also proves the assertion for $k=1$.
\end{proof}

\begin{lemma}\label{IV:count}
If $P$ has word length at most $\ell$, at most $2r\ell$ diagonal blocks are nonunits. For nonnegative words at most $r\ell$ are nonunits in the polynomial algebra.
\end{lemma}
\begin{proof}\pf{count}
Each full block $D$ admits an invertible evaluation at some finite size. Indeed it has no shrunk subspace, so the homogeneous pencil with an extra matrix for the constant term has an invertible evaluation by \cite[Theorem 1.4]{b54-scale}. Choose all inputs invertible by openness and divide on the right by the extra matrix.

Each nonunit also admits a singular evaluation. Over the indicated algebra take the left module of rows modulo left combinations of the rows of $D$. It is nonzero, since a left inverse would be a two-sided inverse in the free skew field and hence in the algebra. The classes $v_j$ of the coordinate rows form a nonzero column satisfying $Dv=0$. In the finite-dimensional span of these classes and their one-letter images, extend the action of each generator on the span of the classes to a linear map on the whole space. In the group case each partial map is injective and can be extended invertibly. This realizes the singular evaluation since $D$ is affine.

By taking repeated direct sums choose a common size $n$ admitting both tests for every nonunit and the first for all units. We can take $n=2k$. For nonnegative words substitute generic $n$ by $n$ matrices $X_i+zY_i$. Each nonunit gives positive degree in $z$, since a line can join its two tests. By Lemma~\ref{IV:degree} its degree is at least $n$. The determinant on the right of \eqref{IV:det} has degree at most $nr\ell$. The block determinants multiply up to a nonzero constant, proving the polynomial assertion.

For group words use
\begin{equation}\label{IV:shear}
      X_i(z)=\left(I+z S_i
       \begin{pmatrix}0&I_k\\0&0\end{pmatrix}
      S_i^{-1}\right)X_i
\end{equation}
with generic invertible $S_i,X_i$. Both $X_i(z)$ and $X_i(z)^{-1}$ are affine in $z$, and their determinants are constant. We verify that every nonunit contributes positive degree. If its determinant were constant in $z$ for all these simultaneous changes, one could vary just one input by any rank-one transvection. Indeed keeping some of the $k$ elementary arrows and scaling the others to zero gives all lower ranks by conjugation and limits, including the zero change at every other input. Elementary transvections generate $\mathrm{SL}_n$, so the determinant would depend only on the determinants of the inputs. To exclude this possibility we may first double the common test size. Take a direct sum of a singular test with invertible inputs of prescribed compensating determinants, giving singular output on the same determinant fibre as a doubled nonsingular test.

Split each generic matrix in \eqref{IV:shear} into four independent blocks of size $k$. Each nonunit contributes degree at least $k$ by Lemma~\ref{IV:degree}. The degree in \eqref{IV:det} is at most $2kr\ell$, giving the bound.
\end{proof}

\section{The sharp estimates}
\begin{proof}[Proof of Theorem~\ref{IV:ranks}]\pf{ranks}
A full submatrix of order $r$ and Proposition~\ref{IV:gram} prove the affine estimate, since compression cannot increase singular numbers. For a group matrix the rank identity in the free field follows by the same eliminations as in \eqref{IV:det}, applied to rectangular matrices. Each added corner increases the rank by one on both sides. This proves the claim at zero by applying the affine bound to the whole linearization.

For the estimate at $s>0$, take a full submatrix $P$ of order $r$ in $T$. Linearize $P$ and use the triangular form. For $0<a\le1$ impose on each input coordinate block the condition of being orthogonal to the singular subspace on $[0,a]$ of its diagonal block, imposing no condition at units. By Proposition~\ref{IV:gram} the codimension is at most
\[
                   C_T\Gamma_R(a+(R+1)^{-1}).
\]
On this subspace solve the triangular inequalities from the last row upwards. At a nonunit, bounding an input block by its diagonal image costs $a^{-1}$, and at a unit it costs a fixed constant. All off-diagonal blocks have uniformly bounded norm. Thus $\|v\|\le C_T a^{-h}\|L(U)v\|$ with $h$ the number of nonunits. Lemma~\ref{IV:count} gives $h\le p$.

For sufficiently small $s$ choose $a=(C s)^{1/p}$ with $C$ large enough to cover the bounded changes of coordinates. More explicitly, pull the subspace back through the right change of coordinates from $P\oplus I$ to $L$, then intersect with the original input space. The codimension does not increase, and the lower bound on this subspace exceeds $s$. Hence $T(U)$ has singular dimension above $s$ at least $r$ minus the displayed codimension, by the dimension inequality for intersecting projections. Larger $s$ follow by increasing the constant. This argument also gives the assertion with a factor $\Gamma_R$ for arbitrary unitary tuples.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IV:power}]\pf{power}
Take $U=u$ and let $R\to\infty$. For sharpness take the upper triangular matrix of the introduction with diagonal $u_1^{-\ell}(1-u_1)^{2\ell}$, or $(1-u_1)^\ell$ for nonnegative words. At $u_1=e^{i\theta}$ near $1$ the largest $r-1$ singular values are bounded above and away from zero, so the least is comparable to $|\theta|^p$ by the determinant. Haar measure gives the claimed exponent.
\end{proof}

The proof also permits unequal length bounds in different rows of a full minor, replacing $r\ell$ by their sum. In the triangular estimate only nonunits along one increasing path of nonzero off-diagonal blocks need be counted, by expanding the recursion. Thus a direct sum takes the worst exponent of its summands.
\section{Finite models and logarithms}

\begin{corollary}\label{IV:finite}
Given $d,m\ge1$, there is an explicit finite quotient $Q$ of order at most $(2d+2)^{O(m)}$ for which
\[
     \rank_{\nc} L=\left\lceil |Q|^{-1}\rank_{\C} L_Q\right\rceil
\]
for every rectangular affine pencil of rank at most $m$. Here $L_Q$ uses the regular permutations. The formula holds on every quotient separating the nonidentity words through length $4m$. In any model with these moments and integer ranks the ranks themselves agree.
\end{corollary}
\begin{proof}\pf{finite}
Take $R=m$ in Theorem~\ref{IV:ranks}. For an explicit choice put
\[
       S=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
       V=\begin{pmatrix}1&0\\2&1\end{pmatrix}.
\]
They freely generate by ping-pong on $|x|>|y|$ and $|x|<|y|$, since every nonzero power of each takes the opposite cone strictly into its own. For an alternating word starting and ending in different generators first conjugate it to start and end in the same generator. The conjugates $S^i V S^{-i}$, $1\le i\le d$, freely generate by reduction and have maximum row sum norm at most $B=3(2d+1)^2$, as do their inverses. Reduce modulo $2+B^{4m}$. A nonidentity word in range differs from the identity by an integral matrix with a nonzero entry of smaller absolute value than the modulus. The image has order at most the fourth power of the modulus.
\end{proof}

For a rational expression presented as $D+VB^{-1}W$ in affine blocks with $B$ of order $k$ invertible over the free field, apply the formula to the matrix with rows $(D,V)$ and $(-W,B)$, and subtract $k$ after rounding. The finite matrix $B_Q$ can be singular. A size bound on the whole auxiliary matrix suffices. Likewise, an affine linearization of a group matrix uses the formula followed by subtraction of the number of auxiliary rows.

\begin{proposition}\label{IV:local}
Let permutations act on $N$ sites, with arbitrary unitary maps between fibres of a common dimension at each step. Let $\beta$ be the fraction of sites $x$ where the maps $g\mapsto gx$, $g\in B_R$, fail to be injective. Then for affine pencils the rank loss is at most
\[
                  r\big(\beta+(1-\beta)/(R+1)\big).
\]
For a fixed $T$ as in Theorem~\ref{IV:power},
\[
               D_U(T,s)\le C_T\big(s^{1/p}+(R+1)^{-1}+\beta\big)
                 \qquad (0\le s\le1).
\]
In particular for independent uniform permutations and fixed $d\ge2$ one can take $R=\lfloor c_d\log N\rfloor$ and $\beta\le N^{-1/3}$ with probability tending to one.
\end{proposition}
\begin{proof}\pf{local}
For a strict full block use the projection $E$ of Proposition~\ref{IV:gram}. At a good site take the columns of $E$ indexed by that site. Evaluate them along the tree and transport each value back to the initial fibre by the inverse word map. This gives the same equations with row errors read from $L(U)E$, because the transport to row $a_i g$ is the transport to column $g$ followed by the edge map. Injectivity bounds the two sums of squares by the squared norms of the selected columns. At zero the trace $\delta_x$ of the diagonal block at this site therefore satisfies $\delta_x^2/(mf)\le\delta_x/(R+1)$, where $f$ is the fibre dimension. At bad sites use $mf$.

At positive $s$, write $e_x$ for the squared norm of the selected columns of $L(U)E$. The averaged inequality of Proposition~\ref{IV:gram} gives
\[
       \delta_x^2/(mf)\le 2\delta_x/(n+1)+2c^2n e_x .
\]
Sum on good sites, use $\sum_x e_x\le s^2\sum_x\delta_x$ and Cauchy--Schwarz. If the good sites carry at least half the trace this gives the previous bound up to a constant. Otherwise the normalized trace is at most $2m\beta$. The compression and triangular arguments are unchanged.

For a fixed pair of distinct labels an unintended equality at a given site has probability $O(R^2/N)$ when $R=O(\log N)$. Expose the reduced word of length at most $4R$ until its first repeated site. Before then each new endpoint is uniform among at least $N-4R$ choices. Sum over pairs, use $|B_R|\le(2d+1)^{2R}$, and take $c_d$ small enough that the expectation of $\beta$ is $o(N^{-1/3})$. Apply Markov's inequality.
\end{proof}

\begin{corollary}\label{IV:powers}
Let $T$ be a square group matrix of order $b$ and let $m$ be the order of a fixed affine linearization of $T-\lambda I$, uniform in $\lambda$. In an $N$-dimensional unitary model satisfying the moment hypothesis, the number of Jordan blocks at any $\lambda$ of length greater than $b$ is at most
\[
                  N(b+1)m/(R+1).
\]
For each $j\ge1$ the free nullity of $(T-\lambda I)^j$ is determined simultaneously for all $\lambda$ by rounding the finite normalized nullity down if $R\ge jm$.
\end{corollary}
\begin{proof}\pf{powers}
Represent the power kernel by $j$ successive equations $(T-\lambda I)v_i=v_{i+1}$ with $v_{j+1}=0$. The auxiliary coordinates in each linearization are uniquely determined, and the successive original coordinates are determined by $v_1$. Thus both nullities are unchanged by passing to this affine system of order $jm$. Apply Theorem~\ref{IV:ranks}. The free nullities stabilize by $b$ because they are increasing integers at most $b$ and equality persists. Subtract the $b$th nullity from the next one to count the long blocks.
\end{proof}

\begin{corollary}\label{IV:log}
Let $T$ have full column rank in the free model. In the models of Theorem~\ref{IV:ranks} with $R\to\infty$ and $\epsilon_R\downarrow0$ satisfying $|\log\epsilon_R|=o(R)$,
\[
 (\Tr\otimes\varphi)\log\max(|T(U)|,\epsilon_R)
               \longrightarrow (\Tr\otimes\tau)\log|T(u)|.
\]
For Proposition~\ref{IV:local} require also $\beta|\log\epsilon_R|\to0$. In finite models convergence without a cutoff is equivalent to
\[
       \frac1N \sum_{\sigma<\epsilon_R}\log(\epsilon_R/\sigma)\longrightarrow0 ,
\]
where the sum counts all singular values on the domain with multiplicities and $N$ is the total dimension of the substitution. A zero contributes infinity.
\end{corollary}
\begin{proof}\pf{log}
The singular laws converge weakly by the moments and bounded norms. In the local case each fixed nonidentity word eventually lies in $B_R$ and its normalized trace has modulus at most $\beta$. Between $\epsilon_R$ and a fixed $a\in(0,1)$ the change in the logarithmic integral is bounded by
\[
 \int_{\epsilon_R}^a D_U(T,s)\frac{ds}{s}
   \le C_T\left(p a^{1/p}+\big((R+1)^{-1}+\beta\big)|\log\epsilon_R|\right)
\]
with $\beta=0$ in the moment case. Pass to the limit and then let $a\downarrow0$. Subtraction gives the equivalence.
\end{proof}

\section{A perturbation of prescribed rank}
An unrestricted moment approximation permits nilpotent blocks whose lengths tend to infinity arbitrarily slowly. The radius in Theorem~\ref{IV:ranks} permits a quantitative choice before the coefficients are given.

\begin{maintheorem}\label{IV:smooth}
Let $A$ be a fixed square group matrix of order $b$ and let $m$ be the size of an affine linearization of $A-zI$, using the same steps at every shift. Suppose unitary matrices of order $N$ have the moments of Theorem~\ref{IV:ranks} with $R\to\infty$, or satisfy Proposition~\ref{IV:local} with total dimension $N$ and $\beta=o(R^{-2})$. Put
\[
        n=bN,\qquad k=\lceil mN/R\rceil,\qquad
        t_R\downarrow0,\quad |\log t_R|=o(R).
\]
Let $U,V$ be independent uniform complex orthonormal $k$-frames in $\C^n$, independent of the model. Then the empirical eigenvalue law of
\[
                          A(U_1,\ldots,U_d)+t_R UV^*
\]
converges weakly in probability to the free Brown measure of $A$. The assertion holds for independent uniform permutations with $R=\lfloor c_d\log N\rfloor$ as in Proposition~\ref{IV:local}.
\end{maintheorem}

\begin{proof}\pf{smooth}
Fix a shift where $A-zI$ is full. This excludes at most $b$ points since each nonzero free kernel has integer dimension and the eigenspaces at distinct eigenvalues are independent, with bounded coordinate projections obtained by polynomial interpolation.

We retain the leading constant of the rank bound at a small positive threshold. In a strict diagonal block of order $a$, apply the estimate in Proposition~\ref{IV:gram} at level $R$ and threshold $R^{-4}$. In the local model take the Euclidean norm over the good sites in the inequality
\[
      \delta_x/\sqrt{af}\le\sqrt{\delta_x/(R+1)}+c\sqrt{R e_x}
\]
from the propagation proof, with $f$ the fibre dimension. Thus in both cases the normalized singular dimension $\delta$ up to this threshold satisfies
\[
       \delta\le a\beta+\sqrt{a\delta}\big((R+1)^{-1/2}+C R^{-7/2}\big).
\]
Use $\beta=0$ in the moment case. Fixed changes of basis only change $C$. Solving the quadratic gives $\delta\le a/(R+1)+o(R^{-2})$. Sum over blocks and use triangular elimination as in Theorem~\ref{IV:ranks}. For $s_R=R^{-4m-1}$ the number of singular values of the shifted finite matrix below $s_R$ is at most
\[
                  N\big(m/(R+1)+o(R^{-2})\big)\le k
\]
eventually at this shift. Here the extra power of $R$ absorbs every fixed norm constant.

Write the singular values as $s_1\le\cdots\le s_n$. Let $h=\min(t_R,s_R)$ and $j=\#\{i:s_i<h\}\le k$. For the normalized logarithm $W$ of the absolute determinant after the perturbation we have
\begin{equation}\label{IV:minor}
        \E W\ge \frac1n\sum_i\log\max(s_i,h)
                       -\frac{k}{n}\big(1+\log(n/k)\big).
\end{equation}
Indeed diagonalize by singular vectors and multiply rows and columns of the first frame by independent uniform phases, preserving its law. The determinant is multiaffine in these phases by Cauchy--Binet. The coefficient using just the first $j$ row and first $j$ column phases is, up to a phase,
\[
                 t_R^j\prod_{i>j}s_i\,\det U_{[j],[j]}
                                         \overline{\det V_{[j],[j]}} .
\]
Integrating $\log|a+be^{i\theta}|$ gives $\log\max(|a|,|b|)$. Iterating bounds the average below by the log modulus of this coefficient. For a Haar frame the expected negative logarithm of the squared minor is $\sum_{i=1}^j(H_{n-i}-H_{j-i})$ for harmonic sums $H_p$, $H_0=0$. To see this, form the first $j$ columns by orthogonalizing independent standard complex Gaussians. The squared minor is the ratio of the Gram determinants on the first $j$ and on all $n$ rows. Successive squared orthogonal distances in dimension $p$ have gamma shapes $p-i+1$, so the expected logarithms differ by the stated sums by the gamma recurrence. The sum equals $nH_n-(n-j)H_{n-j}-jH_j\le j(1+\log(n/j))$, increasing in this upper bound through $k$. Empty minors cost zero. This proves \eqref{IV:minor}.

By Corollary~\ref{IV:log}, the right side of \eqref{IV:minor} converges to the free Brown potential at this shift. Conversely the perturbed singular laws converge weakly to the free singular law uniformly in the frames, since $t_R\to0$. Truncating the logarithm at any fixed positive threshold bounds the limsup from above by the free potential as the truncation decreases. Thus $W$ converges in mean absolute deviation at almost every shift.

On any disk the logarithmic potentials of probability measures supported in a fixed disk have uniformly bounded $L^2$ norms, by integration of the squared logarithmic kernel. This gives uniform integrability in the shift and hence local $L^1$ convergence in expectation. Taking distributional Laplacians proves the claim. The estimates apply conditionally along every deterministic sequence of good models. For random permutations the exceptional probability tends to zero by Proposition~\ref{IV:local}, so the claim follows also by selecting almost surely good subsubsequences.
\end{proof}

\section{One scalar test for the unperturbed law}

\begin{maintheorem}\label{IV:scalar}
Suppose uniformly bounded random matrices $A_N$ converge in $*$-moments in probability to $A$ in a tracial von Neumann algebra. Let $\nu_N$ be their empirical eigenvalue measures, and $\mu$ the Brown measure of $A$. Then $\nu_N\to\mu$ weakly in probability if and only if
\[
              \liminf_N \E\int |w|^2\,d\nu_N(w)\ \ge\
                               \int |w|^2\,d\mu(w).
\]
For the matrices of Theorem~\ref{IV:smooth} before perturbation, put $\epsilon=\exp(-\sqrt R)$, and let $s_i(z)$ be the singular values of $A_N-zI$ in increasing order. In those deterministic models and for independent permutations take a fixed disk $D$ centred at zero containing the common norm bound in its interior. Then
\begin{align*}
 \int |w|^2d\mu(w)-\E\int |w|^2d\nu_N(w)
   &= \frac{2}{\pi n}\E\int_D\sum_{i=1}^k
                   \log^+\frac{\epsilon}{s_i(z)}\,d^2z+o(1).
\end{align*}
It suffices to control this one integral over the first $k=\lceil mN/R\rceil$ directions.
\end{maintheorem}
\begin{proof}\pf{scalar}
Use such a disk for the general assertion too. Let $W_N$ and $U$ be the finite and limiting logarithmic potentials. For each fixed shift the logs of singular values truncated below at any $a>0$ converge in normalized average in probability to the corresponding trace. They bound $W_N$ above. Sending $a$ to zero shows $(W_N-U)_+\to0$ in probability for almost every shift. This difference is dominated on $D$ by a constant plus $|U|$, so convergence holds in expected $L^1(D)$.

For $|w|<L$ the circular mean formula gives
\[
    \int_{|z|\le L}\log|z-w|\,d^2z
       =\pi L^2(\log L-1/2)+\pi |w|^2/2 .
\]
The liminf condition thus forces the opposite difference to vanish in expected $L^1$ as well. Taking distributional Laplacians and using common compact support proves convergence. The converse follows by boundedness. This argument also gives the automatic reverse limsup inequality.

Now in the free group models the average logarithm clipped at $\epsilon$ tends to $U$ at almost every shift by Corollary~\ref{IV:log}. At most $k$ terms are clipped eventually at each such shift by the proof of Theorem~\ref{IV:smooth}. In the permutation case these assertions hold in probability, by the good-site estimate. The clipped average lies between $W_N$ and a constant. Its difference from $W_N$, and any partial sum of that nonnegative difference, are uniformly integrable on the product of the disk and the probability space by the uniform $L^2(D)$ bound for $W_N$. Consequently the clipped averages converge in expected $L^1(D)$, and the terms beyond $k$ cost $o(1)$ there. Apply the disk integral formula once more.
\end{proof}

\begin{research}\label{question-2}
Is there an absolute $C$ such that for every $d,m\ge2$ one can choose $d$ permutations on $N\le(dm)^C$ points, before the coefficients, so that rounding normalized rank up gives the noncommutative rank of every complex affine pencil of order $m$?
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{V}{Extension over a prescribed normal tower}{unitV}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{V:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{V:#1}, \hyperref[V:proof:#1]{proof on p.~\pageref*{V:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\TT}{\mathcal T}
\newcommand{\HH}{\mathcal H}
\newcommand{\bbF}{\mathbb F}
\newcommand{\B}{\mathcal B}

\section{Extension of a normal tower}
Let $S$ be a free group of finite rank, possibly trivial. By a tower we mean a descending sequence of finite index normal subgroups cofinal among all such subgroups. It recovers a square matrix over $\C S$ when the empirical eigenvalue measures in the regular representations of the quotients converge weakly to its Brown measure. Count algebraic multiplicities. Write $\ell(T)=(\Tr\otimes\tau)\log|T|$ for ordinary matrix trace and the group trace $\tau$. The Brown potential of a matrix of size $d$ is $\ell(zI-T)/d$.

\begin{maintheorem}\label{V:tower}
Suppose a tower of $S$ recovers every matrix $D$ in a family $\mathcal D$ of square matrices over $\C S$. Put $F=S*\langle p_1,\ldots,p_b\rangle$, with the new letters freely generating, and $\pi=\diag(p_1,\ldots,p_b)$. There is one tower of $F$ recovering every
\begin{equation}\label{V:feedback}
                  X=D+G(\pi-C)^{-1}H,\qquad D\in\mathcal D,
\end{equation}
with $G,C,H$ arbitrary conformable matrices over $\C S$. Use the Moore--Penrose inverse on finite quotients and the affiliated inverse in the free algebra. The tower restricts to a subsequence of the given tower. One can simultaneously change the free basis of the extension by any automorphism fixing $S$ pointwise.
\end{maintheorem}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Subject & Result and proof\\\midrule
One tower & Theorem~\go{tower} and Corollary~\go{iteration}.\\
Free determinant & Theorem~\go{pressure} allows an unbounded Schur complement.\\
Escaping scales & Lemma~\go{escape} compares the infima of the finite and free problems.\\
Phase estimates & Theorem~\go{comparison} and Lemma~\go{mart}.\\
Local potentials & Proposition~\go{potential} and Corollary~\go{almost}.\\
Rectangular bounds & Corollary~\go{rect} and Theorem~\go{multirect} apply without recovery of $D$.\\\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\definecolor{sea}{HTML}{156E79}
\definecolor{rust}{HTML}{A05A19}
\foreach \y/\name in {2.85/1,1.58/2,.31/3}{
 \draw[black!32] (0,\y)--(5,\y);
 \fill (0,\y) circle(1.7pt) node[left] {$x_{\name}$};
 \fill (5,\y) circle(1.7pt) node[right] {$x_{\name}$};}
\draw[sea,->,thick] (0,2.85)--node[above,sloped,fill=white,inner sep=1pt] {$\omega_1$} (4.94,1.59);
\draw[sea,->,thick] (0,1.58)--node[below,sloped,fill=white,inner sep=1pt] {$\omega_2$} (4.94,.32);
\draw[rust,->,thick] (0,.31)--node[above,sloped,pos=.48,fill=white,inner sep=1pt] {$\omega_3$} (4.94,2.83);
\node at (2.5,3.53) {$p=(1\,2\,3)$};
\node at (10.4,3.53) {$M=K_N P^{-1},\quad \Omega=\diag(\omega_i)$};
\node at (10.4,2.50) {$\displaystyle\det(\Omega-M)=\sum_{I}(-1)^{|I^c|}\omega_I\det M_{I^c,I^c}$};
\node at (10.4,1.36) {$\displaystyle \int\omega_I\overline{\omega_J}\,d\omega=\mathbf1_{I=J}$};
\node[sea] at (10.4,.28) {$\displaystyle\E|\det(\Omega-M)|^2=\sum_I|\det M_{I^c,I^c}|^2$};
\end{tikzpicture}
\caption{One cycle in a regular quotient. Each arrow has its own character. Permuting the columns puts the three phases on the diagonal. Orthogonality forces the same deleted set in the two determinants. Lemma~\ref{V:capacity} bounds the resulting sum of squared principal minors.}\label{V:arrows}
\end{figure}

All cyclic backgrounds qualify, as do normal matrices by moments and block triangular matrices with recovered diagonal blocks by multiplicativity.

\begin{corollary}\label{V:iteration}
Fix an ordered partition of the new letters into any number of groups. Starting with any $D\in\mathcal D$, repeat
\[
            D\longmapsto D+G(\pi-C)^{-1}H
\]
with the next group, using arbitrary coefficients in all preceding letters. At every stage before the last take $C$ strictly upper triangular, in any order on that group. At the last stage $C$ is arbitrary. Between stages one may apply an arbitrary scalar polynomial to the current matrix, or pass to any normal matrix over the preceding group algebra. One tower works for all the resulting matrices and all intermediate polynomial matrices.
\end{corollary}
\begin{proof}\pf{iteration}
The series for $(I-\pi^{-1}C)^{-1}$ terminates at a strictly upper triangular stage. Thus the output belongs to the next group algebra and Theorem~\ref{V:tower} applies again. If $z-f(t)=c\prod_{j=1}^k(t-\zeta_j)$, multiplicativity gives
\[
 \ell(zI-f(D))=d\log|c|+\sum_{j=1}^k\ell(\zeta_j I-D).
\]
Thus $\mu_{f(D)}=f_*\mu_D$, just as in finite dimension. Normal backgrounds are recovered by moments. Setting the new column block to zero keeps all earlier outputs.
\end{proof}
For instance one may start with any self-adjoint matrix $D(a,b)$, add $G(a,b)pH(a,b)$, then use any square $C(a,b,p)$ and any two rectangular factors over these three letters with a new diagonal $\diag(q,r)$. Repetitions and both orientations of $p$ are allowed in these last coefficients.

Boschheidgen \cite{b54-bosch} proves approximation for finitely generated abelian groups and gives a counterexample for the discrete Heisenberg group. The question here concerns the existence of a single tower in a free group. The argument proceeds through an estimate at a fixed matrix, before integration in the spectral parameter.

\section{A determinant with an affiliated Schur complement}
Take an arbitrary square $A$ over $\C S$ of size $d$ with $\ell(A)>-\infty$. We allow $d=0$, using determinant one on the empty matrix. Set
\[
 B=\begin{pmatrix} A&-G\\-H&-C\end{pmatrix},\qquad
 L=B+\begin{pmatrix}0&0\\0&\pi\end{pmatrix},\qquad
 K=C+HA^{-1}G .
\]
The inverse is in the affiliated algebra. The positive logarithms of the singular values of $K$ are integrable by determinant calculus \cite[\S2]{b47-hs}. Put $D_u=\diag(e^{u_i})$ and
\[
 \Phi_K(u,v)=\sum_i(u_i+v_i)+\TT\log(I+J^*J),\quad
 J=D_{-u/2}KD_{-v/2},\quad \TT=\Tr\otimes\tau .
\]
\begin{maintheorem}\label{V:pressure}
The two sides of the following identity are finite.
\begin{equation}\label{V:var}
 2\ell(L)=2\ell(A)+
 \sup_{a\in\R^b}\left\{\inf_{r\in\R^b}\Phi_K(r,a-r)
                              -\sum_i\log(1+e^{a_i})\right\}.
\end{equation}
In particular $\ell(\pi-K)\ge0$.
\end{maintheorem}
The reverse inequality follows from the finite estimate that proves Theorem~\ref{V:tower}, using finite matrices with a clipped inverse when necessary.

\begin{proof}[Upper bound in Theorem~\ref{V:pressure}]\pf{pressure}
Write $\widehat D_u=0_d\oplus D_u$ and
\[
 \Psi_t(u,v)=\ell\begin{pmatrix}tI+\widehat D_u&iB\\iB^*&tI+\widehat D_v\end{pmatrix}
 \qquad(t>0).
\]
It is convex in $(u,v)$. In finite quotients expansion in complementary minors gives a sum of exponentials with nonnegative coefficients before taking logarithms. Increasing girth gives convergence of normalized logarithms by moments, since the real part is at least $tI$. At $t=0$ pair the two old coordinates. The pivot and its Schur complement are
\[
 \begin{pmatrix}0&iA\\iA^*&0\end{pmatrix},\qquad
 \begin{pmatrix}D_u&-iK\\-iK^*&D_v\end{pmatrix}.
\]
The second pivot has log determinant
\[
 \ell(D_u)+\ell(D_v+K^*D_{-u}K)
 =\sum_i(u_i+v_i)+\TT\log(I+J^*J).
\] The block unipotent factors have log determinant zero since each inverse is unitarily conjugate to the factor by a change of sign, and both have integrable positive logarithm. Upper semicontinuity by clipping the logarithm gives
\[
              \limsup_{t\downarrow0}\Psi_t(u,v)\le 2\ell(A)+\Phi_K(u,v).
\]

Dilate $L$ to the Hermitian matrix with upper right block $L$ and zero diagonal. Write $\mathcal H$ for the dilation and use $(tI+i\mathcal H)^{-1}$. In the free tree the copies of the old group are joined by single arrows labelled by new generators. Contracting each copy gives a tree by free product reduction. Cut one arrow of type $i$. Write $x_i,y_i$ for the branch diagonal entries of the inverse at its column and row endpoints respectively. They are positive by the symmetry of diagonal spectral measures and differentiable in $t$. They depend only on type by translation. Eliminating the branches adds $x_i$ at every corresponding row position and $y_i$ at every corresponding column position of the old copy. This Schur complement is valid since the branch inverses have norm at most $1/t$.

Restoring the edge amounts to inverting
\[
 \begin{pmatrix}y_i^{-1}&i\\ i&x_i^{-1}\end{pmatrix}^{-1}
 =\frac{1}{1+x_i y_i}
 \begin{pmatrix}y_i&-ix_iy_i\\-ix_iy_i&x_i\end{pmatrix}.
\]
Let $u_i=\log x_i$, $v_i=\log y_i$ and write $R_t=(tI+i\mathcal H)^{-1}$.
The trace derivative $\partial\ell(M)=\Re\TT(M^{-1}\partial M)$ now gives
\[
 \partial_{u_i}\Psi_t=x_i(R_t)_{ii}^{\rm row}
 =\frac{x_iy_i}{1+x_i y_i}
 =y_i(R_t)_{ii}^{\rm col}=\partial_{v_i}\Psi_t=:q_i.
\]
For $F_t=\TT\log(t^2 I+L^*L)$ this yields
\begin{align*}
 \frac{d}{dt}\left(\Psi_t(u,v)-\sum_i\log(1+e^{u_i+v_i})\right)
 &=\partial_t\Psi_t+\sum_i(q_i-q_i)(u_i'+v_i')\\
 &=\Re\TT(R_t)=2t\TT((t^2 I+L^*L)^{-1})=F_t'.
\end{align*}
Both primitives equal $2(d+b)\log t+o(1)$ at infinity since $x_i,y_i\le t^{-1}$.
Thus $F_t=\Psi_t(u,v)-\sum_i\log(1+x_i y_i)$.

Write $h(q)=-q\log q-(1-q)\log(1-q)$ continuously at the endpoints. The tangent inequality at $(u,v)$ gives
\[
 F_t\le\Psi_t(r,a-r)-q\cdot a-\sum_i h(q_i)
 \qquad(a,r\in\R^b).
\]
Choose $t_j\downarrow0$ with $q(t_j)\to q^0$. For fixed $a,r$ take the upper limit,
then the infimum over $r$. Since
$\inf_s\{\log(1+e^s)-q_i^0s\}=h(q_i^0)$, we can choose finite $a_i$
so the sum of the errors is below any prescribed $\epsilon>0$. Hence
\[
 2\ell(L)\le 2\ell(A)+\inf_r\Phi_K(r,a-r)-\sum_i\log(1+e^{a_i})+\epsilon .
\]
\end{proof}

\section{The finite minimum}
Let $Q$ be a regular quotient of $F$ of order $N$. Use right translation and twist each new generator independently on every arrow by a uniform unit phase. The resulting diagonal is $\Pi_N=\Omega P$ with $P$ the permutation matrix of the untwisted diagonal. Suppose $A_N$ is invertible and commutes with simultaneous left translations. Use the quotient evaluations of $C,G,H$ and let $K_N=C_N+H_N A_N^{-1}G_N$. Write $L_N$ for the corresponding phased block and $Y_N=\log|\det L_N|$.

\begin{lemma}\label{V:capacity}
For each $a\in\R^b$,
\begin{equation}\label{V:finite}
 N^{-1}\log\E e^{2Y_N}\ge
 \frac{2}{N}\log|\det A_N|+
 \inf_{r\in\R^b}\Phi_{K_N}(r,a-r)-\sum_i\log(1+e^{a_i}),
\end{equation}
where the site trace is divided by $N$.
\end{lemma}
\begin{proof}\pf{capacity}
Eliminate $A_N$ and reorder the columns to leave $\det(\Omega-M)$ up to a unit factor, where $M=K_NP^{-1}$. For $u,v$ now indexed by all $bN$ positions let
\[
 f(u,v)=\log\det\begin{pmatrix}D_u&iM\\iM^*&D_v\end{pmatrix},
 \qquad g(a')=\inf_l f(l,a'-l).
\]
The coefficient of $X_I Z_J$ in the determinant in variables $X_i=e^{u_i}$ and $Z_i=e^{v_i}$ is $|\det M_{I^c,J^c}|^2$ when $|I|=|J|$, zero otherwise. Thus $f$ is convex. Reciprocate all $Z_i$ and multiply by their product. The polynomial is real stable, since for all variables in the upper half-plane negating the lower block row gives a matrix with positive definite imaginary part. Identify each pair $X_i,Z_i$ and extract degree one in it. Differentiation and real specialization preserve stability or give zero by the one-variable root theorem and Hurwitz's theorem. The final coefficient is the sum for $I=J$, exactly $\E|\det(\Omega-M)|^2$ by orthogonality.

At one step a slice at positive remaining variables is $A'+BX+CZ+EXZ$ with $A'E\le BC$, by the fractional linear root formula. Optimizing first the common scale and then the ratio yields
\[
 \inf_{X,Z>0}\frac{A'+BX+CZ+EXZ}{X^q Z^{1-q}}
       \le e^{2h(q)} B^q C^{1-q}\le e^{h(q)}(B+C).
\]
Indeed the first optimization replaces the numerator by $BX+CZ+2\sqrt{A'EXZ}\le(\sqrt{BX}+\sqrt{CZ})^2$. Boundary cases follow by limits or direct minimization. Iterate with exponents $q_e,1-q_e$ to bound the log coefficient below by
\[
          \inf_{u,v}(f(u,v)-q\cdot(u+v))-\sum_e h(q_e).
\]
Here the substitution in the reciprocal polynomial is $X=e^u,Z=e^{-v}$,
so subtraction of the logarithm of the weight cancels the reciprocal prefactor.
The term $I=J=\{1,\ldots,bN\}$ gives $g(a')\ge\sum_e a'_e$.
The function $g$ is finite and convex by partial minimization, with each coordinate slope in $[0,1]$ by the minor expansion. For a subgradient $q$ at $a'$ the infimum equals $g(a')-q\cdot a'$. Use $q_e a'_e+h(q_e)\le\log(1+e^{a'_e})$.

Replicate $a$ on all sites to give $a'$. Average $l$ under left translations of $Q$. This cannot increase $f(l,a'-l)$ by convexity and invariance of $M$. The result is constant on each type. If $\bar r_i=N^{-1}\sum_{x\in Q}l_{xi}$ and a tilde denotes repetition on $Q$, then
\[
 f(l,a'-l)\ge f(\widetilde{\bar r},a'-\widetilde{\bar r})
 =N\Phi_{K_N}(\bar r,a-\bar r).
\]
The equality uses $P D_{\widetilde v}=D_{\widetilde v}P$ and elimination of $D_{\widetilde{\bar r}}$.
Constant choices on each type give the reverse inequality for the infima.
\end{proof}

The next estimate only needs weak convergence of singular laws. In particular there is no upper bound on the largest singular values of $K_N$. For a fixed matrix $J$ write $\Lambda(J)=\TT\log(I+J^*J)$, using the normalized site trace in finite dimension.

\begin{lemma}\label{V:escape}
Assume weak convergence to the corresponding singular laws of $K$ for every rectangular block of $K_N$ with arbitrary fixed positive diagonal scalings on the types. Then for every $a$,
\[
       \liminf_N\inf_r\Phi_{K_N}(r,a-r)\ \ge\ \inf_r\Phi_K(r,a-r).
\]
\end{lemma}
\begin{proof}\pf{escape}
Take a subsequence and nearly minimizing $r^{(N)}$ realizing a finite lower limit. Pass to a further subsequence so each difference has a limit in the extended real line. Form classes of bounded differences and order them from largest to smallest $r$. In $J_N=D_{-r^{(N)}/2}K_N D_{(r^{(N)}-a)/2}$ the $(i,j)$ block has scalar multiplier
\[
                       \exp((r_j^{(N)}-r_i^{(N)}-a_j)/2).
\]
Blocks strictly above the class diagonal tend to zero in measure by tightness. Below it the multipliers diverge. A nonzero free entry there would force a positive proportion of singular values to diverge, contradicting bounded $\Lambda(J_N)$ by compression. Indeed if $\tau(1_{(c,\infty)}(|K_{ij}|))>\rho>0$ and the multiplier $m_{ij,N}\to\infty$, then eventually
\[
 \Lambda(J_N)\ge N^{-1}\!\!\sum_{s_k((K_N)_{ij})>c}
       \log(1+c^2m_{ij,N}^2)\ge \rho\log(1+c^2m_{ij,N}^2).
\]
Thus $K$ is block upper triangular.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \x/\a/\b/\c in {0/{o_{\rm meas}(1)}/{*}/{J_N},5.1/{0}/{*}/{P_NJ_N+o_{\|\cdot\|}(1)},10.2/{*}/{0}/{K}}{
\draw[black!65] (\x,0) rectangle ++(3,2.4);
\fill[MidnightBlue!12] (\x+.04,1.24) rectangle ++(1.42,1.12);
\fill[MidnightBlue!12] (\x+1.54,.04) rectangle ++(1.42,1.12);
\draw[black!40] (\x,1.2)--++(3,0) (\x+1.5,0)--++(0,2.4);
\node at (\x+.75,1.8) {$11$};
\node at (\x+2.25,.6) {$22$};
\node at (\x+2.25,1.8) {$\a$};
\node at (\x+.75,.6) {$\b$};
\node at (\x+1.5,-.43) {$\c$};}
\draw[->,MidnightBlue] (3.18,1.2)--node[above]{project}(4.93,1.2);
\node[align=center,font=\footnotesize] at (9.14,1.2) {free\\matrix};
\end{tikzpicture}
\caption{Two classes of scales. Above the diagonal the finite blocks can have large norm on a small space. Project away their large left singular directions before deleting these blocks. The unconstrained lower blocks can then be discarded in a lower bound by the minor expansion.}
\end{figure}

Choose a threshold decreasing to zero so slowly that the combined number of singular values of the upper blocks exceeding it is $o(N)$. In each block row project away their left singular spaces. The resulting block diagonal projection $P_N$ has codimension $o(N)$. Let $T_N$ be the block lower triangular part of $P_NJ_N$.
For threshold $\gamma_N$ we have $\|P_NJ_N-T_N\|\le b^2\gamma_N$.
Since $|(\log(1+s^2))'|\le1$, the minor expansion gives
\begin{align*}
 \Lambda(J_N)&\ge\Lambda(P_NJ_N)\ge\Lambda(T_N)-b^3\gamma_N,\\
 \det(I+T_N^*T_N)
 &=\sum_{|I|=|J|}|\det (T_N)_{I,J}|^2
 \ge\prod_{\nu}\det(I+T_{\nu\nu,N}^*T_{\nu\nu,N}).
\end{align*}
In the last sum keep equal row and column counts in each class $\nu$.
The retained minors factor by triangularity.

Subtract one reference value in each class from $r^{(N)}$ and call the limit $s$.
On a diagonal block the changing scales multiply singular values by factors
between $e^{-o(1)}$ and $e^{o(1)}$. Interlacing changes distribution functions
by at most $\rank(I-P_N)/N$. Weak convergence and truncation from above give
\[
 \liminf_N\Lambda(J_N)\ge\sum_\nu\Lambda(J_{\nu\nu}(s)),\qquad
 J(s)=D_{-s/2}K D_{(s-a)/2}.
\]
For $i$ in class $\nu$ put $s_i(t)=s_i-\nu t$.
The upper blocks of $J(s(t))$ tend to zero in measure, while the lower blocks vanish.
Writing $\mu_x$ for the decreasing singular value function, the sum inequality gives
\[
 \mu_x(J(s(t)))\le\sum_{\nu\le\kappa}\mu_{x/b^2}(J_{\nu\kappa}(s)),
 \quad 0<x<b,\quad t\ge0 .
\]
The logarithm of one plus the square of the right side is integrable
by $\log^+$ integrability of $K$. Singular values converge at continuity points.
Hence $\inf_r\Phi_K(r,a-r)\le\lim_{t\to\infty}\Phi_K(s(t),a-s(t))
=\sum_i a_i+\sum_\nu\Lambda(J_{\nu\nu}(s))$.
\end{proof}

\section{The loss in the second moment}
Let $Q_N$ range through regular quotients of increasing girth, with $N$ denoting the order. Allow $A_N$ to differ from the evaluation of $A$ in norm by $o(1)$, retaining equivariance and invertibility. Other old entries are evaluated without change. Put
\[
        \delta=\ell(A)-\liminf_N N^{-1}\log|\det A_N|\in[0,\infty].
\]
\begin{maintheorem}\label{V:comparison}
In the preceding notation,
\[
 2\ell(L)-2\delta\ \le\ \liminf_N N^{-1}\log\E e^{2Y_N}
 \ \le\ \limsup_N N^{-1}\log\E e^{2Y_N}\ \le\ 2\ell(L).
\]
If $\delta=0$ then $Y_N/N\to\ell(L)$ in mean square.
\end{maintheorem}
\begin{lemma}\label{V:mart}
Let $Y=\log|f(\omega)|$ for a nonzero multiaffine polynomial of $m$ independent uniform circle variables. With $\mathcal F_j=\sigma(\omega_1,\ldots,\omega_j)$ and
$D_j=\E[Y\mid\mathcal F_j]-\E[Y\mid\mathcal F_{j-1}]$,
\[
 D_j\le\log2,\qquad
 \E[D_j^2\mid\mathcal F_{j-1}]\le\pi^2/12,\qquad
 \Pr\{Y-\E Y>t\}\le e^{-c\min(t^2/m,t)}\quad(t>0)
\]
for an absolute $c>0$. For $1\le p<\infty$ one has
$\|Y-\E Y\|_p\le C_p m$.
\end{lemma}
\begin{proof}\pf{mart}
For fixed other variables write $f=a+b\omega_j$. Nonzero polynomials have null zero sets on the torus by induction and Fubini. The circle mean is
$\log\max(|a|,|b|)$. Iteration bounds $\E Y$ below by the logarithm of the modulus of any nonzero coefficient. Since $Y^+$ is bounded, $Y$ is integrable.
After subtracting the circle mean, a rotation and possibly reflection give
\[
 g_\rho(\theta)=\log|1-\rho e^{i\theta}|
 =-\sum_{k\ge1}\rho^k\frac{\cos k\theta}{k},\qquad
 \rho=\frac{\min(|a|,|b|)}{\max(|a|,|b|)} .
\]
The series converges in $L^2$ even at $\rho=1$ by taking radial limits.
For $\rho\ge1/2$, $|1-\rho e^{i\theta}|^2\ge 2\sin^2(\theta/2)$.
Therefore
\[
 \sup_{\rho\in[0,1]}\|g_\rho\|_p<\infty,\quad g_\rho\le\log2,\quad
 \|g_\rho\|_2^2=\tfrac12\sum_{k\ge1}\rho^{2k}/k^2\le\pi^2/12.
\]
$D_j$ averages the centred slice over all later variables. Conditional Jensen
gives the first two bounds and $\|D_j\|_p\le C_p$.
For $0\le\lambda\le1$ the inequality
$e^{\lambda x}\le1+\lambda x+2\lambda^2 x^2$ for $x\le\log2$ gives
\[
 \E[e^{\lambda D_j}\mid\mathcal F_{j-1}]\le e^{\pi^2\lambda^2/6},
 \qquad
 \Pr\{Y-\E Y>t\}\le
 \inf_{0\le\lambda\le1} e^{-\lambda t+m\pi^2\lambda^2/6}.
\]
Take $\lambda=\min(1,3t/(m\pi^2))$ and sum the $L^p$ bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:comparison} and the reverse inequality in Theorem~\ref{V:pressure}]\pf{comparison}
Put $Z_N=N^{-1}\log\E e^{2Y_N}$, $a_N=N^{-1}\log|\det A_N|$ and let $W$
denote the right side of \eqref{V:var}. The normalized moments of $L_N^*L_N$
converge uniformly over phases. A reduced nonidentity word eventually has no
fixed point and each backtrack cancels its two phases. The $o(1)$ perturbation of $A_N$
changes fixed moments by $o(1)$. Polynomial approximation on a common compact interval gives
\begin{equation}\label{V:ceiling}
 \limsup Z_N\le 2\limsup\sup_\omega Y_N/N
 \le 2\TT\log(|L|\vee\epsilon I)\ \downarrow\ 2\ell(L).
\end{equation}

To pass to the infimum, replace $A_N^{-1}$ by
$B_{N,\epsilon}=(A_N^*A_N\vee\epsilon^2 I)^{-1}A_N^*$.
For fixed $\epsilon$ the resulting blocks converge in moments. For each scaled compression the error changes singular distribution functions by at most
\[
 \frac{\rank(A_N^{-1}-B_{N,\epsilon})}{N}
 \le\frac{\Tr 1_{[0,\epsilon]}(|A_N|)}N,\qquad
 \limsup_N\frac{\Tr 1_{[0,\epsilon]}(|A_N|)}N
 \le\TT 1_{[0,\epsilon]}(|A|)\downarrow0.
\]
The same support estimate holds for the affiliated inverse. Lemmas~\ref{V:capacity}
and \ref{V:escape} yield, first at fixed $a$, then by supremum,
\[
 \liminf_N(Z_N-2a_N)\ge W-2\ell(A).
\]
To compare $W$ with \eqref{V:ceiling}, take the unmodified evaluation $A_N^0$
and complete its polar factor to a unitary $V_N$ on each simple summand of
the finite group algebra. For fixed $k$,
\[
 \frac{1}{N}\log|\det(V_N(|A_N^0|\vee k^{-1}I))|
 \longrightarrow\TT\log(|A|\vee k^{-1}I)\downarrow\ell(A).
\]
Choose $k=k(N)\to\infty$ slowly enough that the error for this cutoff is
at most $1/k$. These equivariant matrices differ from $A_N^0$ by at most $1/k$.
For this choice $\lim a_N=\ell(A)$, whence
\[
 2\ell(A)\le W\le\liminf Z_N\le\limsup Z_N\le2\ell(L)\le W .
\]
The first inequality uses $\Lambda\ge0$ and $a_i\to+\infty$, the last the tree computation. Thus \eqref{V:var} holds and elimination gives $\ell(\pi-K)=\ell(L)-\ell(A)\ge0$.
For the original matrices $\liminf Z_N\ge2\ell(L)-2\delta$.

Assume $\delta=0$. The coefficient of the product of all phases has
modulus $|\det A_N|$. Lemma~\ref{V:mart} and orthogonality give
$\operatorname{Var}(Y_N/N)\le b\pi^2/(12N)$.
If along a subsequence $\E Y_N/N\le\ell(L)-2\eta$ for some $\eta>0$,
split at $Y_N-\E Y_N=\eta N$ and use \eqref{V:ceiling}. Then
\begin{align*}
 \E e^{2Y_N}
 &\le e^{2N(\ell(L)-\eta)}
 +e^{2N(\ell(L)+o(1))}\Pr\{Y_N-\E Y_N>\eta N\},\\
 \limsup Z_N&\le 2\ell(L)-\min\{2\eta,c\min(\eta^2/b,\eta)\}<2\ell(L).
\end{align*}
This contradicts $Z_N\to2\ell(L)$. The same ceiling bounds the mean from above.
\end{proof}

\begin{research}\label{question-3}
If the original tower recovers $\mathcal D$, can the extension in Theorem~\ref{V:tower} be chosen with \emph{every} original level as its restriction, in the given order? More precisely, for $S_j\triangleleft S$ prescribed, can one have $F_j\cap S=S_j$ for every $j$ and still obtain simultaneous recovery for all the matrices in \eqref{V:feedback}?
\end{research}

\section{Local convergence of the potentials}
For fixed $D,G,H,C$ set $A(z)=zI-D$ and use a subscript $N$ for evaluation on $Q_N$ with phases on the new arrows. Write $B_R=\{|z|\le R\}$ and let $dA$ denote plane area. Define
\begin{align*}
 U_N(z)&=N^{-1}\log|\det L_N(z)|,&U(z)&=\ell(L(z)),\\
 b_N&=N^{-1}\log|\det(\Pi_N-C_N)|,& b_0&=\ell(\pi-C).
\end{align*}
The top monomial makes the finite denominator invertible almost surely.
Theorem~\ref{V:pressure} with $d=0$ gives $b_0\ge0$. In particular
$(\pi-C)^{-1}$ and $X$ have integrable positive logarithm.
Schur elimination and \cite[Propositions 2.5 and 2.6, Theorem 2.7]{b47-hs} give
\begin{equation}\label{V:pot}
 U_N-b_N=\frac1N\sum_{j=1}^{dN}\log|z-\lambda_j(X_N)|,\qquad
 U-b_0=\ell(zI-X)=d\int\log|z-w|\,d\mu_X(w).
\end{equation}

\begin{proposition}\label{V:potential}
Suppose the restrictions of $Q_N$ recover $D$. For every $R<\infty$ and $1\le p<\infty$,
\[
 \E\int_{B_R}\big|(U_N-b_N)-(U-b_0)\big|^p\,dA\longrightarrow0.
\]
Consequently the empirical law of $X_N$ converges weakly in probability to $\mu_X$, and its mean converges weakly.
\end{proposition}
\begin{proof}\pf{potential}
For $h>0$ the old eigenvalues lie in a fixed compact set on which
$\log(|z-w|\vee h)$ is continuous in $w$. The integrated error per eigenvalue is at most
\[
 \int_{|z-w|<h}\log\frac h{|z-w|}\,dA(z)
 =2\pi\int_0^h r\log(h/r)\,dr=\pi h^2/2 .
\]
Thus the old normalized logarithms converge in $L^1(B_R)$ to $\ell(A(z))$.
Every subsequence admits a further subsequence with convergence almost everywhere.
Omit the countably many old finite eigenvalues and the null set where $\ell(A(z))=-\infty$.
On this subsequence Theorem~\ref{V:comparison} gives
\[
 \E|U_N(z)-U(z)|^2\to0\quad\text{for a.e. }z,\qquad
 \E|b_N-b_0|^2\to0 .
\]

Fix an integer $q>\max(p,2)$. Lemma~\ref{V:mart} and convergence of $\E b_N$
give $\sup_N\|b_N\|_q<\infty$. The block norm bounds $U_N^+$ by a constant
$M_R$ on $B_R$. For every $w$ the region where $\log^-|z-w|$ is positive lies in the unit disk about $w$. Thus
\[
 \sup_{w\in\C}\int_{B_R}(\log^-|z-w|)^q\,dA(z)
 \le 2\pi\int_0^1r|\log r|^q\,dr=\frac{\pi q!}{2^q}.
\]
With product norms in the phases and $z$, \eqref{V:pot} and Minkowski give
\[
 \|U_N\|_q\le |B_R|^{1/q}(M_R+\|b_N\|_q)
              +\frac{dN}{N}\left(\frac{\pi q!}{2^q}\right)^{1/q}.
\]
Fatou gives the same finiteness for $U$. Write $V_N=(U_N-b_N)-(U-b_0)$.
For any $T>0$,
\[
 \E\int_{B_R}|V_N|^p\,dA
 \le\int_{B_R}\E\min(|V_N|^p,T^p)\,dA
       +T^{p-q}\sup_j\|V_j\|_q^q .
\]
For almost every $z$, convergence in mean square implies $\E\min(|V_N(z)|^p,T^p)\to0$. Integrating the bounded term first gives
\[
 \limsup_N \E\int_{B_R}|V_N|^p\,dA
 \le T^{p-q}\sup_j\|V_j\|_q^q \xrightarrow[T\to\infty]{}0 .
\]
The subsequence criterion gives the assertion on the original sequence.

For $\phi\in C_c^\infty(B_R^\circ)$ use $\Delta\log|z|=2\pi\delta_0$ to obtain
\[
 \E\left|\int\phi\,d(\mu_{X_N}-\mu_X)\right|
 \le\frac{\|\Delta\phi\|_\infty}{2\pi d}\E\int_{B_R}|V_N|\,dA\to0.
\]
A cutoff equal to one on a disk carrying $1-\epsilon$ of $\mu_X$ bounds the
expected mass outside its support by $\epsilon+o(1)$. On that support a finite
uniform $\epsilon$-net of smooth tests for the unit bounded Lipschitz ball
suffices by compactness. Thus $\E d_{\rm BL}(\mu_{X_N},\mu_X)\to0$.
\end{proof}

\begin{corollary}\label{V:almost}
For each fixed set of coefficients in Proposition~\ref{V:potential}, the phased laws converge almost surely to $\mu_X$ along strictly increasing quotient orders, with any coupling between orders. The potentials converge almost surely in $L^p_{\rm loc}$ for every finite $p$. For $0<\alpha<2/d$ and $V_N=(U_N-b_N)-(U-b_0)$,
\[
 \E\int_{B_R}(e^{\alpha|V_N|}-1)\,dA\longrightarrow0 .
\]
\end{corollary}
\begin{proof}\pf{almost}
The slice estimate in Lemma~\ref{V:mart} gives
$\sup_\rho\E\exp(|g_\rho|/2)<\infty$ by integration of $|\sin(\theta/2)|^{-1/2}$. Conditional Jensen therefore gives, with absolute constants,
\[
 \E[e^{tD_j}\mid\mathcal F_{j-1}]\le e^{Ct^2}\quad(|t|\le1/4),\qquad
 \Pr\{|Y-\E Y|>x\}\le2e^{-c\min(x^2/m,x)} .
\]
For the first inequality use conditional centering and
$|e^s-1-s|\le s^2 e^{|s|}/2$, then iterate and optimize for the second.
Integration gives $\|Y-\E Y\|_p\le C_p\sqrt m$. For almost every $z$ both determinants have nonzero top coefficient. Integrating the bound for $m=bN$ gives
\[
 \E\|V_N-\E V_N\|_{L^p(B_R)}^p=O_{p,b,R}(N^{-p/2}).
\]
Sum for integers $p>2$ and integral radii. The deterministic means tend to zero by Proposition~\ref{V:potential}. The Laplacian identity and unit limiting mass now give almost sure weak convergence.

Put $W_N=U_N-b_N$ and $W=U-b_0$. By \eqref{V:pot} and Jensen, for $0<s<2/d$,
\[
 \int_{B_R}e^{sW_N^-}\,dA
 \le |B_R|+\sup_w\int_{|z-w|<1}|z-w|^{-sd}\,dA(z)
 = |B_R|+\frac{2\pi}{2-sd}.
\]
The same estimate holds for $W^-$. The positive parts are bounded by $M_R+|b_N|$ and $M_R+|b_0|$. For every fixed $h>0$, $\E e^{h|b_N|}$ is bounded for all sufficiently large $N$ by the two-sided estimate and bounded means. Use
$|V_N|\le\max(W_N^-,W^-)+\max(W_N^+,W^+)$
and the area bounds with $\alpha<s<2/d$ to obtain uniform integrability of $e^{\alpha|V_N|}$ on the product spaces. Apply Proposition~\ref{V:potential}.
\end{proof}

\section{The simultaneous normal chain}
\begin{proof}[Proof of Theorem~\ref{V:tower}]\pf{tower}
Enumerate the finite index normal subgroups of $F$ as $M_1,M_2,\ldots$.
Let $(S_j)$ be the given tower and let $\rho:F\to S$ kill the new letters.
Starting with $K_0=F$, put
\[
 R_n=K_{n-1}\cap\bigcap_{j\le n}M_j,\qquad
 Q_n=F/(R_n\cap\rho^{-1}(S_{j_n})),\qquad S_{j_n}\subset R_n\cap S
\]
with $j_n$ strictly increasing. The kernel on $S$ is $S_{j_n}$, so the restriction
is a sum of regular representations of $S/S_{j_n}$. Cofinality gives increasing girth.

For $Q=Q_n$ take $W=(\Z/m\Z)^{Q\times\{1,\ldots,b\}}$, with $Q$ translating the first index on the left. Define
\[
 \theta_m:F\to W\rtimes Q,\qquad p_i\mapsto(\delta_{(1,i)},\bar p_i),
 \qquad s\mapsto(0,\bar s)\quad(s\in S).
\]
Right translation on $W\rtimes Q$ restricts to copies of the regular action of
$\theta_m(F)$. For $\chi\in\widehat W$ the function $f(w,x)=\chi(w)g(x)$ satisfies
\[
 f((w,x)\theta_m(p_i))=
 \chi(w)\underbrace{\chi(\delta_{(x,i)})}_{\omega_{x,i}}g(x\bar p_i).
\]
As $\chi$ varies, the $\omega_{x,i}$ run independently over the $m$th roots.
The finite law, including Moore--Penrose inversion on singular fibres, is therefore the grid average.

A free change of generators fixing $S$ replaces a phase by the product along its
word path, using reciprocal phases on reversed edges. Substitution of the inverse
words cancels each backtrack, giving the inverse map on phase arrays. This
torus isomorphism preserves Haar measure and the $m$-torsion subgroup.
The same argument works in every such basis.

For fixed $Q$ and a compact ball $E$ of coefficients at fixed sizes and degrees, let $\omega^{[m]}$ round continuous phases to their nearest grid points. Then
\[
 \sup_{e\in E}\E d_{\rm BL}\big(\mu_{X_N(e,\omega^{[m]})},\mu_{X_N(e,\omega)}\big)
 \longrightarrow0.
\]
Indeed a violating sequence has a subsequence $e_m\to e$. Almost surely
$\det(\Pi_N(\omega)-C_N(e))\ne0$. The two matrices then converge to
the same limit, and continuity of polynomial roots and bounded convergence
give the contradiction. Choose $m_n$ with error below $1/n$ for sizes,
degrees and bounds at most $n$ and the first $n$ basis changes. Now
$K_n=\ker\theta_{m_n}\subset R_n$ and $K_n\cap S=S_{j_n}$.
Proposition~\ref{V:potential} gives the required convergence for every fixed choice.
\end{proof}

\begin{corollary}\label{V:rect}
For $b=1$ the same tower also recovers $D+G(p-C)^{-1}H$ whenever for a.e. $z$
there is $c_z>0$ such that on all finite regular quotients of $S$,
\[
 A_N A_N^*+G_NG_N^*\ge c_z I,\qquad A_N^* A_N+H_N^*H_N\ge c_z I.
\]
Here $D$ can be any square matrix over $\C S$. In particular $C=0$ and inversion of $p$ give $D+GpH$.
\end{corollary}
\begin{proof}\pf{rect}
Fix such $z$ avoiding the exceptional sets in Proposition~\ref{V:potential}.
For one type the scale $r$ cancels in $\Phi_{K_N}(r,a-r)$.
For fixed $u+v=a$ the first two terms in \eqref{V:finite} are the normalized log determinant of
\[
 M_N=\begin{pmatrix}\widehat D_u&iB_N\\iB_N^*&\widehat D_v\end{pmatrix}.
\]
If $\xi=(x,s,y,t)$ is a unit vector and $\|M_N\xi\|=\epsilon$, then
\begin{align*}
 e^u\|s\|^2+e^v\|t\|^2&=\Re\langle M_N\xi,\xi\rangle\le\epsilon,\\
 c_z(\|x\|^2+\|y\|^2)
 &\le\|A_N^*x\|^2+\|G_N^*x\|^2+\|A_Ny\|^2+\|H_Ny\|^2\\
 &=O_{z,u,v}(\epsilon+\epsilon^2)
\end{align*}
by the four block equations and the uniform coefficient bounds.
Thus $M_N$ has a uniform lower singular bound and its normalized logarithm converges by moments to $2\ell(A)+\Phi_K(u,v)$.
Take the supremum in $a$ in the limiting lower bound and apply \eqref{V:var}
and \eqref{V:ceiling}. This gives $Z_N\to2\ell(L)$ directly. The concentration
argument in Theorem~\ref{V:comparison} and the area estimates in
Proposition~\ref{V:potential} now apply without extracting a subsequence for $D$.
\end{proof}

\section{Several generators over an arbitrary background}

For almost every $z$, $A=zI-D$ is invertible as an affiliated operator and $A_N=zI-D_N$ is invertible on every finite quotient. Write
\[
       K(z)=C+H(zI-D)^{-1}G .
\]
The directed graph of a matrix has an arrow $i\to j$ for each nonzero entry $ij$. A one-vertex graph is strongly connected.

\begin{theorem}\label{V:multirect}
The tower of Theorem~\ref{V:tower} also recovers \eqref{V:feedback} without any assumption on the laws of $D_N$ in either of the following cases.
\begin{enumerate}
 \item For almost every $z$ the graph of $K(z)$ is strongly connected and the two bounds in Corollary~\ref{V:rect} hold with $b$ arbitrary.
 \item $d=b$ and $G,H$ are uniformly invertible on the finite regular quotients of $S$. Here $D,C$ are arbitrary.
\end{enumerate}
In particular a single cofinal tower recovers, for every $D\in M_b(\C S)$ and every $c_i\in\C\setminus\{0\}$,
\[
         D+\diag(c_1p_1,\ldots,c_bp_b).
\]
All assertions include the basis changes fixing $S$ and the local convergence in Proposition~\ref{V:potential}.
\end{theorem}

\begin{proof}\pf{multirect}
Fix $z$ outside the null sets just specified, and $a\in\R^b$. For the first case put
\[
 f_N(r)=2N^{-1}\log|\det A_N|+\Phi_{K_N}(r,a-r),\qquad
 f(r)=2\ell(A)+\Phi_K(r,a-r).
\]
These functions are convex and unchanged by adding a common constant to $r$. The argument for $M_N$ in Corollary~\ref{V:rect} applies with $s,t$ now vectors of $b$ types. In the first inequality use the smallest entry of $D_u,D_v$. The same four block equations give the uniform singular bound at fixed $r$. Thus $f_N(r)\to f(r)$ for each $r$. The convergence is locally uniform by convexity, or directly by the uniform singular bound on compact sets.

On $\sum_i r_i=0$, $f$ is coercive. A path of length at most $b-1$ from a minimum to a maximum coordinate has an arrow $ij$ with
\[
 r_j-r_i\ge(\max r-\min r)/(b-1)
\]
when $b>1$. For each nonzero entry choose $c,\rho>0$ with
$\tau 1_{(c,\infty)}(|K_{ij}|)>\rho$, decreasing the two constants to work for all arrows. Compression gives
\[
 f(r)\ge 2\ell(A)+\sum_i a_i+
              \rho\log(1+c^2 e^{r_j-r_i-a_j}).
\]
On a large sphere in this hyperplane $f>f(0)+1$. For all large $N$ the boundary values of $f_N$ exceed $f_N(0)$, so by convexity its infimum is achieved inside the ball. Hence $\inf f_N\to\inf f$. For $b=1$ the hyperplane is a point. Lemma~\ref{V:capacity}, the supremum over $a$, and \eqref{V:ceiling} give $Z_N\to2\ell(L)$.

\emph{Entries which vanish identically.}
For the second case we need the same triangular blocks in the free and finite problems. For almost every $z$ and every $i,j$,
\begin{equation}\label{V:structzero}
 K_{ij}(z)=0\quad\Longrightarrow\quad
 C_{ij}=0,\qquad (HD^kG)_{ij}=0\quad(k\ge0).
\end{equation}
Indeed at a zero the bordered matrix
\[
 \begin{pmatrix}zI-D&G_{\cdot j}\\-H_{i\cdot}&C_{ij}\end{pmatrix}
\]
has free rank $d$ by elimination. Its rank on a regular quotient of order $m$ is at most $dm$. To see the inequality, first use equality of free rank and inner rank for polynomial matrices at free Haar unitaries \cite[Theorem 1.1(iii) and pp.~4--5]{b54-msy}. A factorization through $k$ columns gives the bound $km$. Remove each inverse letter in a term $Ua^{-1}V$ by adjoining the pivot $a$ with off-diagonal entries $U,-V$. This adds one to the free rank and $m$ to the finite rank. Iteration gives the bound for the bordered group matrix.

If an entry vanishes at infinitely many admissible $z$, finite elimination therefore gives a rational matrix function vanishing at infinitely many points on each quotient. Its Laurent expansion at infinity forces all the displayed coefficients to vanish on every quotient. Residual finiteness separates each finite word support. All other entries vanish at only finitely many admissible points, which proves \eqref{V:structzero}. In particular every zero of $K$ at a parameter retained here is also a zero of $K_N$.

\emph{The diagonal blocks.}
The bounds on $G,H$ pass to the free model by moments, and their inverses are uniformly approximable by polynomials in the matrices and their adjoints. Put
\[
 T=G^{-1}AH^{-1},\qquad T^{-1}=K-C.
\]
Order the strongly connected components of the graph of $K$ to put it in block upper triangular form. By \eqref{V:structzero}, $C,T^{-1}$ and the corresponding finite matrices are block upper triangular too. The diagonal blocks of $T^{-1}$ are invertible in the affiliated algebra. Indeed an injective square block triangular matrix has injective first diagonal block, which has dense range by finiteness of the trace. Eliminate this block in the affiliated algebra and proceed by induction. Thus $T$ and $T_N$ are block upper triangular with the same partition. The diagonal blocks $T_J$ have integrable logarithms since $T$ is bounded with finite log determinant and triangular determinants multiply. Their inverses are $(K-C)_{JJ}$.

For a block upper triangular $K$ and fixed $a$,
\begin{equation}\label{V:split}
 \inf_r\Phi_K(r,a-r)=
 \sum_J\inf_{s}\Phi_{K_{JJ}}(s,a_J-s).
\end{equation}
The lower bound in finite dimension is the triangular minor estimate in Lemma~\ref{V:escape}. In the free case write $Y=D_{-r/2}KD_{(r-a)/2}$ and split it as
$\left(\begin{smallmatrix}U&V\\0&W\end{smallmatrix}\right)$. Eliminating $I+U^*U$ in $I+Y^*Y$ gives
\[
 I+W^*W+V^*(I+UU^*)^{-1}V\ \ge\ I+W^*W .
\]
The triangular factors have integrable positive logarithms because $V$ does and $(I+U^*U)^{-1}U^*$ is bounded. Multiplicativity and monotonicity give the same lower bound by induction. For the reverse bound add constants decreasing by $t$ from one block to the next to the chosen scales. Let $t\to\infty$ as in Lemma~\ref{V:escape}.

Consequently $\inf f_N$ is the sum of the normalized log determinants of $G_N,H_N$, each counted twice, and the infima of
\[
     2N^{-1}\log|\det T_{J,N}|+
                 \Phi_{K_{JJ,N}}(s,a_J-s).
\]
Here $T_{J,N}=(T_N)_{JJ}$ and $K_{JJ,N}=C_{JJ,N}+T_{J,N}^{-1}$. The same decomposition holds for $f$. Each displayed function is the first case with old pivot $T_{J,N}$ and both rectangular factors equal to the identity. The argument there uses only moment convergence and bounded norms for the old entries, which hold by polynomial approximation of $G_N^{-1},H_N^{-1}$. Each component is strongly connected. Thus the infima converge block by block. The two outside log determinants converge by the uniform inverse bounds. This proves $Z_N\to2\ell(L)$ again.

In both cases the nonzero top coefficient permits Lemma~\ref{V:mart}. The last paragraph of the proof of Theorem~\ref{V:comparison} gives mean square convergence at this $z$. The area argument and grid approximation are unchanged. Finally take $C=0$, $G=\diag(c_i)$, $H=I$ and invert the new basis.
\end{proof}

\begin{research}\label{question-4}
Does every finitely generated free group admit a single normal tower recovering every square matrix over its complex group algebra?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}